\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.03in,top=1.02in,bottom=1.02in,headheight=15pt,headsep=19pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm,lmodern,xcolor,enumitem,microtype}
\usepackage[bookmarksopen=true,bookmarksdepth=2]{hyperref}
\definecolor{ink}{HTML}{13283A}
\definecolor{teal}{HTML}{00685E}
\definecolor{muted}{HTML}{466273}
\hypersetup{colorlinks,linktoc=all,linkcolor=teal,citecolor=teal,urlcolor=teal,
pdftitle={Doubly transitive codes achieve capacity in all BMS channels},
pdfauthor={Francisco Pernice}}
\definecolor{rulecolor}{HTML}{B7D1CE}
\makeatletter
\DeclareRobustCommand{\RunningSection}[1]{%
  \textcolor{teal}{\bfseries\ifnum#1<10 0\fi#1\quad
    \ifcase#1%
    \or THE RESULT AND ITS INGREDIENTS%
    \or THE CHANNEL PATH AND A REGULAR TIME%
    \or A LIPSCHITZ APPROXIMATION%
    \or FROM ENTROPY TO A COMMON SET%
    \or CLASSIFICATION AND ODD TRANSLATIONS%
    \or INTERPOLATION OVER A LARGE BINARY FIELD%
    \or AFFINE PERMUTATIONS OF A FIELD%
    \or TRANSLATIONS AND SHEARS%
    \or QUADRATIC FORMS%
    \or UNITARY, SUZUKI AND REE GROUPS%
    \or A WEAKER SYMMETRY%
    \or BLOCK ERROR AND MINIMUM DISTANCE%
    \or THE POINT-STABILIZER CONDITION%
    \or REGULAR CHANNEL PARAMETERS%
    \or TENSOR ESTIMATES%
    \or POSTERIOR PROJECTION%
    \or GAUSSIAN REPRESENTATION%
    \or OBSERVABLE TRANSLATES%
    \or MATRIX TEST%
    \or SUMMABLE JACOBIAN ESTIMATE%
    \or REFLECTION%
    \or PRIMITIVE SLICES%
    \or CHECKS AND REFERENCES%
    \fi}%
  \hfill\textcolor{muted}{\ifnum#1<13 BLOCK RECOVERY\else
    \ifnum#1<23 BIT RECOVERY\else RESEARCH DRAFT\fi\fi}}
\DeclareRobustCommand{\SectionAtBreak}[2]{%
  \ifnum\c@page=#1\relax
    \expandafter\RunningSection\expandafter{\number\numexpr#2-1\relax}%
  \else\RunningSection{#2}\fi}
\def\ps@research{%
  \let\@mkboth\@gobbletwo
  \def\sectionmark##1{%
    \ifdim\pagetotal>.57\textheight
      \markboth{\protect\SectionAtBreak{\thepage}{\thesection}}{}%
    \else\markboth{\protect\RunningSection{\thesection}}{}\fi}%
  \def\subsectionmark##1{}%
  \def\@oddhead{\ifnum\c@page>1
    \vbox{\hbox to\textwidth{\sffamily\footnotesize
      \ifnum\c@page=\getpagerefnumber{contents}\relax
        \textcolor{teal}{\bfseries CONTENTS}\hfill\textcolor{muted}{RESEARCH DRAFT}%
      \else\leftmark\fi}%
      \vskip 6pt{\color{rulecolor}\hrule height .5pt}}\fi}%
  \def\@oddfoot{\vbox{\color{rulecolor}\hrule height .5pt\vskip 8pt
    \hbox to\textwidth{\sffamily\footnotesize
      \hyperref[contents]{\textcolor{muted}{\@title}}\hfill
      \textcolor{teal}{\bfseries\thepage\enspace/\enspace\pageref*{lastpage}}}}}%
  \let\@evenhead\@oddhead\let\@evenfoot\@oddfoot}
\makeatother
\setlist{topsep=4pt,itemsep=2pt,parsep=0pt}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand\EE{\mathbb E}
\newcommand\PP{\mathbb P}
\newcommand\RR{\mathbb R}
\newcommand\NN{\mathbb N}
\newcommand\QQ{\mathbb Q}
\newcommand\FF{\mathbb F}
\newcommand\calC{\mathcal C}

\newcommand\calL{\mathcal L}

\newcommand\calY{\mathcal Y}

\newcommand\calD{\mathcal D}

\newcommand\calK{\mathcal K}
\newcommand\calF{\mathcal F}
\newcommand\ind{\mathbf 1}
\newcommand\tr{\operatorname{tr}}
\newcommand\rank{\operatorname{rank}}
\newcommand\Var{\operatorname{Var}}
\newcommand\Cov{\operatorname{Cov}}
\newcommand\HS{\mathrm{HS}}
\newcommand\op{\mathrm{op}}
\newcommand\Span{\operatorname{span}}
\newcommand\diag{\operatorname{diag}}

\newcommand\He{\operatorname{He}}
\newcommand\arctanh{\operatorname{arctanh}}

\newcommand\diam{\mathbin{\diamond}}
\newcommand\Ip[2]{\langle #1,#2\rangle}
\newcommand\norm[1]{\lVert #1\rVert}

\newcommand\wt[1]{\widetilde{#1}}
\newcommand\wh[1]{\widehat{#1}}

\newcommand\dd{\mathrm d}

\newcommand\hbin{h_2}
\newcommand\hd{h_0}

\newcommand\zsign{\varepsilon}
\newcommand\typ{\operatorname{typ}}

\makeatletter
\renewcommand*\l@section[2]{%
  \ifnum\c@tocdepth>\z@
    \addpenalty{-\@highpenalty}\vskip .51em \@plus\p@
    \@dottedtocline{1}{0em}{2.25em}{\textbf{#1}}{\textbf{#2}}%
  \fi}
\makeatother
\title{Doubly transitive codes achieve capacity in all BMS channels}
\author{Francisco Pernice}
\date{30 December 2026}
\makeatletter
\renewcommand{\maketitle}{%
  \noindent{\sffamily\bfseries\color{teal}INFORMATION THEORY\hfill RESEARCH DRAFT\ \ /\ \ \MakeUppercase{\@date}}\par
  \vspace{.75em}
  {\noindent\raggedright\color{ink}\bfseries\LARGE
    \rightskip=.24\linewidth plus 1fil\relax
    \@title\par}
  \ifx\@author\@empty\else
    \vspace{.4em}\noindent{\large\bfseries\@author}%
    \quad\href{mailto:franpernice@gmail.com}{\texttt{franpernice@gmail.com}}\par
  \fi
  \vspace{.65em}}
\makeatother
\renewenvironment{abstract}{\noindent\textbf{Abstract.}\enspace\ignorespaces}{\par}
\begin{document}
% ---------- cover ----------
\maketitle
\begin{abstract}
A binary linear code $\calC \le \FF_2^N$ is doubly transitive if the group $G\le S_N$ of coordinate permutations that preserve the code acts transitively on $[N]$ and, for each $i\in[N]$ and $j,k\in[N]\setminus\{i\}$, there is a $\pi\in G$ such that $\pi i=i$ and $\pi j=k$. We show that for every sequence of such codes with blocklengths tending to infinity and rates converging to $R\in[0,1]$, the block error probability under maximum a posteriori (MAP) decoding tends to zero on every binary-input memoryless symmetric (BMS) channel of capacity greater than $R$. Hence such sequences achieve capacity universally across all BMS channels, including the binary symmetric channel. This resolves a question that remained open after Kudekar et al.~\cite{paper} proved the corresponding bit-MAP result for the binary erasure channel.

\smallskip\noindent The result was obtained almost entirely by GPT 6.3 Astra working in Persistent mode, with minimal involvement of the human author beyond setting the starting direction.
\end{abstract}

\section{The theorem and the proof strategy}\label{sec:start}
Let $C=C_n\le\FF_2^n$ be a binary linear code. Send a uniform word $X$ through independent copies of a fixed binary-input memoryless symmetric (BMS) channel $W$ with output $Y$. Write $P_{\rm B}(C,W)$ for the least probability of failing to recover the entire word, attained by maximum a posteriori (MAP) decoding. Rates and capacities are in bits per use. Other logarithms and entropies are natural unless specified.

\begin{thm}\label{thm:main}
Suppose $n\to\infty$ and the coordinate automorphism group of each $C_n$ is transitive on ordered pairs of distinct coordinates. If
\[
            R=\limsup_n\frac{\dim C_n}{n}<\operatorname{cap}(W),
\]
then for every fixed $A>0$,
\[
             P_{\rm B}(C_n,W)=o(n^{-A}).
\]
The maximum bit-MAP error probability and $H(X\mid Y)$ obey the same bound.
\end{thm}

\paragraph{Binary symmetric channel.}
For crossover probability $p$, the hypothesis on rates is $R<1-h_2(p)$, with $h_2$ binary entropy in bits. The result allows any sequence of growing lengths. It concerns optimal decoding at a fixed strict gap.

\paragraph{Refinements.}
Corollary~\ref{cor:weaker} weakens the symmetry hypothesis to transitivity and a doubly transitive action supported on a positive fraction of the coordinates. Corollary~\ref{cor:exponent} gives the distance bound. Corollary~\ref{cor:polylog} shows that $P_{\rm B}=o(\exp(-(\log n)^b))$ for every fixed $b>0$.

\paragraph{Status.}
This manuscript contains the bit argument and the passage to blocks. It is a proposed proof for mathematical review. It uses the group classification and the cited representation results in Sections~\ref{sec:classify}, \ref{sec:shear} and \ref{sec:rankone}.

\clearpage
\phantomsection\label{contents}
\begingroup\small
\tableofcontents
\endgroup
\vspace{1.2em}
\noindent{\sffamily\bfseries\color{teal}HOW TO READ THE PROOF}\par\smallskip
\noindent The only input about decoding in Sections~\ref{sec:regular}--\ref{sec:transport} is that bit error vanishes on a slightly worse channel. Readers interested in the passage to blocks can start there. The proof of that input in Sections~\ref{sec:bitstart}--\ref{sec:slice} is independent of the block argument. Terminology and symbols for channel letters are introduced separately in the two parts. The proof uses a continuous degradation for block error and a finite one for bit error.
\clearpage
\subsection*{The two inputs for block recovery}
\paragraph{The bit input.}
Theorem~\ref{thm:bitmain}, proved in Sections~\ref{sec:bitstart}--\ref{sec:slice}, asserts that under the rate hypothesis the bit-MAP error tends to zero if a transitive permutation group of the code satisfies
\begin{equation}\label{eq:orbit}
   \big|\{g j:g i=i\}\big|\ \ge\ \kappa n \qquad(i\ne j)
\end{equation}
for some fixed $\kappa>0$. We use the conclusion on a slightly degraded channel. We require no rate of convergence in this theorem.

% ---------- start ----------
\paragraph{The rank input.}
Write $C_U$ for the subspace of words supported on $U$ (the shortening), identifying it with its restriction to $U$ when useful. Write $C|_U$ for the projection of all words to $U$. The two may have very different dimensions.

\begin{thm}\label{thm:rank}
Let $C=C_n$ be doubly transitive as in Theorem~\ref{thm:main}. Suppose $M=M_n\to\infty$, $M=O(\log n)$ and $\alpha,B>0$ are fixed. Suppose there is a binary subspace $L$ with
\[
  \dim L\le n e^{-\alpha M}
\]
such that, for all but $o(n)$ coordinates $i$, there is a vector $v_i\in C+L$ with
\[
                    v_i(i)=1,\qquad |\operatorname{supp}v_i|\le M^B .
\]
Then $\dim C/n\to1$. The subspace $L$ need not have any symmetries.
\end{thm}

\begin{prop}\label{prop:reduce}
Let $C_n$ be transitive. Assume the bit-MAP error tends to zero on every fixed degradation of $W$ of capacity greater than $R$, where $R<\operatorname{cap}(W)$. If the block conclusion of Theorem~\ref{thm:main} fails, there is a subsequence satisfying the hypotheses on $M,L,v_i$ of Theorem~\ref{thm:rank}, with $L$ a coordinate subspace.
\end{prop}

\begin{proof}[Proof of Theorem~\ref{thm:main} given these inputs]
Double transitivity gives \eqref{eq:orbit} with orbit size $n-1$. Thus Theorem~\ref{thm:bitmain} gives the hypothesis of Proposition~\ref{prop:reduce}. Failure would imply a subsequence of rate tending to one by Theorem~\ref{thm:rank}, contrary to the strict gap. Each bit can be estimated by the corresponding bit of the block estimate. For block error $p$, Fano's inequality bounds the conditional entropy by $(h_2(p)+np)\log 2$, with the claimed decay.
\end{proof}

\paragraph{Why symmetry matters.}
Coordinate transitivity alone fails even for bit error. The length-$2m$ code $(u,u)$, $u\in\FF_2^m$, is invariant under the regular cyclic shift group. On a BSC with $p=0.1$ its rate $1/2$ is below capacity. Each independent pair gives bit error $p^2+p(1-p)=p$ and the optimal block success probability is $(1-p)^m$. For bit error \eqref{eq:orbit} suffices. The rank theorem uses double transitivity. Corollary~\ref{cor:weaker} shows that for block decoding it suffices to have this action on a positive fraction of the coordinates, fixing the others, together with transitivity on the whole code.

% ---------- regular ----------
\section{The channel path and a regular time}\label{sec:regular}
Assume the hypotheses and failure in Proposition~\ref{prop:reduce}. On a subsequence we may suppose $P_{\rm B}(C,W)\ge n^{-a}$ for some fixed $a>0$, increasing $a$ to absorb a constant. This lower bound persists on all degradations. Identify the binary word with its sign vector $X\in\{\pm1\}^n$, writing addition of words as coordinatewise multiplication. For signs we use $C^\pm$ for the set of codewords.

\paragraph{A convenient degradation.}
Write $\mu$ for the uniform probability measure on $[-1,1]$. We may degrade $W$ to a channel on this interval with density $1+x r(y)$ relative to $\mu$ at input $x=\pm1$, where $r$ is odd, continuously differentiable, not identically zero, and $\norm r_\infty<1$. We may also choose $T>0$ such that the channels
\begin{equation}\label{eq:channel}
           W_t(\dd y\mid x)=(1+x r_t(y))\mu(\dd y),
             \qquad r_t=e^{-t}r,\qquad 0\le t\le T
\end{equation}
all have capacity greater than $R$.

Indeed, for a fair input to $W$, take the magnitude and sign of its posterior mean, breaking ties fairly. Symmetry makes the magnitude independent of the input, and at magnitude $u$ the sign is correct with probability $(1+u)/2$. This statistic preserves the posterior. Bin the magnitudes into short intervals and keep the sign. Each bin now has reliability equal to its conditional mean. By continuity of binary entropy, the capacity loss can be made arbitrarily small. An additional sign flip of sufficiently small probability makes all reliabilities strictly less than one. Assign the positive bins in order of reliability to consecutive intervals in $[0,1]$ with lengths equal to their probabilities, and use reflected intervals for the negative signs. Drawing uniformly within the indicated interval gives the required form with $r$ initially a step function. Finally apply a small smooth symmetric displacement with reflection at the endpoints. Its kernel is symmetric in the two arguments and commutes with reflection about zero. It preserves $\mu$ and smooths $r$ by convolution of its evenly reflected extension at the endpoints. The smoothed function tends to the step function in $L^1(\mu)$ as the displacement vanishes. The capacity in bits is
\[
       1-\int h_2((1+r(y))/2)\,\mu(\dd y),
\]
where $h_2$ is binary entropy in bits. This gives the claim by continuity, taking $T$ small. We use natural logarithms below.

The path \eqref{eq:channel} can be realized by replacing each letter by an independent sample from $\mu$ at rate one, without reporting the replacements.

Let $Y_t$ be the observations at time $t$. Write
\[
 \ell_t(y)=\arctanh r_t(y),\qquad
 P_{t,y}(x)=\PP(X=x\mid Y_t=y)
     \ \propto\ \exp\langle\ell_t(y),x\rangle,\quad x\in C^\pm,
\]
with $\ell_t$ applied componentwise to vectors. Define
\[
 m_j(t)=\EE[X_j\mid Y_t],\quad v_j(t)=1-m_j(t)^2,\quad
 q(t)=\EE v_j(t),\quad S(t)=nq(t),\quad H(t)=H(X\mid Y_t).
\]
The value of $q(t)$ does not depend on $j$ by transitivity. All three scalar quantities $q,S,H$ are nondecreasing by degradation. Since the conditional bit error is $(1-|m_j|)/2$, the bit assumption at $T$ and a union bound on the vector of bit decisions give
\begin{equation}\label{eq:qrange}
                  n^{-a-1}\le q(0)\le q(T)=o(1).
\end{equation}
We use $c,C_0,C_1,\ldots$ for positive constants that can change between estimates and are independent of $n$ and time along the path.

\subsection{Small posterior variances}
We record a uniform estimate. It uses products of posterior words, related to the interpolation of Hassani et al.\ \cite{hassani}. Its role will be to control the total entropy of coordinates of very small conditional variance.

\begin{lem}\label{lem:moment}
For some $\beta>0$, uniformly on the path,
\begin{equation}\label{eq:moment}
            \EE v_j(t)^{1-\beta}\le C_0 q(t).
\end{equation}
In particular, $\EE[v_j(t)\ind_{\{v_j(t)\le b\}}]\le C_0 b^\beta q(t)$.
\end{lem}
\begin{proof}
For fixed $t,Y_t$, let $\nu$ be the posterior. For odd $k\ge3$ the product of $k$ independent posterior sign vectors has a law $\nu_k$ on the code, with means $m_j^k$. It is a mixture of translates of $\nu$, so its entropy is at least that of $\nu$. From nonnegativity of $D(\nu_k\Vert\nu)$ and the displayed likelihood in Section~\ref{sec:regular} we obtain
\[
                     \sum_j\ell_t(Y_{t,j})(m_j-m_j^k)\ge0.
\]
Taking expectations and using transitivity gives $\EE[\ell_t(Y_{t,j})(m_j-m_j^k)]\ge0$ at a single site.

Omit that observation. By exchanging signs at the site in the calculation we can take the prior mean to be $u\ge0$, since $k$ is odd. Set $d=1-u$. Conditional on the other letters, $r_*=|r_t(Y_{t,j})|$ has a fixed distribution independent of them. At $r_*=z$ the two signs have probabilities $(1\pm zu)/2$ and the new means are $m_\pm=(u\pm z)/(1\pm zu)$, with an immaterial fair sign at $z=0$. We have
\[
    (1\pm zu)(m_\pm-m_\pm^k)=d(1\mp z)\sum_{l=1}^{k-1}m_\pm^l .
\]
If $d\le c_0/k$ for a sufficiently small constant $c_0$, all the powers in both sums lie in $[1-C_0c_0,1]$. The mean contribution after averaging the sign is therefore at most
\[
      \frac{d(k-1)}2\,\arctanh(z)\,(-2z+C_0c_0).
\]
Since $\EE[z\arctanh(z)]$ is bounded below and $\arctanh(z)$ is bounded, the average over $z$ is at most $-c k d$ for small enough $c_0$. When $d>c_0/k$ the contribution is bounded above by a constant. Thus
\[
            \EE[d\ind_{\{d\le c_0/k\}}]\le (C_0/k)\PP(d>c_0/k).
\]
For $0<b\le c_0/3$ choose the largest odd $k\le c_0/b$. This gives
$\EE[d\ind_{\{d\le b\}}]\le C_0 b\PP(d>b)$.
Integrate against $b^{-1-\beta}\dd b$ up to $b_0=c_0/3$. For $0<\beta<1$ this gives
\[
 \frac{\EE d^{1-\beta}-b_0^{-\beta}\EE d}{\beta}
              \le \frac{C_0}{1-\beta}\EE d^{1-\beta}.
\]
Choose $\beta$ small and absorb the right side. Finally $v_j(t)$ is comparable to $d$ pointwise, by the uniform likelihood bounds. This proves \eqref{eq:moment}.
\end{proof}

\subsection{Earlier observations as a test of information}

\begin{lem}\label{lem:info}
Let $0<h\le t\le T$ and $u=t-h$. Couple $Y_u,Y_t$ by the refresh process above. Let $D$ be any finite-valued random variable drawn using $(X,Y_t)$ and independent randomization, conditionally independent of $Y_u$ given $(X,Y_t)$. Then
\begin{align}
 I(X;D\mid Y_t)&\ge c h\left(\EE\big\|\EE[X\mid Y_t,D]-m(t)\big\|_2^2
                              -S(t)+S(u)\right),\label{eq:info}\\
 H(t)&\ge c h\,S(t-h).\label{eq:ent}
\end{align}
\end{lem}
\begin{proof}
Conditional on $X,Y_t=y$ the earlier letters are independent. At site $j$ with $X_j=x$, the law has an atom at $y_j$ (no refresh) and continuous part of density
\[
      (1-e^{-h})\,\frac{1+x r_u(z)}{1+x r_t(y_j)}
\]
relative to $\mu(\dd z)$. This follows by splitting the joint law according to whether a refresh occurred. Let $K_b$ be its mixture when the sign $x$ has mean $b$. For any $b,b'\in[-1,1]$,
\[
               D_{\rm KL}(K_b\Vert K_{b'})\ \ge\ c h(b-b')^2 .
\]
Indeed the two continuous densities are bounded above by $C_0 h$. Their difference is
\[
        (1-e^{-h})(b-b')\,\frac{r_u(z)-r_t(y_j)}{1-r_t(y_j)^2}.
\]
The integral of $(r_u(z)-r_t(y_j))^2$ is bounded below by $\int r_u^2\,\dd\mu\ge c>0$, since $r_u$ is odd. Relative entropy dominates the integral of the squared difference of square roots, and keeping just the continuous part proves the bound.

By conditional data processing $I(X;D\mid Y_t)\ge I(Y_u;D\mid Y_t)$. In the chain rule for the latter, let $\calF_j$ consist of $Y_t$ and $Y_{u,1},\ldots,Y_{u,j-1}$. The law at site $j$ given $\calF_j$ or $(\calF_j,D)$ is precisely the mixture above with the corresponding posterior mean. Thus the lower bound sums to
\[
 c h\sum_j\EE\left(\EE[X_j\mid\calF_j,D]-\EE[X_j\mid\calF_j]\right)^2.
\]
The $j$th square in expectation is the difference of the two expected conditional variances, coarser minus finer. The first variance is at least in expectation that given $(Y_u,Y_t)$, which equals the one given $Y_u$. The second is at most in expectation that given $(Y_t,D)$. Summing and using orthogonal projection gives \eqref{eq:info}. Taking $D=X$ gives \eqref{eq:ent}.
\end{proof}

\begin{lem}\label{lem:time}
Fix $K>0$. There exists $t=t_n\in[T/2,3T/4]$ such that with $M=\log(1/q(t))$,
\begin{align}
   H(t)&\ge c M^{-2} S(t),\label{eq:H}\\
   S(t)-S(t-M^{-K-2})&\le M^{-K} S(t).\label{eq:reg}
\end{align}
Here $M\to\infty$ and $M=O(\log n)$.
\end{lem}
\begin{proof}
By \eqref{eq:qrange} the two assertions on $M$ hold uniformly. Put $f(t)=-\log q(t)$. It is nonincreasing and continuous by the finite posterior formula and dominated convergence at each $n$. Divide the time interval into intervals where $l\le f<l+1$ for integers $l$. From each nonempty interval discard the initial length $l^{-2}$ or the entire interval if shorter. On what remains the integral of $f(t-s)-f(t)$ is at most $s$ for $s\le l^{-2}$, by monotonicity and variation at most one within that level. The portion where the difference for $s=l^{-2}$ exceeds $\log 2$ has length $O(l^{-2})$. The same is true where the difference for $s=l^{-K-2}$ exceeds $(l+1)^{-K}$, by Markov's inequality. Since the smallest level tends to infinity the total discarded length is $o(1)$. At a remaining time the desired shifts are no larger than the tested ones. The first test gives $S(t-M^{-2})\ge S(t)/2$, hence \eqref{eq:H} by \eqref{eq:ent}. The second gives \eqref{eq:reg} by $1-e^{-z}\le z$.
\end{proof}

% ---------- approx ----------
\section{A Lipschitz approximation of the posterior mean}\label{sec:approx}

We need to perturb a noise vector by Euclidean distance of order $\sqrt M$. A pointwise Lipschitz bound for the posterior mean itself could grow with the block length. We modify the posterior using the transmitted word. This modification is only for the analysis.

\begin{prop}\label{prop:approx}
Fix $P>0$. Choosing $K$ sufficiently large in Lemma~\ref{lem:time}, at the time $t$ of that lemma there is a vector $b=b(Y_t,X)\in[-1,1]^n$ satisfying
\begin{equation}\label{eq:approx}
                    \EE\norm{b-m(t)}_2^2\le M^{-P} S(t).
\end{equation}
Moreover, writing $Z=X Y_t$ for the componentwise product, $X b=\wt b(Z)$ where $\wt b$ commutes with all coordinate automorphisms of $C$ and is Lipschitz in Euclidean norm with constant at most $C_0 M^{2K+3}$. The coordinates of $Z$ are independent with law $(1+r_t)\,\dd\mu$.
\end{prop}

\begin{proof}
Suppress the time index and set $\lambda=M^{-2K-3}$. For $y$ and a word $x$ let $\nu_{y,x}$ minimize over probability laws $\nu$ on $C^\pm$ the quantity
\begin{equation}\label{eq:prox}
       D_{\rm KL}(\nu\Vert P_{t,y})
              +\frac\lambda2\left\|\sum_{w}w\,\nu(w)-x\right\|_2^2 .
\end{equation}
Let $b(y,x)$ be its mean. Strict convexity gives uniqueness. Since $P_{t,y}$ is strictly positive, adding a small mass to a zero entry would decrease the objective by the one-sided derivative of $z\log z$ at zero, so the minimizer has full support. With
\[
            F(s)=\log\sum_{w\in C^\pm}\exp\langle s,w\rangle
\]
the first-order condition gives
\begin{equation}\label{eq:fixed}
         b(y,x)=\nabla F\big(\ell_t(y)+\lambda(x-b(y,x))\big).
\end{equation}
For fixed $x$ take differences between two solutions with fields $\ell,\ell'$. Monotonicity of the gradient of the convex $F$ gives
\[
              \lambda\norm{b-b'}_2^2
                 \le\langle b-b',\ell-\ell'\rangle.
\]
This yields a Lipschitz constant $C_0/\lambda$ in $y$ since $\ell_t$ has bounded derivative. Multiplication by $x$ permutes the sign code, transforms $P_{t,y}$ into $P_{t,xy}$ and preserves the squared norm on transforming both arguments. Thus $x b(y,x)=b(xy,\ind)=:\wt b(xy)$, where $\ind$ is the all-positive word. Uniqueness gives permutation equivariance as well. The law of $Z$ follows from oddness of $r_t$.

To prove \eqref{eq:approx}, sample $X'$ from $\nu_{Y_t,X}$ with fresh randomization. Comparison in \eqref{eq:prox} with the unmodified posterior gives
\begin{equation}\label{eq:KL}
 I(X;X'\mid Y_t)\le\EE D_{\rm KL}(\nu_{Y_t,X}\Vert P_{t,Y_t})
           \le \frac{\lambda}{2}\EE\norm{X-m}_2^2
           = \frac{\lambda}{2} S .
\end{equation}
The first inequality is the chain rule for relative entropy, since replacing the reference by the conditional law of $X'$ given $Y_t$ can only decrease the expected divergence. Retaining the quadratic term of \eqref{eq:prox} and dropping the divergence instead gives $\|b-X\|_2^2\le\|m-X\|_2^2$. Expanding and conditioning on $(X,Y_t)$ then yields
\begin{equation}\label{eq:cross}
         \EE\|b-m\|_2^2
          \le 2\,\EE\langle X-m,X'-m\rangle .
\end{equation}
Apply Lemma~\ref{lem:info} to $D=X'$ with $h=M^{-K-2}$. By \eqref{eq:KL} and \eqref{eq:reg},
\begin{equation}\label{eq:learn}
   \EE\left\|\EE[X\mid Y_t,X']-m\right\|_2^2
       \le \left(M^{-K}+C_0\lambda/h\right) S\le C_1 M^{-K} S .
\end{equation}

For a cutoff $\eta=M^{-D_0}$, the absolute contribution of the sites $v_j\le\eta$ to the expected inner product in \eqref{eq:cross} is at most
\[
  2\sum_j\EE\left[\ind_{\{v_j\le\eta\}} |X_j-m_j|\right]
      =2\sum_j\EE\left[\ind_{\{v_j\le\eta\}} v_j\right]
      \le C_0\eta^\beta S
\]
by Lemma~\ref{lem:moment}. On the remaining sites replace $X$ by $\EE[X\mid Y_t,X']$ inside the expectation. The expected number of these sites is at most $S/\eta$. Cauchy--Schwarz, \eqref{eq:learn} and $|X'_j-m_j|\le2$ bound their contribution by $C_1 M^{-K/2}\eta^{-1/2}S$. First choose $D_0$ with $\beta D_0>P+1$, then choose $K>D_0+2P+2$. Together the bounds give \eqref{eq:approx} for large $n$.
\end{proof}

% ---------- transport ----------
\section{From entropy to a common set of coordinates}\label{sec:transport}

\begin{proof}[Proof of Proposition~\ref{prop:reduce}]
Choose $D_1$ with $\beta D_1/2>4$, set $P>2D_1+4$ and use Proposition~\ref{prop:approx}. At its time $t$ write $S=S(t)=ne^{-M}$ and $\delta=M^{-D_1}$. First form the set
\[
                     A=A(Y_t)=\{j:v_j(t)\ge 2\delta\}.
\]
Given $Y_t=y$, knowledge of the word on the complement of $A(y)$ leaves at most $2^{\dim C_{A(y)}}$ possibilities, because any two completions differ in the shortening. The chain rule and subadditivity therefore give
\[
 H(t)\le(\log 2)\EE\dim C_A+
   (\log 2)\sum_j\EE\left[\ind_{\{v_j<2\delta\}}\,h_2((1+m_j)/2)\right].
\]
Binary entropy at this argument is at most $C_0 v_j^{1-\beta/2}$, by its behavior at the endpoints. The sum is at most $C_1\delta^{\beta/2}S$ by Lemma~\ref{lem:moment}, hence $o(S/M^2)$. In view of \eqref{eq:H},
\begin{equation}\label{eq:dimA}
                         \EE\dim C_A\ge c S/M^2 .
\end{equation}

Map a standard normal vector $G$ to $Z$ coordinate by coordinate by the standard normal distribution function followed by the quantile function of $(1+r_t)\,\dd\mu$. This map is uniformly Lipschitz in Euclidean norm because the latter density is bounded below. Equivalently, one can recover $G$ almost surely from $Z$ in the original experiment. Let
\[
 f_j(G)=1-\wt b_j(Z)^2=1-b_j(Y_t,X)^2,\quad
 U(G)=\{j:f_j(G)\ge\delta\},\quad U^+(G)=\{j:f_j(G)\ge\delta/2\}.
\]
The vector $f$ has Lipschitz constant at most $C_0 M^{2K+3}$. By \eqref{eq:approx},
\begin{align*}
   \EE\|f-v\|_2^2 &\le 4 M^{-P}S,\\
   \EE|A\setminus U| &\le 4\delta^{-2} M^{-P} S =o(S/M^2),\\
   \EE|U^+| &\le 4S/\delta+64\delta^{-2} M^{-P} S .
\end{align*}
The last bound splits according to $v_j\ge\delta/4$. Each lost coordinate costs at most one dimension in a shortening. Thus \eqref{eq:dimA} implies $\EE\dim C_U\ge c S/M^2$.

For each site $i$ define the closed set
\[
   E_i=\{g\in\RR^n:\text{some }w\in C_{U(g)}\text{ has }w_i=1\}.
\]
It is a finite union of closed threshold events. At any $g$ the number of sites in the support of $C_{U(g)}$ is at least its dimension. By transitivity, equivariance of $f$ and invariance of the Gaussian law,
\[
         \PP(G\in E_i)\ge c\,e^{-M}/M^2\ge e^{-2M}
                         \quad\text{for every }i .
\]

\paragraph{A simultaneous choice.}
For a Euclidean $1$-Lipschitz function $h$ of a standard Gaussian, each tail about its mean at distance $u$ is bounded by $\exp(-2u^2/\pi^2)$. To see this for smooth $h$, use an independent copy $G'$ and write $G_s=G\cos s+G'\sin s$. Jensen first bounds the exponential moment of $\lambda(h(G')-\EE h(G'))$ by that of $\lambda(h(G')-h(G))$. Write this difference using the integral of $\langle\nabla h(G_s),G_s'\rangle$ over $[0,\pi/2]$. Jensen over uniform $s$ now bounds the moment by $\exp(\lambda^2\pi^2/8)$, since $G_s'$ is standard normal independent of $G_s$. Approximation by smooth convolution and exponential Markov give the claim.

The distance to $E_i$ is $1$-Lipschitz. Its lower tail at zero implies its mean is at most $\pi\sqrt M$, and the upper tail gives
\[
      \PP\{\operatorname{dist}(G,E_i)>2\pi\sqrt M\}\le e^{-2M}.
\]
Also $\EE |U^+|=o(n e^{-M/2})$. Applying Markov's inequality to the number of failed sites and to $|U^+|$ gives a single $g$ with
\[
    |U^+(g)|\le n e^{-M/2},\qquad
    \operatorname{dist}(g,E_i)\le 2\pi\sqrt M
                   \quad\text{for all but }o(n)\text{ sites }i .
\]
For each such $i$ choose $g_i\in E_i$ within that distance and a corresponding binary word $w^{(i)}$ with $w^{(i)}_i=1$. By the gap between thresholds,
\[
     |U(g_i)\setminus U^+(g)|
       \le 4\delta^{-2}\norm{f(g_i)-f(g)}_2^2
       \le C_0 M^{2D_1+4K+7}.
\]
Let $L$ be the coordinate space supported on $U^+(g)$. Zero the entries of $w^{(i)}$ on $U^+(g)\setminus\{i\}$. The resulting vector belongs to $C+L$, has a one at $i$, and has weight bounded by a fixed power of $M$. This proves Proposition~\ref{prop:reduce}.
\end{proof}

The analytic reduction uses transitivity only for uniformity of the single-site estimates and for the probability of $E_i$. In the rest of the proof the channel and the probability law of $U$ play no role.

\subsection*{What remains to be ruled out}
The vector through coordinate $i$ has two parts. The first is contained in one common set $U^+(g)$, of size at most $n e^{-M/2}$. Its entries may depend arbitrarily on $i$. The other part has size at most a fixed power of $M$ and includes the marked entry after the deletion above. Only this second part forms the column $v_i$ of the matrix used below. In particular, no union bound over codewords or over the possible choices of the common set is needed.

Here is how the sizes enter the rank argument. With $d_*=\lceil(\log M)^4\rceil$ we have
\[
     2^{O(d_*)}\dim L=o(n),\qquad
     (\log M)^b=o(\log n)\quad\text{for every fixed }b.
\]
In the affine line case we can therefore multiply $L$ by a space of dimension $2^{d_*}$ at negligible cost. For the shear and quadratic-form cases we can afford $2^{O(d_*)}$ different images of this small space. These comparisons depend on $M$ tending to infinity, even arbitrarily slowly. They explain why the qualitative bit theorem is enough.

\paragraph{Relative rank loss.}
For a code of dimension $r$ invariant under a transitive group on $N$ coordinates, deleting $\epsilon N$ columns of any generator matrix lowers the rank by at most $\epsilon r$, as shown in \eqref{eq:rate}. In the shear argument $r$ can itself be a vanishing fraction of $N$. The bound relative to $r$ is what allows the images to be added in Section~\ref{sec:shear}.

% ---------- classify ----------
\clearpage
\section{The group list and the odd translation cases}\label{sec:classify}
We now prove Theorem~\ref{thm:rank}. Throughout the proof fix a doubly transitive group $\Gamma$ of the code. Put $k=\lceil M^B\rceil$ and let $A$ be the $n$ by $n$ binary matrix of columns $v_i$, with a zero column for every exceptional $i$. Call $i$ marked if $v_i(i)=1$. In particular $k=n^{o(1)}$. A basis chosen among the columns has to cover every marked site. Thus
\begin{equation}\label{eq:lower}
          \dim C\ \ge\ \rank A-\dim L
                 \ \ge\ (n-o(n))/k-ne^{-\alpha M}\ \ge\ n/(2k)
\end{equation}
for large $n$. We may extend scalars to any field of characteristic two, preserving ranks, sums, intersections and the dimensions of shortenings.

For any transitive code and any nonempty subset $U$,
\begin{equation}\label{eq:rate}
                     \frac{\dim C_U}{|U|}\le\frac{\dim C}{n}.
\end{equation}
In fact choose an information set $I$ of size $\dim C$ on which restriction is injective. Then $\dim C_U=\dim C_{gU}\le|I\cap gU|$ for all $g\in\Gamma$. Average over $g$. Another consequence we will use is that, for a transitive space of dimension $r$ on $N$ sites, deletion of $s$ sites lowers its projected dimension by at most $rs/N$. The kernel is the shortening to the deleted set.

\subsection{Classification input}

We use the classification of finite doubly transitive permutation groups, including Hering's classification of transitive linear groups. See Dixon and Mortimer \cite[Section 7.7]{dm} for the permutation groups and \cite[Lemma 3.3]{cvz} for the linear list. We state exactly the unbounded-degree cases used. The finitely many exceptional degrees do not affect the assertion.

\begin{enumerate}[label=(\alph*)]
\item In the affine case the group contains all translations of an elementary abelian group $V$, and the point stabilizer acts linearly and transitively on $V\setminus\{0\}$. In characteristic two, after choice of field structure over $\FF_q$, it is contained in $\Gamma L_1(q)$ on a line, contains $\mathrm{SL}_d(q)$ on $\FF_q^d$ for $d\ge2$, contains $\mathrm{Sp}_{2d}(q)$ on its natural space, or contains $G_2(q)$ on its natural six-dimensional module. The notation $\Gamma L$ allows field automorphisms as well as linear maps.
\item In the other cases the group contains one of the following in the indicated action.
\begin{itemize}
 \item The alternating group on its natural points.
 \item $\mathrm{PSL}_d(q)$ on the points of projective $(d-1)$-space, $d\ge2$.
 \item $\mathrm{Sp}_{2d}(2)$ on the quadratic forms of either fixed type with a prescribed nondegenerate alternating polar form.
 \item $\mathrm{PSU}_3(q)$ on the Hermitian unital, of degree $q^3+1$.
 \item $\mathrm{Sz}(q)$ on the Suzuki ovoid, of degree $q^2+1$.
 \item The small Ree group $\prescript{2}{}{G}_2(q)$ on the Ree unital, of degree $q^3+1$.
\end{itemize}
\end{enumerate}
The projective hyperplane action, when described dually, uses the same argument. We need only the specified subgroups, so adjoining further automorphisms does not change the deductions.

It suffices to prove convergence to one in each family, passing to a subsequence if necessary. By \eqref{eq:lower} there is a nonconstant word. In the alternating case its orbit contains all words of that weight, since the set stabilizer in the symmetric group contains an odd permutation for $n\ge3$. Differences include every weight-two word, giving dimension at least $n-1$.

\subsection{Odd order translations}
For the affine case with $|V|$ odd extend scalars to an algebraic closure of $\FF_2$. The additive characters form a basis of functions on $V$ and projection onto each is a weighted average of translations. The point stabilizer is transitive on nontrivial characters. Indeed it has the same number of orbits on the dual space as on $V$, by orbit counting and equality of the fixed-space dimensions of each matrix and its inverse transpose. Identifying the dual with the character group proves the claim. The orbit of a nontrivial character occurring in the code therefore gives dimension at least $n-1$.

In the projective case put $V=\FF_q^{d-1}$ for the affine chart of size $N=q^{d-1}\ge n/2$. Chart translations are induced by determinant-one matrices fixing infinity pointwise. For $d\ge3$ the group on the chart includes $\mathrm{SL}_{d-1}(q)$, and for $d=2$ it includes scalar multiplication by all nonzero squares. There is a word nonconstant on the chart by double transitivity. For $q$ odd and $d\ge3$, subtracting a suitable translate gives a nonzero word in $C_V$, nonconstant since its sum is zero and $N$ is odd. The character argument applies to $C_V$ since $\mathrm{SL}_{d-1}(q)$ is transitive on nonzero vectors. Now \eqref{eq:rate} proves the claim.

\subsection{An intersection bound and the odd projective line}
The following calculation permits a subspace of rank $o(n/k^2)$ in a bilinear orthogonality argument. For a permutation $\sigma$ write it also for its permutation matrix.

\begin{lem}\label{lem:pair}
For every permutation $\sigma$ of the $n$ sites, the rank of the pairing $(c,c')\mapsto c^{\mathsf T}\sigma c'$ on $C\times C$ is at least $c_0 n/k^2$ for some absolute $c_0>0$ and large $n$.
\end{lem}
\begin{proof}
Let $g$ be uniform in $\Gamma$, put $\pi=\sigma g$ and consider $A^{\mathsf T}\pi A$. Its rank is at most the stated pairing rank plus $2\dim L$. To see this write $A=A_C+A_L$ by decomposing each column, and separate the terms $A_L^{\mathsf T}\pi A$ and $A_C^{\mathsf T}\pi A_L$. Then use $gC=C$.

At position $(\pi i,i)$ there is a one if $i,\pi i$ are marked and the two supports $\pi\operatorname{supp}v_i$ and $\operatorname{supp}v_{\pi i}$ intersect just at $\pi i$. Conditional on $\pi i$ the chance of an extra intersection is at most $k^2/(n-1)$ by double transitivity. Thus the expected number of missing ones in these $n$ positions is $o(n)$. The expected total number of nonzero entries is at most $nk^2$, since for any row and column the expected intersection size is at most $k^2/n$ by transitivity. Choose $g$ retaining at least $n/2$ of the designated ones with at most $4nk^2$ nonzero entries.

Permute rows so the designated entries are diagonal. On the retained indices join two distinct indices when either cross entry is nonzero. This graph has at most $4nk^2$ edges and an independent set of size at least $c_1 n/k^2$. Indeed, in a random ordering take vertices preceding all their neighbors and use Cauchy--Schwarz on the sum of $1/(1+\deg)$. The corresponding submatrix is an identity. Since $\dim L=o(n/k^2)$ this proves the lemma.
\end{proof}

For $d=2$ and $q$ odd the projection $C|_V$ on $V=\FF_q$ admits all translations and the square scalars. The nontrivial additive characters, indexed by $\FF_q^*$ through the trace pairing, split into two orbits of square scalars. If both are present, $\dim C\ge q-1$. Otherwise choose a dilation $\sigma$ on $V$, fixing infinity, that takes the possible single orbit of character indices into the negative of the other orbit. Such a dilation exists since nonzero scalars act transitively on the two cosets. Two characters with indices $a,b$ pair to zero unless $a+b=0$. Hence the pairing on the chart has rank at most one from the constant character. Infinity adds at most one more. This contradicts Lemma~\ref{lem:pair}.

For $d=2$ and $q$ even the chart projection is invariant under the full affine group of the field. Projecting the columns marked inside the chart preserves their marked entries and sparsity, and the exceptional point changes the dimensional allowance by at most a constant factor. We treat this projection together with the affine line in Section~\ref{sec:field}.

% ---------- interp ----------
\section{Interpolation over a large binary field}\label{sec:interp}
We need interpolation on a fixed set of $k$ or fewer field points, with high probability for each such set separately. This will be applied to different column supports by linearity of expectation. The multiplier space will have dimension $e^{o(M)}$.

\subsection{Dimension growth under multiplication}\label{sec:growth}

In this subsection the field $K$ is arbitrary. Products of vectors on a finite set $S$ are coordinatewise, and products of spaces denote the linear span of all products. For $P\le K^S$ write $P_A$ for the vectors vanishing off $A$, and $P|_A$ for restriction to $A$. Put
\[
        c(P)=\max_{\varnothing\ne A\subseteq S}\frac{\dim P_A}{|A|}.
\]
When $P\ne0$, take $A$ attaining this maximum and put $E=P_A|_A$. Thus $E$ has rate $c(P)$ and no shortening of $E$ has higher rate.

\begin{lem}\label{lem:tensor}
If $P$ and $Q$ are spaces on finite sets, then $c(P\otimes Q)\le c(P)c(Q)$.
\end{lem}
\begin{proof}
Consider a subspace $F$ of the tensor product with support $U$. Its members are matrices with columns in $P$ and rows in $Q$. Let $r_i$ be the dimension of the space of possible rows at $i$. Then $\sum_i r_i\le c(Q)|U|$ by shortening $Q$ to the respective rows of $U$.

Select a basis of coordinate evaluations on $P$ greedily in order of increasing $r_i$. For every $z\ge0$, the number selected with $r_i>z$ equals $\dim P_{\{i:r_i>z\}}$, since the span of all cheaper evaluations has this codimension. This is at most $c(P)|\{i:r_i>z\}|$. Integrating shows that the selected rows, which determine a matrix in $F$, have total dimension at most $c(P)\sum_i r_i$.
\end{proof}

We use a linear version of the minimal-growth argument of Petridis \cite{petridis}. The role of different factors is related to the sumset estimates in \cite{gmr}. We give the full argument over the coordinate algebra.

\begin{lem}\label{lem:growth}
Let $E\ne0$ be a subspace of $K^A$. Suppose $V_1,\ldots,V_l$ are spaces containing the constants on $A$, and $V_1\cdots V_l=K^A$. Then
\[
       \prod_{i=1}^l\frac{\dim(V_i E)}{\dim E}\ \ge\ \frac1{c(E)} .
\]
\end{lem}
\begin{proof}
First consider arbitrary multiplier spaces $U_i$ on a common finite set, weights $a_i>0$, and a nonzero space $D$. Choose a nonzero $F\le D$ minimizing
\[
       \lambda=\frac{\sum_i a_i\dim(U_i F)}{\dim F}.
\]
This is possible since there are only finitely many choices of the dimensions. For any multiplier space $M$ we claim
\begin{equation}\label{eq:min}
                \sum_i a_i\dim(U_i M F)\le\lambda\dim(M F).
\end{equation}
Build $M$ one vector at a time. When adjoining $v$ to the preceding space $M_0$, put $F_0=\{x\in F:vx\in M_0 F\}$. The increase on the right is $\lambda(\dim F-\dim F_0)$. The dimension increase for term $i$ on the left is at most $\dim U_iF-\dim U_iF_0$, since $v U_iF_0\subseteq U_i M_0 F$. The weighted sum of these bounds is at most the increase on the right by minimality, also if $F_0=0$. This proves \eqref{eq:min} starting from the zero space.

Set $b_i=\dim(V_i E)/\dim E$. For a positive integer $d$ take $D=E^{\otimes d}$, $U_i=V_i^{\otimes d}$ and $a_i=b_i^{-d}$. Testing with $D$ gives $\lambda\le l$. Iterate \eqref{eq:min} for $l$ factors, starting with the constants. The sum of $\dim(U_{i_1}\cdots U_{i_l}F)$ over ordered choices, weighted by $a_{i_1}\cdots a_{i_l}$, is at most $l^l\dim F$. In each of the $l!$ orders using all indices exactly once the multiplier space is $K^{A^d}$. The resulting dimension is $|\operatorname{supp} F|\ge\dim F/c(E)^d$ by Lemma~\ref{lem:tensor}. Consequently
\[
              l!\left(\prod_i b_i\right)^{-d} c(E)^{-d}\le l^l .
\]
Taking $d$th roots and sending $d$ to infinity proves the result.
\end{proof}

\subsection{Interpolation on fixed sets}\label{sec:full}

Let $m\ge c_0\log n$ and $K=\FF_{2^m}$, where $n$ is still the length of the original code. Set
\begin{equation}\label{eq:steps}
              d_*=\lceil(\log M)^4\rceil,\qquad
              V_i=\Span_K(1,x^{2^i})\quad(0\le i<m).
\end{equation}
The functions are evaluated on $K$. In particular $d_*^b=o(m)$ for every fixed $b>0$, and $2^{O(d_*)}=e^{o(M)}$.

\begin{lem}\label{thm:full}
For independent uniform indices $i_1,\ldots,i_{d_*}$ from $\{0,\ldots,m-1\}$ put $V=V_{i_1}\cdots V_{i_{d_*}}$. Then
\[
           \sup_{J\subseteq K,\ |J|\le k}\PP(V|_J\ne K^J)=o(1).
\]
The conclusion is unchanged if the indices are conditioned to be distinct, nonzero and pairwise nonconsecutive.
\end{lem}

\subsection*{A potential for the missing rank}
Let $P\le K^J$ be of full support and write $r_P(A)=\dim(P|_A)$ for $A\subseteq J$. Define
\begin{equation}\label{eq:potential2}
   \Phi(P)=\min\left\{\sum_{x\in J}\log(1/u_x):
       u_x>0,\ \sum_{x\in A}u_x\le r_P(A)\ \text{for all }A\subseteq J\right\}.
\end{equation}
The constant vector $1/|J|$ is feasible for $J\ne\varnothing$ and $u_x\le1$. The minimum is attained since the objective diverges when a coordinate tends to zero. If $P\ne K^J$ then $\Phi(P)\ge\sum_x(1-u_x)\ge1$ at an optimizer.

Choose a nonempty $B\subseteq J$ minimizing $r_P(B)/|B|=\rho$, and set $E=P|_B$. Then $r_E(A)\ge\rho |A|$ for $A\subseteq B$, or equivalently $c(E)=\rho$ in Section~\ref{sec:growth}, since
\[
                 \dim E_A=r_E(B)-r_E(B\setminus A).
\]
Set $P$ for the next step to the space on $J\setminus B$ obtained by requiring zeros on $B$ and deleting $B$. Its rank on $A\subseteq J\setminus B$ is the old $r_P(A\cup B)-r_P(B)$, at least $\rho|A|$. Repeat until all sites are used. Denote the resulting blocks, spaces and rates by $B_j,E_j,\rho_j$, with nondecreasing $\rho_j>0$.

For the original space $P$, and also after multiplication by any space $V$ containing the constants,
\begin{equation}\label{eq:tri}
            r_{V P}(A)\ge
       \sum_j r_{(V|_{B_j}) E_j}(A\cap B_j).
\end{equation}
Indeed each term can be realized by vectors vanishing on all earlier blocks. Choosing lifts of an independent list for each term gives independent vectors by looking at the first contributing block. In particular $u_x=\rho_j$ on $B_j$ is feasible in \eqref{eq:potential2}. For this vector every union of an initial segment of the blocks is tight, by the construction with successive shortenings. Hence it maximizes $\sum_x u_x/\rho_{j(x)}$ over feasible vectors, where $j(x)$ is the block index. This follows by summation by parts using decreasing weights $1/\rho_j$. The tangent inequality for $-\log$ then gives
\[
                       \Phi(P)=\sum_j |B_j|\log(1/\rho_j).
\]

\subsection*{Growth on one block}
Fix a block $B$, space $E$ and rate $\rho$ from this construction. Put $r=\rho |B|$. In expressions restricted to $B$, suppress the restriction of $V_i$. Starting at the vector with entries $\rho$, increase entries subject to the new rank constraints of $V_i E$ and a cap of $2\rho$ per site. The largest possible increment in the total mass is
\begin{equation}\label{eq:cap}
                g_i=\min_{T\subseteq B}
             \{r_{V_i E}(B\setminus T)+2\rho |T|-r\}.
\end{equation}
The right side is an upper bound by the constraints. For equality choose an admissible vector of largest total mass with entries in $[\rho,2\rho]$. Every coordinate below its cap belongs to a tight set, since otherwise it can be increased. A union of tight sets is tight by submodularity of rank, which follows from the dimension formula for sums of spans of coordinate evaluations. Take $B\setminus T$ to be that union to prove equality.

In this proof only, let $k=|J|$ and $l=\max(2,\lceil\log_2 k\rceil)$. For every interval $I$ of $l$ successive indices we claim
\begin{equation}\label{eq:sumg}
         \sum_{i\in I}g_i\ge
             \tfrac1{32}r\min(1,\log(1/\rho)).
\end{equation}
On $B$ or any subset, the product of the $V_i$ over $I$ contains all functions. Indeed if $j$ is the first index, it contains the first $2^l$ powers starting at zero of the injective function $x\mapsto x^{2^j}$. Use Vandermonde interpolation. When $\rho\ge1/2$ the cap in \eqref{eq:cap} is redundant, giving $g_i=\dim(V_i E)-r$. By Lemma~\ref{lem:growth} and $\log(1+z)\le z$, the sum is at least $r\log(1/\rho)$.

Suppose $\rho<1/2$ and $\sum_{i\in I}g_i<r/32$. Let $T_i$ be minimizers in \eqref{eq:cap}. Since $r_{V_i E}(B\setminus T_i)\ge r-\rho |T_i|$, the union $T$ of these sets has size at most $\sum_i g_i/\rho<|B|/32$ where the sum runs over $I$. Start with $W=B\setminus T$. While $E|_W$ has a shortening of density greater than $3\rho/2$, delete its supporting set from $W$. Each deletion drops the current rank by at least $3\rho/2$ times its size. Since $r_E(W)\ge\rho |W|$ throughout, the total size of these further deletions is at most $2|T|$. Thus $r'=r_E(W)\ge(29/32)r$ and $c(E|_W)\le3/4$.

For every $i\in I$ the gain in rank on $W$ is bounded by
\[
          r_{V_i E}(W)-r_E(W)
            \le r_{V_i E}(B\setminus T_i)-r_E(B\setminus T_i)\le g_i .
\]
The first inequality follows by projecting the quotient of two nested spaces, since $W\subseteq B\setminus T_i$. The second uses $r_E(B\setminus T_i)\ge r-\rho |T_i|$. Apply Lemma~\ref{lem:growth} on $W$ to get $\sum_{i\in I}g_i\ge r'\log(4/3)>r/32$, a contradiction. This proves \eqref{eq:sumg}.

\begin{proof}[Proof of Lemma~\ref{thm:full}]
The cases $k=0,1$ are immediate. At each multiplication, use \eqref{eq:tri} to combine the improved vectors from the blocks into a feasible vector for $V_iP$. On the interval $[\rho,2\rho]$, the decrease of $-\log$ per unit increase of mass is at least $1/(2\rho)$. Thus the contribution on one block to the guaranteed decrease in $\Phi$ is at least $g_i/(2\rho)$. Since $1/k\le\rho\le1$, formula \eqref{eq:sumg} summed over $\lfloor m/l\rfloor$ disjoint intervals gives, for a uniform index $i$ and a numerical $c_0>0$,
\[
            \EE_i\Phi(V_i P)\le
                    (1-c_0/l^2)\Phi(P).
\]
Here $l\le m$ for the sets under consideration, and the factors in this bound are restricted to $J$. Starting with the constants and iterating gives
\[
    \PP(V|_J\ne K^J)\le\EE\Phi(V|_J)
              \le k\log k\,\exp(-c_0 d_*/l^2)=o(1)
\]
uniformly for $k\le\lceil M^B\rceil$, since $l^3=o(d_*)$. Conditioning on the extra restrictions changes failure probability by $o(1)$, since violations have probability $O(d_*^2/m)=o(1)$.
\end{proof}

% ---------- field ----------
\section{Affine permutations of a field}\label{sec:field}
Here we take the code length to be $n=2^m$ and the coordinate set to be $K=\FF_n$. We allow a group containing all translations and a subgroup of field scalars of index at most a fixed power of $m$. This covers the affine $\Gamma L_1$ case, since the group at zero has order at least $n-1$ by transitivity and the field automorphism group has order $m$. The projected code of the even projective line is covered with $n$ denoting the chart size, replacing $\alpha$ by $\alpha/2$ if needed.

\subsection{Adjoining the remaining scalars}
\begin{lem}\label{lem:closure}
Let $C$ be a binary code invariant under all translations on $K$ and a scalar subgroup of index $h\le m^b$ for a fixed $b$. The span $\widehat C$ of all its scalar translates is invariant under the full affine group, and
\[
                \dim\widehat C\le\dim C+o(n).
\]
\end{lem}
\begin{proof}
Work over $K$, which preserves the binary ranks. For a set $A$ of bit positions put $e(A)=\sum_{i\in A}2^i$ and $M_A(w)=\sum_{x\in K}w_x x^{e(A)}$, with $0^0=1$. These moments form invertible coordinates by the Vandermonde formula. Let $\mathcal M$ be the indices of moments nonzero on some word of $C$. Scalar translates introduce no new such indices, so $\dim\widehat C\le|\mathcal M|$. Translation invariance gives $w*z\in C$ for $w\in C$ and arbitrary $z$, where $*$ is additive convolution. Frobenius expansion gives
\begin{equation}\label{eq:conv}
             M_B(w*z)=\sum_{A\subseteq B}M_A(w)M_{B\setminus A}(z).
\end{equation}

Choose a random subset $A$ of the $m$ positions with independent inclusion probability $1/2-\theta$, $\theta=m^{-3/4}$. Enlarge it to $B$ by adding each missing position independently with probability $\theta/(1/2+\theta)$. Then $B$ is uniform. The law of $A$ differs from uniform by $o(1)$ in total variation, since its density against the uniform law has second moment $(1+4\theta^2)^m=1+o(1)$.

Write $N=n-1$. Except with probability $o(1)$, every exponent distinct from $e(A)$ that is congruent to it modulo $N/h$ has a one-bit in $B\setminus A$. We give the details of the separation argument. For any $\Delta=jN/h$ with $1\le j<h$, every cyclic run of zeros or ones has length $O_b(\log m)$. Indeed all rotations still represent nonzero multiples of $N/h$ below $N$, and the same applies to the bitwise complement. Thus there are $\Omega_b(m/\log m)$ disjoint pairs of consecutive positions whose lower bit is zero and upper bit one, excluding the wrap. On each pair, the probability that both positions avoid $A$ and the upper position is added to $B$ is at least $\theta/2$. Use independence of the trials and a union bound over at most $m^b$ choices of $\Delta$.

For a successful pair, adding $\Delta$ to $e(A)$ modulo $N$ produces a one in the upper position. The lower position halts any carry, including the possible end-around carry in reduction modulo $2^m-1$. The sum cannot be $N$ since the complementary lower bit would then be one in $A$. This proves separation, using also that $e(A)\notin\{0,N\}$ with probability $1-o(1)$.

If $A\in\mathcal M$ choose $w$ with $M_A(w)\ne0$. Average the translates of $w$ under the available scalars $a$ with weights $a^{-e(A)}$, dividing by the odd subgroup order. Only moments congruent to $e(A)$ modulo $N/h$ remain, and the moment at $A$ is preserved. Convolve with the vector whose only nonzero moment is one at $B\setminus A$. On the separation event, \eqref{eq:conv} gives a vector supported in moment coordinates at $B$ alone, with nonzero value there. Because $B$ is uniform, these pure moment vectors occur for at least $|\mathcal M|-o(n)$ indices. They are independent. This proves the dimension bound. The invariance of $\widehat C$ follows because all scalars normalize translations.
\end{proof}

\subsection{The dimension cost of a multiplier}
Consider $K$-linear codes $C$ on $K=\FF_{2^m}$ invariant under $x\mapsto ax+b$ for $a\ne0$. Write $n=2^m$. Write $C\star V$ for the span of the coordinatewise products. In the unique representation by polynomials of degree at most $n-1$, the code is spanned by monomials $x^e$ with exponents in a down-set $\mathcal B$ under inclusion of the one-bits. Indeed, averaging scalar substitutions $x\mapsto ax$ against $a^{-e}$ isolates each exponent $1\le e\le n-2$ by character orthogonality. The constant and $x^{n-1}$ may be tied. If $\alpha+\beta x^{n-1}$ occurs with $\beta\ne0$, its translate by one has all intermediate coefficients nonzero by expanding $\prod_{j=0}^{m-1}(1+x^{2^j})$. Thus for $m\ge2$ we get $x$ and hence $1$, separating the two terms. The translation of $x^e$ by one has exactly the submasks of $e$ as exponents by the same expansion, proving the assertion. In particular $|\mathcal B|=\dim C$.

Products of invariant spaces remain invariant. Degrees in a product add modulo $n-1$, with a positive sum represented in $\{1,\ldots,n-1\}$ and sum zero represented by zero.

\begin{lem}\label{lem:cost}
For a uniform index $0\le i<m$,
\[
                \EE_i\dim(C\star V_i)-\dim C=O(nm^{-1/4}).
\]
\end{lem}
\begin{proof}
Take $u=1+\lfloor(\log_2 m)/4\rfloor$ and draw a uniform $m$-bit exponent $z$. If its monomial occurs in the enlarged code, its exponent is obtained by adding zero or $2^i$ to a member of $\mathcal B$. Rotate the bits to put $i$ first as the least significant bit. This multiplies exponents by a power of two modulo $n-1$, preserving the two representatives $0$ and $n-1$. Except when the next $u-1$ bits of $z$ are all zero, subtracting zero or one gives a positive number with unchanged bits beyond the $u$ positions, without modular wrap. Thus zeroing those $u$ positions of $z$ gives a member of the rotated down-set. After undoing the rotation, the exceptional probability is still $2^{-(u-1)}$.

Averaged over $i$, the probability of membership after zeroing the interval equals
\[
     \EE_z\!\left[\ind_{\{z\in\mathcal B\}}\,
        \frac{2^u}{m}\sum_{i=0}^{m-1}
           \ind_{\{z\text{ vanishes on the interval of length }u\text{ at }i\}}
             \right].
\]
The random factor multiplying the indicator has mean one and variance at most $2u\,2^u/m$, since disjoint intervals give independent indicators. Cauchy--Schwarz and $2^{-(u-1)}=O(m^{-1/4})$ prove the bound.
\end{proof}

\paragraph{Conclusion for the field action.}
Take the space $\widehat C$ of Lemma~\ref{lem:closure} over $K$. Independent uniform factors $V_i$ of \eqref{eq:steps} preserve affine invariance at every multiplication. Lemma~\ref{lem:cost} applied conditionally gives
\[
                 \EE\dim(\widehat C\star V)\le \dim C+o(n)
\]
since $d_* m^{-1/4}=o(1)$. For each marked column $v_i$ use Lemma~\ref{thm:full} on its support. With probability $1-o(1)$ a function in $V$ is one at $i$ and zero on the other support points, so
\[
                 e_i\in(\widehat C\star V)+(L\star V),
\]
where $e_i$ is the $i$th coordinate vector. The expected number of these independent vectors is $n-o(n)$, while $\dim(L\star V)\le 2^{d_*}\dim L=o(n)$. Taking expected dimensions proves $\dim C\ge n-o(n)$.

% ---------- shear ----------
\section{Translations and shears in characteristic two}\label{sec:shear}

Let $U$ be the whole coordinate set of an affine action or an affine chart in a projective action. Write $N=|U|\ge n/2$. Suppose a finite field $K=\FF_Q$, $Q=2^m$ with $m\ge c_0\log n$, supplies coordinates on $U$ in either of the following two ways. In both cases all listed coordinates range independently. Extra coordinates $w$ are unchanged by the displayed actions. Assume a transitive group of additive translations of the chart, fixing the complement pointwise, is available.

\begin{enumerate}[label=(\roman*)]
\item Coordinates $(a,b,w)$ and all shears
\[
                         b\mapsto b+ca,\qquad c\in K .
\]
\item Coordinates $(a,b,a',b',w)$ and all simultaneous shears
\[
                    b\mapsto b+ca,\qquad b'\mapsto b'+ca',\qquad c\in K .
\]
\end{enumerate}
The translations include the independent shifts of $b$ and, if present, $b'$. The shears are induced by code automorphisms preserving $U$. They may permute the complement. We show that these conditions give $\dim C_U=N-o(N)$, which suffices by \eqref{eq:rate}.

\subsection{Operators from translations}
Extend scalars to $K$. On functions of $b$ consider the coefficient $D_b^{(e)}$ of $t^e$ in the substitution $b\mapsto b+t$, using the unique polynomial in $t$ of degree at most $Q-1$ representing the function on $K$. This coefficient is a linear combination of translations by interpolation. Write $D_{b,i}=D_b^{(2^i)}$. On a monomial $b^z$ for $0\le z<Q$, the operator $D_b^{(e)}$ gives $b^{z-e}$ if all one-bits of $e$ occur in $z$, and zero otherwise, by expanding the product over binary digits. Thus $D_b^{(e)}$ is the product of $D_{b,i}$ for the one-bits of $e$. These digit operators commute and square to zero. They commute with all additive translations. The same applies independently to $b'$.

Choose $I$ of size $d_*$ as in Lemma~\ref{thm:full}, conditioning on the indices being distinct, nonzero and pairwise nonconsecutive. In case (i) choose also a uniform $j$ among the remaining digits, and put
\[
         D_I=D_{b,j}\prod_{i\in I}D_{b,i},\qquad s=d_*+1 .
\]
In case (ii) put
\[
     D_I=\prod_{i\in I}D_{b,i}D_{b',i}D_{b,i-1}D_{b',i-1},
                              \qquad s=4d_* .
\]
Write $V_I(a)=\prod_{i\in I}\Span_K(1,a^{2^i})$ for the space of multipliers on $U$. The two identities we need are
\begin{align}
                  \rank D_I&=N 2^{-s}=:r,\label{eq:rankD}\\
        D_I\left(V_I(a)\star (C|_U)\right)&\subseteq C_U .\label{eq:insert}
\end{align}
Here and below $(D_I E)$ means applying the operator to a space of functions, and $\star$ spans coordinatewise products.

For \eqref{eq:rankD} take the monomial basis in $b$ and, in case (ii), $b'$, with arbitrary coordinate vectors in the other variables. The image is spanned by exactly the basis elements with zeros at all $s$ specified exponent digits. In particular all the images are coordinate subspaces in this same basis.

\subsection{Inserting multipliers with the shear}
For \eqref{eq:insert}, first apply the extra translation derivative $D_{b,j}$ in case (i), or all the derivatives except the $D_{b,i}$ for $i\in I$ in case (ii). On $U$ each such operator is induced by a linear combination of code automorphisms, and on the complement it is zero since a positive-degree coefficient of a constant vanishes. The resulting vectors belong to $C_U$. This explains the extra derivative. We may now use any linear combinations of shears, as the complement stays zero.

For each $i\in I$ we want the option of using $a^{2^i}D_{b,i}$ in place of $D_{b,i}$. In case (i) this is exactly the coefficient of $c^{2^i}$ in the shear. In case (ii) use the same coefficient of the simultaneous shear. It is the sum of
\[
             a^e(a')^f D_b^{(e)}D_{b'}^{(f)},\qquad
             0\le e,f<Q,\qquad e+f\in\{2^i,2^i+Q-1\},
\]
since positive powers of $c$ reduce modulo $Q-1$ with representatives $1,\dots,Q-1$. The pure $b'$ term vanishes after $D_{b',i}$. For a mixed term with $e+f=2^i$, both indices are less than $2^i$ and one must have digit $i-1$ set. For $e+f=2^i+Q-1$ their residues modulo $2^i$ sum to $2^i-1$ and again at least one has digit $i-1$ set. Both kinds vanish after the preceding $D_{b,i-1}D_{b',i-1}$. The only survivor is $a^{2^i}D_{b,i}$. All these operator identities commute with the other translation derivatives in $b,b'$ and with multiplication by functions of $a,a'$. Choosing the substitution for any subset of $I$ and taking spans proves \eqref{eq:insert}.

\subsection{Capturing each image up to small rank}
First move the family of marked columns by a common $g\in\Gamma$, sending column $i$ to column $g i$ and acting on all entries by $g$. This replaces $L$ by $gL$ without changing its dimension. For two distinct support points the probability that both land in $U$ with equal $a$ is at most $2/Q$ by double transitivity. As $k^2/Q=o(1)$ there is a choice for which all but $o(n)$ columns have distinct $a$-values on their chart support. Keep this choice, denoting the moved objects as before.

For all but $o(N)$ sites $i\in U$ the column is marked and has the separation just stated. For each such column, with probability $1-o(1)$ over $I$, a multiplier in $V_I(a)$ isolates $i$ from all other sites of its chart support by Lemma~\ref{thm:full}. Therefore, by \eqref{eq:insert}, for the successful sites
\[
        D_I e_i\in C_U+F_I,\qquad
        F_I=D_I\left(V_I(a)\star(L|_U)\right),\qquad
        \dim F_I\le 2^{d_*}\dim L=o(r).
\]
The last estimate follows from $s\le4d_*+1$ and $d_*=o(M)$. The expected number of failed sites, including unmarked ones, is $o(N)$. The row space of $D_I$ in the physical coordinate basis is transitive since $D_I$ commutes with translations. Thus, by \eqref{eq:rate} applied to that row space, deleting the columns for a fraction $\epsilon$ of failed sites loses at most $\epsilon r$ in rank. This relative estimate is needed because $r/N$ tends to zero. We obtain
\begin{equation}\label{eq:costD}
     \EE\left[\dim(C_U+\operatorname{im}D_I)-\dim C_U\right]=o(r).
\end{equation}

\subsection{Covering the monomial basis}
Fix $D>0$ and take $\lceil D2^s\rceil$ independent choices of the digit sets, including the extra digit when used. For a uniform element of the common basis in \eqref{eq:rankD} the exponent bits are independent fair bits. In case (i) their frequency of zeros is $1/2+O(m^{-1/4})$ except on a fraction $o(1)$ of the basis. In case (ii) the frequency of indices $1\le i<m$ at which both exponents have zeros in both positions $i,i-1$ is $1/16+O(m^{-1/4})$, again except on a fraction $o(1)$. Both statements follow by Chebyshev's inequality since the counts have variance $O(m)$, using independence for disjoint pairs.

For each basis vector with these frequencies, a single random image contains it with probability at least $(1-o(1))2^{-s}$. Indeed in independent sampling each of $d_*$ draws must be eligible. Given all draws eligible, repetitions and adjacency still have probability $O(d_*^2/m)$ since there are a positive proportion of eligible positions. Omitting digit zero has the same negligible relative effect. In case (i) the conditional proportion of remaining zero digits for $j$ is $1/2+O(m^{-1/4}+d_*/m)$. Since $d_* m^{-1/4}=o(1)$ these estimates give the claimed relative bound.

The sum of the images therefore has expected dimension at least $(1-e^{-D}-o(1))N$. By subadditivity in the quotient by $C_U$, \eqref{eq:costD} bounds its expected dimension there by $\lceil D2^s\rceil\,o(r)=o(N)$ for fixed $D$. Hence $\liminf\dim C_U/N\ge1-e^{-D}$. Let $D$ tend to infinity.

\subsection{Where the actions occur}
We specify the required large field in every remaining even affine or projective case.

\begin{itemize}
\item For an action containing $\mathrm{SL}_d(q)$ on $\FF_q^d$ with $d\ge2$ use $K=\FF_{q^{\lfloor d/2\rfloor}}$. Identify two disjoint coordinate groups of size $\lfloor d/2\rfloor$ with $a,b\in K$ and leave any remaining coordinate fixed. The shear $b\mapsto b+ca$ is linear over $\FF_q$ with determinant one. The field has size at least $(q^d)^{1/3}$. This works also for the chart of $\mathrm{PSL}_{d+1}(q)$, since its chart stabilizer contains this special linear group and all translations.
\item For $\mathrm{Sp}_{2d}(q)$ on its natural module take $K=\FF_{q^d}$. Identify the symplectic space with $K^2$ with form
\[
        ((a,b),(u,v))\longmapsto\operatorname{Tr}_{K/\FF_q}(av-bu).
\]
This is nondegenerate by the trace pairing and admits every indicated shear. Every nondegenerate alternating form of this dimension is equivalent to it by choosing symplectic bases.
\item For $G_2(q)$, $q$ even, take $K=\FF_q$. The six-dimensional natural module restricted to the standard subgroup $\mathrm{SL}_3(q)$ is a three-space and its dual. In the split octonion model these are the two off-diagonal three-spaces, with the trace-zero subspace taken modulo the scalar line in characteristic two. See Wilson \cite[pp.\ 125--126]{wilson}. Equivalently the subgroup acts by $A$ and $A^{-\mathsf T}$ on the two spaces, preserving the dot product between them and the volume forms that define the cross products. The elementary matrix adding $c$ times the first coordinate to the second adds $c$ times the second dual coordinate to the first dual coordinate, since the characteristic is two. This is precisely case (ii) and $Q=n^{1/6}$.
\end{itemize}
All these additive translations are present by the affine group hypothesis or by the chart construction. Thus \eqref{eq:rate} completes these cases.

% ---------- forms ----------
\section{Symplectic groups on quadratic forms}\label{sec:forms}

Consider $\mathrm{Sp}_{2d}(2)$ on one of its two sets of quadratic forms with a prescribed nondegenerate alternating polar form. In symplectic coordinates the forms are
\[
     Q_{a,b}(x,y)=x\cdot y+a\cdot x+b\cdot y,\qquad
         a,b\in\FF_2^d,\quad a\cdot b=\epsilon .
\]
The sign of $\sum_{x,y}(-1)^{Q_{a,b}(x,y)}=(-1)^{a\cdot b}2^d$ specifies the type $\epsilon\in\FF_2$. The degree is $n=2^{2d-1}+(-1)^\epsilon 2^{d-1}$. For a standard unit vector $e_j$ the symplectic transvection $(x,y)\mapsto(x+e_j y_j,y)$ induces the permutation
\[
                   T_j(a,b)=(a,b+(1+a_j)e_j).
\]

Choose a uniform $l$-subset $I$ of the $d$ indices, with $l=d_*=\lceil(\log M)^4\rceil$. Consider the product of commuting binary operators
\[
           D_I=\prod_{j\in I}(1+T_j), \qquad
           U_I=\{(a,b):a_j=0\text{ for every }j\in I\}.
\]
It preserves $C$. Outside $U_I$ its columns vanish. Inside $U_I$ each column is the indicator of the class obtained by varying $b_j$ freely for $j\in I$. The classes are disjoint of size $2^l$. There are $2^{d-l}-1$ nonzero eligible $a$ with fibers of size $2^{d-1}$, and the zero fiber contributes at most $2^d$. Consequently, uniformly in $I$,
\[
          |U_I|=(1+o(1))2^{-l}n,\qquad
          r:=\rank D_I=2^{-l}|U_I|=(1+o(1))4^{-l}n .
\]

Fix $I$ and move all columns and their labels by a uniform $g\in\Gamma$ as in Section~\ref{sec:shear}. The expected fraction of unmarked sites inside $U_I$ is $o(1)$. For a marked column conditional on its new label being in $U_I$, the probability that any other support point also lies in $U_I$ is at most
\[
                (k-1)(|U_I|-1)/(n-1)=o(1)
\]
by double transitivity and $k 2^{-l}=o(1)$. Choose $g$ for which all but $o(|U_I|)$ sites in $U_I$ are successful. For every successful site $i$, $D_I e_i\in C+D_I(gL)$. Missing a class requires missing all its $2^l$ sites. Thus all but $o(r)$ independent class indicators are captured. Since $\dim L=o(r)$,
\begin{equation}\label{eq:forms}
              \dim(C+\operatorname{im}D_I)-\dim C=o(r)
\end{equation}
uniformly. The choice of $g$ may depend on $I$ because it does not appear in this bound.

To sum images, take a common basis fiber by fiber. For $a\ne0$ eliminate one pivot coordinate $b_p$ with $a_p=1$ using the constraint $a\cdot b=\epsilon$. Use the square-free monomials in the remaining $d-1$ coordinates, extended by zero outside the fiber. They form a basis by evaluating on indicator vectors in increasing order of subset size. If present, the zero fiber is negligible and may be ignored. An image contains a given basis monomial whenever all indices in $I$ satisfy $a_j=0$ and the monomial omits $b_j$. Indeed it then lies in the span of the corresponding class indicators.

Except on $o(n)$ basis elements the number of eligible indices is $d/4+O(d^{3/4})$. To see this, sample $a$ as independent fair bits conditioned on being nonzero. Independently sample the monomial mask by fair bits and discard its pivot bit, which cannot affect eligibility. The estimate follows from Chebyshev's inequality. A typical basis vector is therefore included with probability at least $(1-o(1))4^{-l}$ for a uniform $I$, by sampling without replacement and using $l d^{-1/4}=o(1)$. With $\lceil D4^l\rceil$ independent choices, the expected dimension of the sum is at least $(1-e^{-D}-o(1))n$. By \eqref{eq:forms} the expected dimension modulo $C$ is $o(n)$ for fixed $D$. Letting $D\to\infty$ proves the result.

% ---------- rankone ----------
\section{Unitary, Suzuki and Ree groups}\label{sec:rankone}

We finish the group list. In a permutation module, the augmentation subspace consists of the vectors with coordinate sum zero. A composition factor is a simple quotient between successive terms of a composition series. We use only the dimensions and multiplicities stated below.

\subsection{Unitary groups in even characteristic and Suzuki groups}
The degree is $q^3+1$ for the unitary action, $q^2+1$ for the Suzuki action. The stabilizer of infinity contains a $2$-group acting regularly on the other points, by Hiss \cite[Section 3]{hiss} and Downs and Jones \cite[Section 2]{suz}, respectively. In the unitary case this unipotent group consists of determinant-one matrices, so belongs to $\mathrm{PSU}_3(q)$.

The augmentation subspace meets $C$ nontrivially by \eqref{eq:lower}. Its intersection with $C$ contains a nonzero vector fixed by the $2$-group. Indeed the number of nonzero vectors is odd and every orbit size is a power of two. Such a vector must be one everywhere off infinity and zero at infinity, since the degree is odd. Its translates have pairwise differences spanning the augmentation subspace. This gives dimension at least $n-1$.

\subsection{The odd unitary case}
Write $G=\mathrm{PGU}_3(q)$, $G_0=\mathrm{PSU}_3(q)$, $q$ odd. Only $G_0$ is assumed to preserve $C$. All modules in this subsection are over an algebraic closure of $\FF_2$. By Hiss \cite[Theorem 4.1(c),(d)]{hiss}, the permutation module of $G$ on the $q^3+1$ isotropic points has composition factors as follows.
\begin{itemize}
\item the trivial module twice,
\item $r_0$ copies of a simple module $\varphi$ of dimension $q(q-1)$, where $r_0=2$ for $q\equiv3\bmod4$ and $r_0=1$ for $q\equiv1\bmod4$,
\item a simple module $\vartheta$ of dimension $q^3-1-r_0 q(q-1)$.
\end{itemize}
We show that $\vartheta$ remains simple on $G_0$. This suffices because the other factors together have dimension $O(q^2)$ even after restriction, whereas $\dim C\ge n/(2k)$ by \eqref{eq:lower} and $k=n^{o(1)}$. The composition factors of a submodule occur among those of the whole module.

If $3\nmid q+1$ the groups coincide. Otherwise $G/G_0$ is cyclic of order three. Let $h$ be an element of odd order generating this quotient modulo $G_0$. A simple $G$-module restricts either simply or as a direct sum of three submodules cyclically permuted by $h$. Here is the argument. The $G$-span of a simple $G_0$-submodule is the sum of its three translates by $1,h,h^2$, so the restriction is semisimple. If there are three different isomorphism types the sum is direct. If all are isomorphic, write the restriction as $V\otimes E$ with $G_0$ acting on the simple $V$ alone. The action of $h$ is a tensor of one intertwiner on $V$ and an invertible operator on $E$, by Schur's lemma applied to its matrix of blocks. An eigenline in $E$ gives a $G$-submodule, forcing $\dim E=1$. In particular a split restriction requires dimension divisible by three and Brauer trace zero at $h$. For clarity, Brauer trace at an odd-order element sums the eigenvalues lifted multiplicatively to complex roots of unity. This trace is additive on composition factors. Cyclic permutation of three summands gives trace zero, since the eigenvalues occur in triples differing by cube roots of unity, as is also seen by rescaling successive summands by those roots.

For $r_0=1$ the dimension of $\vartheta$ is $(q-1)(q^2+1)$, prime to three when $q\equiv-1\bmod3$. For $r_0=2$ we use the trace test. We give details to account for the distinction between $G$ and $G_0$.

\paragraph{Subgroups and the choice of $h$.}
In the antidiagonal Hermitian coordinates of \cite[Section 3]{hiss}, set $F=\FF_{q^2}$ and $\bar z=z^q$. The unipotent subgroup $P$ and a normalizing torus have representatives
\[
 p(a,b)=
 \begin{pmatrix}1&0&0\\a&1&0\\b&-\bar a&1\end{pmatrix},
 \quad b+\bar b=-a\bar a,\qquad
 t(\zeta)=\diag(\zeta^{-1},1,\bar\zeta),\quad \zeta\in F^* .
\]
The group $P$ has order $q^3$ and is regular off infinity. Its center $Z$ consists of the $p(0,b)$ and has order $q$. The quotient $P/Z$ is additive $F$ via $a$. Conjugation by $t(\zeta)$ scales $a$ by $\zeta$ and $b$ by $\zeta\bar\zeta$. Choose $\zeta$ of order the full power of three dividing $q+1$ and let $h=t(\zeta)$. Then $\bar\zeta=\zeta^{-1}$. Its determinant $\zeta^{-2}$ is not a cube in the norm-one group, so $h\notin G_0$ even up to a scalar. It fixes $Z$ pointwise and acts on $P/Z$ with no nonzero fixed point. On the unital $h$ has $q+1$ fixed points. Indeed the finite points are identified with $P$ based at the torus-fixed point opposite infinity, and exactly $Z$ is fixed there.

\paragraph{Trace on the small factor.}
The action of $P$ is semisimple since $|P|$ is odd. The $P$-fixed subspace of the whole permutation module has dimension two from the two orbits. The two trivial factors exhaust this dimension, so $\varphi$ has no $P$-fixed vector. Nor can any nontrivial character of $P/Z$ occur in $\varphi$, since the torus permutes them transitively and $q^2-1>\dim\varphi$. Thus $\varphi$ has no trivial $Z$-character. The torus is transitive on the $q-1$ nontrivial characters of $Z$ by the norm map, so their eigenspaces each have dimension $q$. The traces of $h$ there are equal since the torus is abelian.

On one such eigenspace $V$ with character $\chi$ of $Z$, the matrices of representatives of the $q^2$ cosets of $Z$ form a basis of $\operatorname{End}(V)$. Indeed they are eigenvectors under conjugation by $P$ with distinct characters. For two different cosets the character ratio is given up to inversion by
\[
                a\longmapsto\chi\big(p(0,a\bar u-\bar a u)\big)
\]
for their nonzero difference $u\in F$, by the matrix commutator. This is nontrivial since the $\FF_q$-linear map $a\mapsto a\bar u-\bar a u$ surjects onto the trace-zero line. Thus the matrices are independent and their number equals $\dim\operatorname{End}(V)$. Conjugation by $h$ permutes the basis up to nonzero scalars, with just the identity fixed. Nontrivial cycles have odd length and contribute zero Brauer trace, since on such a cycle the eigenvalues are all roots of a common nonzero scalar of the appropriate degree. Its trace on $\operatorname{End}(V)$ is therefore one. This trace equals the squared modulus of its Brauer trace on $V$, by the eigenvalue ratios on $\operatorname{End}(V)$. We have proved
\[
                  |\operatorname{BrTr}_{\varphi}(h)|=q-1 .
\]
For the permutation module the trace equals the fixed point count. Subtracting the two trivial factors and two copies of $\varphi$ gives
\[
        \operatorname{BrTr}_{\vartheta}(h)
                     =q-1-2\operatorname{BrTr}_{\varphi}(h)\ne0 .
\]
This rules out splitting, as required.

\subsection{Ree groups}
Here $q=3^{2t+1}$, $q_0=3^t$ and $n=q^3+1$. We use the binary permutation-module calculation of Landrock and Michler \cite[Proposition 3.8(b) and Theorem 3.9]{lm}, also recorded in Ringe \cite[Remark 3.3.1(a), equations (3.21)--(3.22)]{ringe}. In the permutation module on the Ree unital there is a composition factor of dimension
\[
                   q^3-q_0(q^2-1)-q^2+q-1 .
\]
Equivalently the other factors together have dimension $2+2(q^2-q)+q_0(q-1)(q-3q_0+1)=O(q^{5/2})$. A submodule missing the large factor has dimension $O(q^{5/2})$. This is impossible for $C$, whose dimension is at least $n/(2k)=n^{1-o(1)}$ by \eqref{eq:lower}. Thus the rate tends to one here as well.

\medskip
This exhausts the unbounded-degree cases and proves Theorem~\ref{thm:rank}.\hfill\qedsymbol

% ---------- weaker ----------
\section{A weaker symmetry sufficient for block decoding}\label{sec:weaker}

\begin{cor}\label{cor:weaker}
Suppose a transitive group $\Gamma$ of the code has, for each $n$, a subgroup acting doubly transitively on a subset $U$ of at least $\kappa n$ coordinates and fixing every coordinate outside $U$, for a fixed $\kappa>0$. All conclusions of Theorem~\ref{thm:main} hold under this hypothesis.
\end{cor}
\begin{proof}
Write $N=|U|$. For any $i\ne j$ some translate of $U$ contains $j$. The corresponding conjugate subgroup gives an orbit of $j$ under the stabilizer of $i$ of size at least $N-1$, whether $i$ is inside the translate or outside it. Thus \eqref{eq:orbit} holds with constant $\kappa/2$ for large $n$, and Theorem~\ref{thm:bitmain} applies.

Suppose the block conclusion fails. Take the objects in Proposition~\ref{prop:reduce} and restrict to $U$. The code $D=C|_U$ is doubly transitive there. The restrictions of the marked columns for $i\in U$ retain their ones and have the same weight bound. At most $o(N)$ sites are exceptional, $M=O(\log N)$ and $\dim(L|_U)\le N e^{-\alpha M/2}$ eventually. Theorem~\ref{thm:rank} gives $\dim D=N-o(N)$.

We check that this large projected dimension also gives large shortened dimension. If $g$ belongs to the subgroup on $U$ then $(g-1)D\subseteq C_U$, since a lift in $C$ and its translate agree off $U$. Fix an integer $t\ge1$. Choose $t$ independent uniform elements $g_1,\ldots,g_t$ of the subgroup. At a given site of $U$ their images are independent and uniform there. The expected number of sites with repeated images is at most $\binom t2$. Thus there is a choice for which the subgroup they generate has at most $N/t+\binom t2$ orbits, since every site with distinct images belongs to an orbit of size at least $t$.

On the whole space $\FF_2^U$ the sum of the images of $g_j-1$ has codimension the number of orbits, since its orthogonal complement consists of the functions constant on those orbits. Restricting each domain to $D$ loses at most $t(N-\dim D)$ dimensions in the sum. Consequently
\[
         \dim C_U\ge N-N/t-\binom t2-t(N-\dim D).
\]
Take $n\to\infty$ first and then $t\to\infty$. By \eqref{eq:rate}, $\dim C/n\to1$ on the subsequence, a contradiction. The bit and entropy conclusions follow as before.
\end{proof}

\paragraph{A positive-rate example.}
For odd $m\ge3$, take on $\FF_2^m$ all evaluations of multilinear polynomials of degree at most $(m-1)/2$. They form a code of rate $1/2$ by binomial symmetry and the independence of square-free monomials. Invertible affine substitutions preserve degree after multilinear reduction and are doubly transitive on the points. Take the direct sum of two copies of this code. Independent affine permutations within each half and exchange of the halves give the hypothesis of Corollary~\ref{cor:weaker}.

To see that the full automorphism group is not doubly transitive, a nonzero multilinear polynomial of degree at most $r$ in $m$ variables has weight at least $2^{m-r}$. Indeed write it as $f_0+x_m f_1$. If $f_1\ne0$, each nonzero value of $f_1$ contributes one to the total weight, and induction with degree $r-1$ suffices. If $f_1=0$, double the weight in one fewer variable. A degree-$r$ monomial attains the bound. Every word of minimum weight in the direct sum is supported in one half. A pair in its support and a pair from opposite halves are therefore distinguished by membership in the support of some minimum word. This distinction is invariant under every coordinate automorphism.

The hypothesis of Corollary~\ref{cor:weaker} imposes no independence of the two or more parts of the code. The example illustrates strictness. The proof leaves open whether the orbit-size condition \eqref{eq:orbit} alone suffices for the block conclusion.

% ---------- exponent ----------
\section{The block-error exponent and minimum distance}\label{sec:exponent}
A general argument gives a sharper formulation once the qualitative block theorem is available. For the BSC and BEC this type of relation between distance and a sharp decoding transition goes back to Tillich and Z\'emor \cite{tz}. We include a proof for the BMS setting of this paper.

For a nonzero binary linear code write $d(C)$ for its minimum nonzero Hamming weight. For a BMS channel write $p_*(W)$ for the minimum error probability in estimating one fair input bit from its single output.

\begin{cor}\label{cor:exponent}
Under the hypotheses of Theorem~\ref{thm:main} or Corollary~\ref{cor:weaker}, for some $c>0$ and all sufficiently large $n$ with $C_n\ne0$,
\begin{equation}\label{eq:exponent}
  \frac12\big(2p_*(W)\big)^{d(C_n)}
             \ \le\ P_{\rm B}(C_n,W)\ \le\ e^{-c d(C_n)}.
\end{equation}
In particular, on a channel with $0<p_*(W)<1/2$ the negative log block error is of order $d(C_n)$. Block error is zero if $p_*(W)=0$ or the code is zero.
\end{cor}

\begin{proof}
For the lower bound, give the decoder the coset of the span of one word of weight $d=d(C_n)$ containing the transmitted word. The remaining two words are equally likely. Their output laws agree off the $d$ differing sites. At each differing site the overlap of the two laws (the integral of the minimum of their densities under a common dominating measure) is $2p_*(W)$. The minimum of two products of nonnegative numbers dominates the product of their pairwise minima. This gives the lower bound, since the error of a fair binary test is half the overlap.

For the upper bound first degrade $W$ to a finite labeled mixture of BSCs of capacity greater than $R$ with crossover probabilities strictly in $(0,1/2)$. Use the binning construction of Section~\ref{sec:regular} before drawing a continuous letter. If a bin has zero reliability, merge into it a small random fraction of a positive-reliability bin, independently of the sign. This makes the merged bin informative at arbitrarily small capacity cost. A small sign flip handles perfect bins. By the lower bound on this finite channel and the vanishing error just proved, $d\to\infty$ along nonzero codes.

Let $p_l$ be the crossovers of this mixture and $w_l=\log((1-p_l)/p_l)$, with $0<m_0\le w_l\le b_0<\infty$. Write $z_j$ for the signed weight at site $j$, positive when the reported sign is correct. Under transmission these are independent on the planted noise space. For a competitor differing on a support $S$, the log likelihood advantage of the true word is $\sum_{j\in S}z_j$. As the code is linear the possible nonempty supports are the same for every transmitted word.

Choose $\lambda<1$ positive and close enough to one that the mixture with weights $\lambda w_l$ and unchanged type probabilities still has capacity greater than $R$. Its crossover probabilities are $p_l'=(1+\exp(\lambda w_l))^{-1}>p_l$. Couple the noises by retaining every incorrect sign and flipping each correct sign independently with probability $(p_l'-p_l)/(1-p_l)\ge\xi>0$. Write $z_j'$ for the updated signed weight, omitting the common positive factor $\lambda$. This coupling is used only to compare probabilities. In both sign cases
\[
              \EE[z_j'\mid z_j]\le(1-\xi)z_j-\xi m_0.
\]
Put $\epsilon=\xi m_0/2$. If any support $S$ has $\sum_{j\in S}z_j\le\epsilon |S|$, select the first such support in a fixed ordering before updating the signs. The conditional expectation of the new sum is at most $-\epsilon |S|$. Its lower bound is $-b_0|S|$, so it is strictly negative with conditional probability at least $\epsilon/b_0$. Strictly beating the true word forces a decoding error on the worse mixture. Vanishing block error there implies that, for
\[
        F(z)=\max\left(0,\max_{S}
               \frac{\epsilon |S|-\sum_{j\in S}z_j}{\sqrt{|S|}}\right),
\]
we have $\PP\{F=0\}\to1$.

We recall the short concentration argument. Let $F_j$ be the infimum of $F$ over the $j$th letter alone. At any $z$, selecting a maximizing support shows
\[
                  \sum_j(F-F_j)^2\le 4b_0^2=:v .
\]
Indeed the drop is at most $2b_0/\sqrt{|S|}$ on that support and zero off it. At $F=0$ all drops vanish. Tensorization of variance gives $\Var F\le v$, so $\EE F=O(1)$ from $\PP(F=0)\to1$. For completeness, for $t>0$ write $\operatorname{Ent}(Z)=\EE Z\log Z-\EE Z\log\EE Z$ for a nonnegative random variable. Tensorization of entropy gives
\[
 \operatorname{Ent}(e^{tF})
 \le \sum_j\EE\left[e^{tF}\left(t(F-F_j)-1+e^{-t(F-F_j)}\right)\right]
 \le \tfrac12 t^2v\,\EE e^{tF}.
\]
The first estimate uses $e^{tF_j}$ as the comparison constant in the conditional entropy at site $j$, using
$\operatorname{Ent}(Z)=\inf_{b>0}\EE[Z\log(Z/b)-Z+b]$.
Both tensorization inequalities follow by induction using the conditional decomposition and convexity of the variance or entropy functional on a fixed probability space. For entropy the convexity follows from joint convexity of $z\log(z/b)-z+b$. Integrating the derivative of $t^{-1}\log\EE e^{tF}$ now gives $\PP(F\ge\EE F+u)\le\exp(-u^2/(2v))$ by exponential Markov.

A block error, including any possible tie, requires a nonpositive advantage for some support. Then $F\ge\epsilon\sqrt d$. This gives the asserted exponential upper bound on the finite mixture and hence on $W$ by degradation.
\end{proof}

The concentration argument needs only vanishing block error on the two fixed finite mixtures used in its proof. All group-theoretic input occurs earlier.

\begin{cor}\label{cor:polylog}
Under either symmetry hypothesis and with $\limsup_n\dim C_n/n<1$, for every fixed $b>0$,
\[
               d(C_n)/(\log n)^b\longrightarrow\infty
\]
with $d(0)=+\infty$. Consequently at a fixed gap to capacity,
\[
                P_{\rm B}(C_n,W)=o\big(\exp(-(\log n)^b)\big)
                     \qquad\text{for every fixed }b>0 .
\]
\end{cor}
\begin{proof}
Otherwise on a subsequence a nonzero word has weight at most $(\log n)^{b+1}$. Move a nonzero entry to each $i$ using transitivity. These words give the vectors of Theorem~\ref{thm:rank} with $M=\log n$, $B=b+1$ and $L=0$. In the setting of Corollary~\ref{cor:weaker} use the restriction and differences in that proof. In either case the rate would tend to one. The second assertion follows by \eqref{eq:exponent}.
\end{proof}

This corollary uses the same rank theorem as the block proof. No prior minimum-distance estimate was needed to pass from vanishing bit error to block recovery.

% ---------- intro ----------
\clearpage
\noindent{\sffamily\bfseries\color{teal}THE BIT-MAP ARGUMENT}\par
\section{Bit recovery under a point-stabilizer condition}\label{sec:bitstart}
\begin{thm}\label{thm:bitmain}
Let $C_n\le\FF_2^n$, with $n\to\infty$, admit a transitive group $\Gamma_n$ of coordinate automorphisms. Suppose that for a fixed $\kappa>0$ and all large $n$,
\begin{equation}\label{eq:bitorbit}
     |\{\pi j:\pi\in\Gamma_n,\ \pi i=i\}|\ge\kappa n
                   \qquad(i\ne j).
\end{equation}
Send a uniform word $X$ over independent copies of any fixed BMS channel $W$, with output $Y$. If $\limsup_n \dim(C_n)/n<\operatorname{cap}(W)$, then
\[
   \max_{1\le i\le n}\PP(\wh X_i^{\rm MAP}(Y)\ne X_i)\longrightarrow0 .
\]
\end{thm}
Double transitivity gives \eqref{eq:bitorbit} with orbit size $n-1$. The statement concerns bit error alone. This is the input used earlier in the proof of Theorem~\ref{thm:main}. We now give its proof under \eqref{eq:bitorbit}, without using the group classification or any of the preceding block results.

\paragraph{Overview.}
A failure gives a finite mixture of noisy sign channels, with the mixture label observed, and an interval of partial recovery. At a regular point, the extrinsic estimate at a root evaluated on planted noise converges in a polynomial representation to a nonconstant function $f(G)$ of independent standard normals $G_a$. Each coordinate has a physical degree $d_a$ in the original channel. These degrees can have infinite multiplicity.

A contrast of the log output probability in the root observation gives a vector of functions of $f$. Symmetry of its coefficient tensors and projection bounds across roots force some component to have a nonzero linear Gaussian coefficient. So it suffices to prove $f(-G)=f(G)$.

The issue is infinite dimensional. For two posterior samples $G,G'$ there are signed identities for every common rational shift of finite support. The shift $-G-G'$ would send the two samples to $-G',-G$, but it need not be square summable. In Section~\ref{sec:reflection} we construct a coupling to a pair with that reflected law using a different shift whose expected squared norm is finite.

\noindent
For that purpose we retain an observable $\calY$ consisting of translates of smoothed posterior predictions. It includes the root type, and the root sign multiplies some entries. We construct the Gaussian family so that
\[
 U_b=\EE[G_b\mid\calY]
\]
is also the limit of the actual posterior prediction of the corresponding polynomial. In particular the family includes all the directions needed to represent these predictions. Our main estimate is
\begin{equation}\label{eq:mainestimate}
  \sum_{b:\,d_b=d}\ \sum_a d_a\,\Var(\partial_a U_b)\ \le\ \frac{C}{d}
                 \qquad(d\ge1).
\end{equation}
Here and below $\partial_a$ on a Gaussian space is differentiation in $G_a$. The derivative matrix is symmetric by a Gaussian change of measure. Summing first on the half $d_a\ge d_b$ in \eqref{eq:mainestimate} therefore gives a bound by $2C\sum_{d\ge1}d^{-2}$ for the unweighted sum on the entire matrix. This is enough for reflection.

Two facts about the finite channel are crucial. First, when we predict the physical gradient of a primitive noise polynomial while omitting the observation at the differentiated site, its coefficients have vanishing contractions with any common scalar tensor. Second, a sum of matrix tests over the roots can be bounded using three disjoint pairings of tensor factors. Fixing $d_b$ ensures the third pairing. Only the other differentiated factor needs to have a gradient predictable from the output. This asymmetry is what permits the restriction to a single degree.

\paragraph{Relation to the earlier work.}
We use the arguments of [P], [J, Section 17], [C] and [I] of \cite{dossier} and the projection, matrix and score estimates in the BSC draft \cite{bsc}. We give the full argument here. Sections~\ref{sec:channel}, \ref{sec:bridge}, \ref{sec:limits}, \ref{sec:predict} and \ref{sec:score} explain how the changes of basis, the noise kernel and the two gradient transformations interact. The decoder uses only its channel output.
\medskip
\noindent Throughout Sections~\ref{sec:channel}--\ref{sec:slice} we work along a putative counterexample to Theorem~\ref{thm:bitmain}. Constants may depend on the fixed mixture of channels, on $\kappa$, and on any fixed finite list of degrees, unless a uniform estimate is explicitly indicated.

\subsection*{How the limiting argument is organized}
The root is one fixed code coordinate. We work along a subsequence on which its extrinsic estimate has nonzero variance. In studying the transmitted word and the observed signs it is useful to multiply the signs by the true input, so that the resulting noises are independent. The decoder has no access to this change of variables.

\begin{enumerate}[label=\arabic*.,leftmargin=1.6em,itemsep=5pt]
\item \textbf{Keep regular parameters.} Section~\ref{sec:channel} uses degradation to control the sum of the squared effects of changing one letter. The stabilizer bound spreads that sum over the off-root sites. For any countable list of polynomial targets the same subsequence argument supplies regular points for the projection errors. We will enlarge the list in stages.

\item \textbf{Retain the coordinates that can be predicted.} Sections~\ref{sec:flat} and~\ref{sec:bridge} control concentrations of the coefficient tensors on spaces of small dimension. Section~\ref{sec:limits} then constructs a countable family of limiting Gaussian coordinates. At each new stage the list includes predictions of the preceding coordinates. The root sign and the root type stay separate throughout.

\item \textbf{Identify the limiting conditional means.} In Section~\ref{sec:predict} the observable $\calY$ includes all rational finite translates of the smoothed predictions, with the appropriate signs. To get $U_a=\EE[G_a\mid\calY]$ we check both measurability and orthogonality to profile tests. This step permits differentiation after a Gaussian change of measure.

\item \textbf{Sum over directions.} For each fixed physical degree the matrix test of Section~\ref{sec:matrix} controls an arbitrary finite collection of pairings with the same constant. Section~\ref{sec:score} passes from this finite assertion to a bound on the fluctuations of the full Gaussian derivative matrix. The calculation on the following page describes the order of the limits.

\item \textbf{Exclude the partial interval.} Section~\ref{sec:reflection} converts the summability bound into an evenness identity for the extrinsic estimate. Section~\ref{sec:slice} uses the permutation symmetry of the log output law to force a nonzero linear Gaussian coefficient in a function of that same estimate. Evenness rules out this coefficient.
\end{enumerate}

\paragraph{Conventions for the bit proof.}
Section~\ref{sec:channel} uses bits for the Shannon entropies in the capacity comparison. Gaussian likelihood ratios and the log output probability in Section~\ref{sec:slice} use natural logarithms. All limits of code quantities allow extraction of subsequences. A fixed-degree calculation always precedes the removal of the degree cutoff.

\clearpage

% ---------- guide ----------
\subsection*{A guide to the central estimate}
\noindent The physical variables are the $n$ noise letters of the channel. The Gaussian variables are limiting coordinates at one root. Two degrees and two derivatives appear in the proof.
\medskip

\noindent\begin{tabular*}{\textwidth}{@{}p{.21\textwidth}@{\extracolsep{\fill}}p{.365\textwidth}p{.35\textwidth}@{}}
\hline
&\textbf{Physical expansion}&\textbf{Gaussian expansion}\\[2pt]\hline
Letters&Vectors $\chi_j=\chi(Z_j)$&Independent $G_a$\\[3pt]
Degree&Number of sites in a product&Total Hermite degree\\[3pt]
Derivative&$D_j$, removal of site $j$&$\partial_a$, derivative in $G_a$\\[3pt]
A coordinate&Polynomial $g_a$ of order $d_a$&$G_a$, of ordinary degree one\\[2pt]\hline
\end{tabular*}
\medskip

\noindent A primitive is a diffuse multilinear polynomial whose coefficient tensor has vanishing operator norm across every proper split of its slots. Multiplying such representatives on \emph{disjoint} sites corresponds to a Wick product of Gaussian variables. Its physical degree is the sum of the weights $d_a$ with multiplicities. For example, if $d_a=3$, then the disjoint square of $g_a$ represents $G_a^2-1$. Its physical degree is six and its ordinary Gaussian degree is two. The root letter is kept apart.

\paragraph{The calculation to look for.}
Put $D=\diag(d_a)$, $\calD=D^{1/2}\nabla$, and let $\Phi$ be a Hermite product times a basis function of the root letter, with $\EE\Phi=0$. For a suitable vector $v$ let $F_v$ represent the linear form $\sum_a v_aG_a$. The main conversion in Section~\ref{sec:score} is
\[
\lim_{\tau\downarrow0}\limsup_{n\to\infty}
\left|
 d_b\,\Ip{D^{1/2}v}{\EE[\Phi\,\calD U_b]}
  +
       \EE\big[\phi\,(D_{\rm ph}g_b)^\top M_n^\tau D_{\rm ph}F_v\big]
\right|=0 .
\] Here $\phi$ is the physical representative of $\Phi$, $D_{\rm ph}$ stacks the $D_j$, and the same random matrix $M_n^\tau$ works for all roots. Its squared Hilbert--Schmidt norm has expectation $O(n)$ uniformly in $\tau$. Three issues in this calculation are separated in the proof.
\begin{enumerate}[leftmargin=1.5em,itemsep=3pt]
\item \textbf{The first direction can be chosen at fixed degree.} Test a derivative of the posterior mean of $NF_v$ against the gradient of $g_b$ times $\phi$. By Proposition~\ref{prop:bridge}(b) one term vanishes without assuming that the gradient of $g_b$ is predictable. Thus $g_b$ can be arbitrary at degree $d$.
\item \textbf{The second gradient is predictable.} Proposition~\ref{prop:directions} makes $NF_v$ conditionally affine in the hidden input, up to a vanishing error. The physical degree operator $N$ explains the weight $D$ on the left.
\item \textbf{The matrix test controls a sum.} Lemma~\ref{lem:matrix} gives a squared cost $d_b\norm{D^{1/2}v}^2$ per test, even after summing with different $v$ for each pair $(b,\Phi)$ at fixed $d_b$. The factor $d_b$ on the left therefore gives the inverse degree in \eqref{eq:mainestimate}.
\end{enumerate}

\noindent First fix finitely many tests. All polynomial approximations are removed at fixed $\tau>0$, then the auxiliary observation of reliability $\tau$ is removed. Only the resulting estimate is used on increasing finite lists.

\paragraph{Why the closure in Section~\ref{sec:limits} matters.}
The profile $\calY$ can be larger than the information generated by translates of the root decoder alone. Including translates of predictions of all the $g_a$ makes their limiting predictions $U_a$ measurable in this profile. Lemma~\ref{lem:predictable} proves the converse projection identity by approximating every profile test from physical observations. This identifies the $U_a$ in the calculation with the same conditional means that occur in the transport argument.
\clearpage

% ---------- channel ----------
\section{From BMS channels to regular parameters}\label{sec:channel}
\subsection{The letters and a partial interval}
Write inputs as signs, so addition of codewords is coordinatewise multiplication. Consider one use of the channel with a fair input $B$. Its conditional mean given the output has a symmetric law. Keep its magnitude $r$ and its sign, breaking ties with a fair coin. Then $r$ is independent of $B$, and, given $r$ and $B$, the sign has mean $rB$. This statistic contains all the information about $B$ since the posterior is specified by the conditional mean. By symmetry and concavity of mutual information in the input law, the capacity in bits is
\[
        1-\EE\hbin((1-r)/2),
\]
where $\hbin$ denotes binary entropy.

For the below-capacity assertion we can degrade to a finite mixture with all reliabilities strictly between zero and one. Indeed group $r$ into finitely many short intervals and retain the sign and the interval only. The new reliability is the mean within that interval. Uniform continuity bounds the capacity loss. If there is a zero-reliability bin, mix in a small positive fraction of an informative bin, selected independently of the sign. This keeps all nonempty bins informative, with arbitrarily small loss. Finally add a small independent sign flip to avoid reliability one. An informative bin exists since the capacity is positive. Choose the loss smaller than the strict rate gap. A failure for the original channel persists for this degradation.

Write the finite alphabet as $\Omega=\{1,\ldots,m\}\times\{-1,1\}$, and for $z=(a,u)$ write $\typ(z)=a$, $\zsign(z)=u$, and $xz=(a,xu)$ for $x=\pm1$. For a type law $\pi_a>0$ and $0<\rho_a<1$, put
\begin{equation}\label{eq:law}
 \rho_a(t)=e^{-t}\rho_a,\qquad
 \mu_t(a,u)=\pi_a(1+u\rho_a(t))/2,\qquad \nu(a,u)=\pi_a/2 .
\end{equation}
Send the uniform codeword $X$ and write $Y=XZ$ where the $Z_j$ are i.i.d.\ with law $\mu_t$, independent of $X$. We call $Z$ the planted noise. Thus a channel letter means the pair consisting of a type and a sign. Along the path from $t=0$ use independent single-site transitions
\begin{equation}\label{eq:fresh}
      K_{s,t}(z,\cdot)=e^{s-t}\delta_z+(1-e^{s-t})\nu,\qquad s<t .
\end{equation}
They commute with sign flips and give a degradation of the channel. We use $Y_{-j}$ for omission of one observed letter. Fix a root $i$, initially $1$. Let
\[
       m_i(Y_{-i})=\EE[X_i\mid Y_{-i}],\qquad f_i(Z)=m_i(Z_{-i}).
\]
The dependence on $n,t$ is implicit. For every codeword $c$, changing variables in the posterior sum gives $m_i(cy)=c_i m_i(y)$. Consequently $f_i(Z)=X_i m_i(Y_{-i})$ and
\[
   m_n(t)=\EE f_i=\EE f_i^2 .
\]
This number is independent of $i$ and nonincreasing in $t$.

Let $A$ and $L$ denote the type and sign vectors of $Y$. Conditional on the other observations the new sign has conditional mean $\rho_{A_i}(t)m_i$. Thus
\[
 H(X_i\mid Y_{-i})\le H(L_i\mid L_{-i},A)\le H(L\mid A)/n
       \le \dim C_n/n+\sum_a\pi_a\hbin((1-\rho_a(t))/2).
\]
The middle inequality follows by averaging over coordinates and the chain rule. Since $1-\hbin((1+x)/2)\le x^2$ (expand in $x^2$ with nonnegative coefficients summing to one), the strict capacity gap bounds $m_n$ away from zero on a sufficiently short interval. The extrinsic error is $(1-\EE|m_i|)/2\le(1-m_n)/2$. A subsequence with bit error bounded below at $t=0$ therefore gives a compact interval $I$ of positive length in $t>0$ and $\epsilon>0$ with
\begin{equation}\label{eq:partial}
             \epsilon\le m_n(t)\le1-\epsilon\qquad(t\in I)
\end{equation}
along the subsequence. We will exclude every such interval. All single-letter probabilities are bounded away from zero on $I$.

\subsection{Local independence}
Use $V=\Cov(X\mid Y)$. Extract a subsequence on which $m_n$ converges to a monotone limit $m_\infty$ at its continuity points. At parameters used for local estimates we also arrange $|m'_n(t)|=O(1)$, as described below. For $i\ne j$ omit both observations. Denote the conditional means of the two bits by $u,v$ and their covariance by $b$. Restoring letter $j$ of type $a$ and sign $l$ gives a new mean of bit $i$ equal to
\[
      u+\frac{r l b}{1+r l v},\qquad r=\rho_a(t).
\]
The conditional mean squared gain, averaged over the sign, is $r^2 b^2/(1-r^2v^2)$. Differentiating in the degradation parameter of site $j$ alone, the contribution to $-m'_n$ is
\[
        2\sum_a\pi_a\rho_a(t)^2
                  \EE[b^2/(1-\rho_a(t)^2 v^2)^2].
\]
The contributions are nonnegative and constant within each orbit in \eqref{eq:bitorbit}. Each is $O(1/n)$. Restoring either letter multiplies the covariance by a factor bounded above and below by positive constants. For example restoring the letter at $j$ multiplies it by $(1-r^2)/(1+r l v)^2$. Hence
\begin{equation}\label{eq:V}
     \max_{i\ne j}\EE V_{ij}^2=O(1/n),\qquad
     \EE\tr V^2\le Cn .
\end{equation}

The update also bounds the expected squared oscillation of $m_i$ across changes of letter $j$ by $O(1/n)$. We will use, uniformly on disjoint sets $A,B$ of bounded size,
\begin{equation}\label{eq:local}
      \EE\Cov(X_A,X_B\mid Y)^2=O(1/n),\qquad
         X_A=\prod_{j\in A}X_j.
\end{equation}
Delete a set $J$ of bounded size and write $Y_*$ for the remaining observations. For each $i\in J$, the oscillation of $m_i$ over patterns on $J\setminus i$ has expected square $O(1/n)$ by paths of single-letter changes and the uniform lower bound on the conditional probability of each pattern. For $A\subset J\setminus i$, let $L_A$ be the product of the observed signs on $A$. With $\bar r=\sum_a\pi_a\rho_a(t)>0$ we have
\[
 \Cov(X_i,X_A\mid Y_*)=\bar r^{-|A|}
       \EE[(m_i-\EE[X_i\mid Y_*])L_A\mid Y_*].
\]
Successively factoring all moments and inverting on this fixed cube gives expected squared total variation $O(1/n)$ from the product of the bit marginals. Restoring any subset of the deleted observations reweights by product likelihoods bounded above and away from zero. This preserves the estimate, proving \eqref{eq:local} also with any of the letters in $J$ still omitted.

\subsection{Contrasts, gradients and degradation}\label{sec:letters}
Put $\hd=|\Omega|-1$ and choose a smooth column vector $\chi_t$ of $\hd$ centered orthonormal functions for $\mu_t$. Gram--Schmidt starting with $1$ and all but one point indicator gives such a choice. All constants involving a fixed number of sites can depend on this finite channel and $I$. At a fixed parameter, suppress $t$ and put
\begin{equation}\label{eq:contrast}
    Dg=\EE_\mu[\chi g],\qquad
    g(z)=\EE_\mu g+\chi(z)^\top Dg
\end{equation}
for a one-letter function. Use $D_j$ at site $j$, producing a vector independent of letter $j$. A product $D_A$ produces a tensor, with one index in $\{1,\ldots,\hd\}$ for each site. Scalar products on such indices are Euclidean. We write $\chi_j=\chi(Z_j)$ and $\chi_A=\bigotimes_{j\in A}\chi_j$. A polynomial of degree at most $k$ has an expansion in these tensors with $|A|\le k$. The term of degree $\ell$ is called level $\ell$. The operator $N$ multiplies this level by $\ell$. Then
\begin{equation}\label{eq:energy}
      Ng=\sum_j\chi_j^\top D_j g,\qquad
      \sum_{|A|=k}\norm{D_Ag}_2^2
            =\sum_{\ell\ge k}\binom{\ell}{k}\norm{g_\ell}_2^2 .
\end{equation}
The $L^2$ norm includes all randomness in its argument, and sums output components unless stated otherwise.

The sign action on contrasts need not be orthogonal. Define the column $m_x^*$ and matrix $S_x$ by
\begin{equation}\label{eq:involution}
 \chi(xz)=m_x^*+S_x^\top\chi(z),\qquad
 D[g(x\,\cdot)]=S_x Dg .
\end{equation}
Here $S_1=I$, $S_{-1}^2=I$, $m_1^*=0$. All the matrices and their inverses are bounded on $I$. Two identities, for $y=xz$, will be important.
\begin{equation}\label{eq:twoactions}
    S_x\chi(z)=\frac{\mu(y)}{\mu(xy)}\chi(y),\qquad
    S_x^\top\chi(z)=\chi(y)-m_x^* .
\end{equation}
For the first, compute $D[g(x\,\cdot)]$ by changing variables and compare the coefficients of $g(y)$ for each $y$. The second follows directly from \eqref{eq:involution}. Only when the two matrices agree can the two operations be freely interchanged.

For fixed degree $k$ and fixed finite $r\ge2$ we use $\norm g_r\le C_{k,r}\norm g_2$, also for Hilbert-valued polynomials and for mixtures of independent Gaussian and finite-alphabet sites in a multilinear polynomial. To check it take $r$ even. For small fixed $\theta>0$, expansion of the even power gives
$\norm{a+\theta\Ip b\chi}_r^2\le a^2+\norm b^2$. The linear term vanishes, moments of $\Ip b\chi$ of order $j$ are bounded by $C_j\norm b^j$, and odd powers in the expansion are bounded using the mean of the even neighbors. The same proof works for a standard Gaussian vector. Iterate the one-site estimate with Minkowski to put an outer $L^r$ inside $L^2$, then invert the multiplier $\theta^\ell$ on degrees up to $k$. For vectors apply Minkowski to the sum of squares.

Use $T_{s,t}$ for averaging by the product kernel \eqref{eq:fresh} from a function at $t$ to one at $s$. On centered coefficients it acts by the matrix $C_{s,t}$ defined by
\[
      \EE[\chi_t(Z_t)\mid Z_s]=C_{s,t}^\top\chi_s(Z_s)
\]
at a single site. It acts by $C_{s,t}^{\otimes \ell}$ at level $\ell$. This smooth matrix satisfies
\begin{equation}\label{eq:C}
 C_{s,t}=C_{s,q} C_{q,t},\qquad
 S_x^s C_{s,t}=C_{s,t}S_x^t,\qquad
 \norm{C_{s,t}}_{\op}\le e^{-c(t-s)}
\end{equation}
for some $c>0$, and is invertible. Indeed the kernel is invertible on functions modulo constants and commutes with sign flips. The form $I-C_{s,t}^\top C_{s,t}$ is the average conditional covariance of $\chi_t$ given $Z_s$. It is bounded above and below by fixed positive multiples of $(t-s)I$ on this compact range. For the lower bound use the fresh component in \eqref{eq:fresh} and the positive definite covariance under $\nu$. For the upper bound predict $\chi_t(Z_t)$ by $\chi_t(Z_s)$.

\subsection{Regularity of posterior prediction}
A full target is a polynomial $F(Z)$, projected by conditional expectation given $Y$. An edge target in row $j$ is $X_j^e F_j(Z)$ with $F_j$ ignoring $j$ and $e=0$ or $1$, projected given $Y_{-j}$ or all of $Y$. By code symmetry the predictions are, respectively, $g(Y)=g(Z)$ with $g(cy)=g(y)$, and $g_j(Y)=X_j^e g_j(Z)$ with $g_j(cy)=c_j^e g_j(y)$. The latter ignores $j$ in the omitted case. Call these expressions in $Z$, after any external sign has been removed, the planted functions. Averaging by $T_{s,t}$ preserves the transformation laws and omissions.

For a fixed coefficient array at level $\ell$, temporarily apply $(C_{0,t}^{-1})^{\otimes\ell}$ to its components. The resulting target $B_t$ satisfies $\EE[B_t\mid X,Y_s]=B_s$ under degradation. Fixed sums work as well. Let $P_t$ denote the indicated conditional expectation, $Q_t=B_t-P_t B_t$, and $K_n(t)=\EE\norm{Q_t}^2$. Vector norms sum rows or average roots, as specified. All targets in use have uniformly bounded second moments in this normalization.
\begin{lem}\label{lem:backward}
For $s<t$,
\begin{align}
 \EE\norm{Q_t-Q_s}^2&=K_n(t)-K_n(s),\label{eq:Q}\\
 \EE\norm{P_tB_t-P_sB_s}^2
 &\le 2(K_n(t)-K_n(s))+2(\EE\norm{B_t}^2-\EE\norm{B_s}^2).\label{eq:continuous}
\end{align}
At finite length, with constants uniform on $I$,
\begin{equation}\label{eq:Kprime}
       K'_n(t)\asymp\sum_{\ell\ge1}\ell\,\EE\norm{(Q_t)_\ell}^2
\end{equation}
in planted levels.
\end{lem}
\begin{proof}
$\EE[Q_t\mid X,Y_s]-Q_s$ is in the projected space at $s$, componentwise. Orthogonality gives \eqref{eq:Q}, and the same martingale calculation for $B$ gives \eqref{eq:continuous}. In the squared distance in \eqref{eq:Q}, the conditional variance given $X,Y_s$ is the loss of squared norm under $T_{s,t}$ on the planted levels of $Q_t$. On level $\ell$ its form is $I-(C_{s,t}^\top C_{s,t})^{\otimes\ell}$. Upon division by $t-s$ and passage to $s\uparrow t$ this is between fixed positive multiples of $\ell I$ by \eqref{eq:C} and its proof. The remaining squared drift is $O_n((t-s)^2)$ by smoothness at finite length.
\end{proof}

\paragraph{Removing the temporary change of basis.}
For each fixed level and array take a finite spanning set of its transforms by $B^{\otimes\ell}$, where $B$ ranges over real $\hd\times\hd$ matrices. One can choose the spanning operators once for the whole level, using rational matrices. Impose the preceding regularity tests on the temporarily transformed targets starting from this finite list. Each fixed-coefficient target at $t$ is a combination of them with smooth, bounded coefficients, since $C_{0,t}^{\otimes\ell}$ lies in the same operator span. The same argument covers smooth coefficients in this finite span. In all comparisons below, the change of these coefficients between $s$ and $t$ costs $O(|s-t|)$ in $L^2$ at fixed degree.

\paragraph{Selection of regular points.}
For countably many targets as above, take a common subsequence with convergence of the bounded monotone functions $K_n$ and $-m_n$ at continuity points of their limits. Use a countable dense set and monotonicity. Call a parameter regular if the limits are differentiable there with finite derivatives and the corresponding finite-length derivatives are individually bounded along the subsequence. We can select a countable dense set of simultaneous regular points after further extraction. Sample one point uniformly from each of countably many interior intervals forming a base. All the limits are differentiable there almost surely. Sum all the nonnegative derivatives at these points with strictly positive summable weights reduced by the interval lengths and divided by one plus the respective total variation bounds. The integral in this product experiment is bounded uniformly in $n$. Fatou's lemma and extraction give the assertion. The same argument selects a single regular point after more targets have been included.

In particular predicted targets at a regular point have bounded total energy by \eqref{eq:Kprime} and \eqref{eq:energy}. For a planted prediction $g_t$, when $s$ is regular and $t\downarrow s$ through continuity points for the relevant curves,
\begin{align}
 \limsup_n\norm{T_{s,t}g_t-g_s}_2^2&=O_s(t-s),\label{eq:bitapprox}\\
 \limsup_n\sum_\ell \ell\,e^{-2c(t-s)\ell}\norm{(g_t)_\ell}_2^2&=O_s(1).\label{eq:approxenergy}
\end{align}
Indeed the expected squared difference in the coupling of \eqref{eq:continuous} has limsup $O_s(t-s)$. For the second bound use its variance given $X,Y_s$ and $\ell u^\ell\le (1-u^\ell)/(1-u)$ with $u=e^{-2c(t-s)}$. Both conclusions hold with the temporary change of basis removed, using the finite spanning sets.

\paragraph{An auxiliary observation.}
Fix a continuity point $t$ and add an independent BSC observation $W_j$ of conditional mean $\tau X_j$ at every site. For predictions using all observations $Y$, including full prediction of edge targets,
\begin{equation}\label{eq:weak}
 \lim_{\tau\downarrow0}\limsup_n
 \EE\norm{\EE[B_t\mid Y,W]-\EE[B_t\mid Y]}^2=0 .
\end{equation}
Here use a second coupling. Keep the type fixed, and choose $s<t$ with
\[
       \rho_a(s)\ge\frac{\rho_a(t)+\tau}{1+\rho_a(t)\tau}
                       \qquad\text{for every }a.
\]
One may take $s\uparrow t$ through continuity points as $\tau\downarrow0$ because there are finitely many strictly positive reliabilities. Given the type, the pair of signs at $t$ is a degradation of the single sign at $s$. For each possible output pair, the absolute difference of its likelihoods at the two inputs divided by their sum is at most the right side. Inverting the two-by-two transition matrix at $s$ thus gives nonnegative kernel entries with row sums one. This kernel leaves the type unchanged. The marginal sign at $t$ is obtained from the one at $s$ by an extra flip of mean $\rho_a(t)/\rho_a(s)$.

The two endpoint prediction norms are unchanged by using this coupling instead of \eqref{eq:fresh}. For any fixed-degree target $\norm{B_t-B_s}_2$ still tends uniformly to zero. Indeed the cross moment matrix of the two centered letter vectors is $I+O(t-s)$, and cross moments of products on different sets vanish. Use tensor powers at the finitely many levels and the bounded smooth changes of the coefficients. Prediction of $B_s$ from the pair cannot have larger norm than its prediction from $Y_s$. The latter is close to the prediction norm at $t$ in the indicated limits by \eqref{eq:continuous} in the first coupling and continuity of the residual curves. Apply the triangle inequality and orthogonality to obtain \eqref{eq:weak}.

Define
\begin{equation}\label{eq:Vtau}
 V^\tau(Y)=\EE[\Cov(X\mid Y,W)\mid Y],\qquad
 0\preceq V^\tau\preceq V,\qquad V^\tau\preceq\tau^{-2}I .
\end{equation}
The last bound follows by estimating every linear functional of $X$ by the same functional of $W/\tau$. Thus $\EE\tr (V^\tau)^2\le\EE\tr V^2$. We use the operator bound only at fixed $\tau$.

% ---------- flat ----------
\section{Tensor estimates for small subspaces}\label{sec:flat}
The arguments use two normalizations. A family indexed by roots has total squared norm $O(n)$, while the gradient of one polynomial at one root has total squared norm $O(1)$. We distinguish them explicitly.

\subsection{Tensors and simultaneous operator bounds}
The symmetric tensor of $\sum_{|A|=k}\Ip{u_A}{\chi_A}$ has indices $(j,\lambda)$ consisting of a site $j$ and a component $\lambda\in\{1,\ldots,\hd\}$. For any ordering of the sites of $A$ it has entries $u_A/\sqrt{k!}$, with component indices permuted accordingly. All entries on repeated \emph{sites} are zero. Its Euclidean norm equals the polynomial $L^2$ norm. We refer to the $k$ positions as slots. Other indices such as a root or a row are kept separately. For a nonempty subset $S$ of slots, let $T_{(S)}$ be the matrix with row slots $S$, all other indices as columns, and write
\[
  K_S(T)=T_{(S)}T_{(S)}^\top .
\]
This notation includes summation over any extra column indices. A partial trace of $K_S$ retaining $R\subset S$ is $K_R$.

A bounded sequence of individual tensors is \emph{diffuse} if the largest squared slice norm at a site in any single slot tends to zero. Equivalently we may fix both site and component since the number of components is fixed. It is \emph{primitive} if in addition every matrix on a nonempty proper subset of its slots has operator norm tending to zero. In degree one only diffuseness is required.

Call a family $T$ with $\norm T^2=O(n)$ \emph{flat} if for every nonempty $S$ and every sequence of orthogonal projections $\Pi$ of rank $o(n)$ on those slots,
\begin{equation}\label{eq:flat}
       \norm{\Pi T}^2=o(n).
\end{equation}
Equivalently $n^{-1}\tr[K_S(T)\ind_{(L,\infty)}(K_S(T))]$ tends to zero in the order $\lim_{L\to\infty}\limsup_n$. To see this, split off the eigenvalues above $L$ in one direction, and for a diverging threshold use $\tr K_S(T)=O(n)$ to bound the rank in the other. This property is stable under finite sums, and under approximation to arbitrary accuracy in $\limsup_n n^{-1/2}\norm{\cdot}$.

We use the following elementary overlap estimate. Suppose $P$ on $A\cup B$ and $Q$ on $B\cup C$ are orthogonal projections, with $A,B,C$ disjoint sets of slots. Extend by identities. If $\tr_B P\preceq a I_A$ and $\tr_B Q\preceq b I_C$, then
\begin{equation}\label{eq:overlap}
  |\Ip{u}{v}|\le\sqrt{ab}\,\norm u\,\norm v
       \qquad(Pu=u,\ Qv=v).
\end{equation}
In orthonormal bases $p_\lambda(x,y)$ and $q_\mu(y,z)$ of their ranges, write $u=\sum_\lambda p_\lambda w_\lambda(z)$ and $v=\sum_\mu h_\mu(x)q_\mu$. Contract first in $z$ and in $x$ respectively. The two arrays on $(\lambda,\mu,y)$ have squared norms at most $b\norm u^2$ and $a\norm v^2$ by the partial traces. Apply Cauchy--Schwarz. Additional indices are handled by the same argument and summation.

\begin{lem}[Simultaneous approximation]\label{lem:caps}
A flat family of fixed order $k$ can be approximated to arbitrary accuracy in normalized Euclidean norm by families with $\norm{T_{(S)}}_{\op}$ bounded uniformly in $n$ for \emph{all} nonempty $S$. The approximants can preserve permutation symmetry of the slots and equivariance under simultaneous coordinate permutations and orthogonal changes of the auxiliary labels. Zeros on repeated sites and on occurrences of the root can be preserved.
\end{lem}
\begin{proof}
Fix $L>2^{k+1}$ and project $T$ in Euclidean norm onto the intersection of the convex balls
\[
    \norm{W_{(S)}}_{\op}\le M_{|S|},\qquad M_j=M L^j .
\]
The unique projection $W$ has the stated symmetries and $\norm W\le\norm T$. Metric projection onto the intersection gives
$T-W=\sum_S E_S$, with $E_S$ a normal to the corresponding ball at $W$. To verify this, describe the constraints by the compact collection of linear tests $\Ip{uv^\top}{W_{(S)}}\le M_{|S|}$ for unit $u,v$. The cone generated by active tests, viewed back in the tensor space, is closed. Indeed the active tests are compact and their inner products with $W$ are bounded below by $M>0$. If $T-W$ were outside that cone, a separating direction would have positive inner product with $T-W$ and nonpositive inner product with the active tests. Subtract a sufficiently small positive multiple of $W$ to make the latter inequalities strict. Compactness then permits a small feasible step in that direction, decreasing the distance. This proves the decomposition by collecting active tests with the same $S$. In particular the $E_S$ are nonnegative sums of top singular outer products $u v^\top$ with $W_{(S)}v=M_{|S|}u$. Thus $E_S$ is $W$ acted on by a positive semidefinite matrix on $S$, or equivalently by one on the complementary indices. On $S$ it is supported on the projection $P_S$ onto the top left singular space. Set $P_S=0$ for an inactive constraint.

In particular $\Ip{E_S}{W}\ge0$. For disjoint or nested $S,R$ we have $\Ip{E_S}{E_R}\ge0$ by choosing two disjoint sides for the positive actions. If $B=S\cap R$, $A=S\setminus R$, $C=R\setminus S$ are all nonempty, then
\[
 \tr_B P_S\preceq K_A(W)/M_{|S|}^2\preceq L^{-2}I,
 \qquad \tr_B P_R\preceq L^{-2}I .
\]
By \eqref{eq:overlap} the absolute cross term is at most $L^{-2}\norm{E_S}\norm{E_R}$. Consequently
$\sum_S\norm{E_S}^2\le 2\norm{T-W}^2$. Now
\[
  \norm{T-W}^2\le\Ip{T}{T-W}\le
      \sum_S\norm{P_S T}\,\norm{E_S}.
\]
Each rank is $O(n/M^2)$, so flatness gives $\lim_{M\to\infty}\limsup_n n^{-1/2}\norm{T-W}=0$. Here one can argue by contradiction along a subsequence with $M\to\infty$. Finally impose the required zeros. An equality mask is $\ind_{\{x=y\}}=\EE_\varepsilon[\varepsilon_x\varepsilon_y]$ for independent fair signs indexed by sites. Multiplication by this mask costs at most one in any flattening norm, since for fixed signs the actions on both sides are orthogonal. Its complement costs at most two. There are only finitely many masks, and imposing the zeros decreases the approximation error.
\end{proof}

\paragraph{Root families.}
We keep track of finite-dimensional actions of the point stabilizer, without assuming they are trivial. By an \emph{equivariant family} of order $k$ we mean maps $T_i$ from $\RR^m$ into order-$k$ tensors, with $m$ bounded independently of $n$, for which
\[
    \pi^{\otimes k}T_i=T_{\pi i}R_{\pi,i},\qquad
    R_{\pi\pi',i}=R_{\pi,\pi'i}R_{\pi',i}\qquad(\pi,\pi'\in\Gamma_n)
\]
for orthogonal matrices $R_{\pi,i}$. The images of the standard basis are the columns at root $i$. One may construct the family by starting with an intertwining map at root $1$ for the stabilizer, then transporting by chosen $\pi_i$ with $\pi_i1=i$. The matrix $R_{\pi,i}$ is then the stabilizer action of $\pi_{\pi i}^{-1}\pi\pi_i$. Flatness is imposed with the root and label indices both attached as extra indices. The normalization of the squared norm by $n$ gives exactly the sum of squared column norms at root $1$. The same applies to errors of equivariant approximations with the same action. We often select a single vector at root $1$ in a fixed linear combination of these columns and transport it by $\pi_i$. Such a selection is always controlled by the complete label sum, up to its squared coefficient norm. Finite combinations across different families use their direct sum.

Products of finitely many such flat families at the same root, with bounded column norms at each root, are flat. Indeed approximate by Lemma~\ref{lem:caps}. On a nonempty subset of slots use the bound from one factor it meets. For all other factors the individual partial traces are bounded by a constant times the identity, so summing over roots gives the required bound. Symmetrization and deletion of repeated sites preserve the conclusion. The root vectors $e_{(i,\lambda)}$ for fixed $\lambda$ are flat. Applying a fixed bounded component matrix on each slot also preserves flatness. This follows by the same approximation, since such operations are bounded on each side of every flattening.

\subsection{Random contractions and noisy estimates}
We give the two matrix facts used below. For a random matrix $B$ with $\EE\norm B_\HS^2=O(n)$ say its squared singular values have \emph{tight trace tails} if
\begin{equation}\label{eq:tails}
  \lim_{L\to\infty}\limsup_n
    n^{-1}\EE\tr\big[BB^\top\ind_{(L,\infty)}(BB^\top)\big]=0 .
\end{equation}
This is equivalent to approximation in normalized mean square by $B'$ with $\EE\tr[(B'B'^\top)^2]=O(n)$, where the constant may depend on the accuracy. Truncate singular values for one direction. For the other, with $P$ the displayed spectral projection,
\[
 \EE\norm{P B}_\HS^2 \le 2\EE\norm{B-B'}_\HS^2+
  2(\EE\rank P)^{1/2}\big(\EE\tr[(B'B'^\top)^2]\big)^{1/2},
 \qquad \EE\rank P=O(n/L).
\]
In particular \eqref{eq:tails} implies that a random projection of rank bounded by a deterministic $r_n=o(n)$ on either side, even one depending on the matrix, captures $o(n)$ expected squared norm. This is the rank convention below.

\begin{lem}[Contraction into independent noise]\label{lem:chaos}
Keep nonempty row and column groups of indices of a deterministic tensor and sum its other $k$ slots against independent standardized site letters $\chi$, using distinct sites within each monomial. Assume the tensor vanishes on the corresponding repeats.
\begin{enumerate}[label=(\roman*)]
\item If every flattening separating row from column has tight trace tails, the resulting random matrix has tight trace tails.
\item If the squared tensor norm is bounded and all these flattenings have operator norm $o(1)$, the resulting matrix has expected fourth Schatten power $o(1)$, that is, $\EE\tr[(BB^\top)^2]=o(1)$.
\end{enumerate}
Here the $k$ slots can be placed on either side in the hypotheses.
\end{lem}
\begin{proof}
First fix the component used in each of the $k$ summed slots. This is a coordinate restriction of the flattenings. At the end sum the bounded number of terms, using the triangle inequality for the fourth Schatten norm and for the approximation errors. Thus for a single step use a scalar centered letter of variance one and bounded fourth moment, writing $S=\sum_j\chi_j M_j$ with the matrices independent of this whole collection of letters. Put $A=\sum M_jM_j^\top$ and $B=\sum M_j^\top M_j$. Expanding the fourth moment conditional on the matrices gives
\begin{equation}\label{eq:fourth}
   \EE[\tr[(SS^\top)^2]\mid (M_j)]\le C(\tr A^2+\tr B^2).
\end{equation}
Only pairings and the all-equal terms contribute. The crossing pairing is bounded using
$|\tr(M_j M_l^\top M_j M_l^\top)|\le\norm{M_j M_l^\top}_\HS^2$.
In case (i) assume the two concatenations have tight trace tails. Project simultaneously on the left and right onto the spectral spaces of $A$ and $B$ below a cutoff $L$. The summed expected squared error is bounded by a constant times the sum of the two trace tails. The new $A,B$ have operator norm at most $L$. By \eqref{eq:fourth} the new $S$ has fourth Schatten moment $O_L(n)$. In case (ii) simply use \eqref{eq:fourth} at each step, starting from the bound $\tr[(MM^\top)^2]\le\norm{M}_{\op}^2\norm M_\HS^2$.

To use independent groups, randomly color the sites with $k$ colors. Restrict the $j$th summed slot to color $j$. Averaging and multiplying by $k^k$ recovers the desired matrix. For fixed coloring these restrictions are coordinate projections and the original bounds hold uniformly. Contract the groups in order. The two concatenations at each step are the previous flattenings with the new slot on opposite sides. Average over colors using convexity of the fourth power of the Schatten norm, and in (i) also convexity of the squared approximation error. Uniformity in (i) follows from the construction with fixed cutoffs, or by testing a worst sequence of colorings. The case $k=0$ is immediate.
\end{proof}

\begin{lem}[Residuals in small subspaces]\label{lem:proxy}
At an interior point of continuity for full prediction of the indicated target, the following hold.
\begin{enumerate}[label=(\roman*)]
\item Let $F=(F_i)$ be a fixed-degree homogeneous polynomial family with flat coefficients across roots. If $\Pi$ is a $Y$-measurable projection of rank $o(n)$, then
\[
 n^{-1}\EE\norm{\Pi(F-\EE[F\mid Y])}^2=o(1).
\]
\item For a single primitive polynomial $g$ of degree $d$ let $T_j=X_j^e D_{j,\lambda}g(Z)$, for $e=0,1$ and any component $\lambda$. Here $D_{j,\lambda}$ is component $\lambda$ of $D_j$. Then
\[
   \EE\norm{\Cov(T\mid Y)}_{\op}=o(1).
\]
\end{enumerate}
In (i) we can include any bounded number of labels. In both assertions projections may also use independent randomization conditional on $Y$.
\end{lem}
\begin{proof}
Use $W$ from \eqref{eq:weak}. Write
\[
       \chi(X_lY_l)=\alpha(Y_l)+\beta(Y_l) X_l
\]
with bounded vector functions $\alpha,\beta$, by taking the half sum and half difference. Replace $X_l$ by $W_l/\tau$ in this formula and in any external sign in (ii). Each monomial uses distinct sites, so the resulting proxy $B^*$ has conditional mean $B$ given $X,Y$.

Put $\xi_l=W_l/\tau-X_l$. Given $X,Y$ these signs after centering and scaling are independent with variance $\tau^{-2}-1$. With $\beta_A=\bigotimes_{l\in A}\beta(Y_l)$ and $\xi_A=\prod_{l\in A}\xi_l$ the exact error in (i) is
\[
       F_i^*-F_i=\sum_{A\ne\varnothing}
                \Ip{\beta_A}{D_A F_i(Z)}\,\xi_A.
\]
Thus for each size of $A$ we have a matrix with target row and site-set column. First keep all components of $D_A$ as column indices. Passing from these to the inner product is right multiplication by a block matrix of bounded operator norm, so it preserves tight trace tails by the singular value inequalities. One can use all site orderings and rescale by fixed factors. Lemma~\ref{lem:chaos}(i) applies to the matrix before multiplication since every separating flattening puts the substituted sites on the side away from the root. Consequently any rank $o(n)$ projection captures $o(n)$ expected squared proxy error at fixed $\tau$. Conditional second moments just weight the squared column norms by bounded constants.

In (ii) the coefficient of $\xi_A$ in row $j$, for $A\ne\varnothing$, is
\[
  \begin{cases}
   X_j^e\Ip{\beta_A}{D_A D_{j,\lambda}g(Z)},&j\notin A,\\
   e\,\Ip{\beta_{A\setminus j}}{D_{A\setminus j}D_{j,\lambda}g(Z)},&j\in A.
  \end{cases}
\]
For the first matrix, zero elsewhere, the restriction $j\notin A$ already holds since a second derivative at the same site is zero. The component restriction, row signs and bounded column operations are harmless. The expected squared operator norm is $o(1)$ by Lemma~\ref{lem:chaos}(ii). The fixed row $j$ as a slot of the tensor and at least one substituted slot are on opposite sides of each cut. In the terms substituting $X_j$ itself every column contains its row index in its site set. It therefore has at most $d$ nonzero entries. The squared operator norm is bounded by $d$ times the largest squared row norm, by Cauchy--Schwarz on each column. Writing $a_j=\norm{D_jg}_2^2$, the expected fourth power of the row norm is $O_{d,\tau}(a_j^2)$ by the fixed-degree moment bound and \eqref{eq:energy}. Since $\sum_j a_j=O(1)$ and $\max_j a_j=o(1)$, the expected maximum squared row norm tends to zero. This controls the projected proxy error for every rank-one projection. The estimates remain true with extra randomness independent of the proxy and input given $Y$.

Finally, writing $P^+B$ and $P B$ for prediction with and without $W$, respectively, we have
\[
 \EE\norm{\Pi(B-P B)}^2
   =\EE\norm{\Pi(B-P^+B)}^2+\EE\norm{\Pi(P^+B-P B)}^2
   \le\EE\norm{\Pi(B-B^*)}^2+\EE\norm{P^+B-P B}^2.
\]
This is orthogonality followed by conditional least squares. Use the proxy estimates and \eqref{eq:weak} in the appropriate normalization. Take $n\to\infty$ first and then $\tau\downarrow0$. For (ii) choose the top rank-one projection of the conditional covariance.
\end{proof}

% ---------- bridge ----------
\section{What posterior projection does to the coefficients}\label{sec:bridge}
Here is the main extension of the bridge argument in [J, Section 17] of \cite{dossier}. Throughout this section use a dense set of regular points, including the point of interest. Regularity is imposed for all targets in use, including full prediction of the vector in part (b) below.

\begin{prop}\label{prop:bridge}
At each of these points the following assertions hold.
\begin{enumerate}[label=(\alph*)]
\item For a flat equivariant family of homogeneous full targets $F_i$, let $R_i(Z)$ be the planted full predictions. Split each into the coefficients of $1$ and all components of $\chi_i$ at the root. At every fixed degree on the other sites, each coefficient family is flat.
\item For a single primitive polynomial $g$ of fixed degree, $e\in\{0,1\}$, and a component $\lambda$, let
\[
  T_j=X_j^e D_{j,\lambda}g(Z),\qquad
  R_j(Z)=X_j^e\EE[T_j\mid Y_{-j}].
\]
For every fixed positive degree $\ell$ the coefficient tensor of $(R_{j,\ell})_j$, with output row $j$ kept separately, has operator norm $o(1)$ on every nonempty subset of its $\ell$ noise slots, including the full subset.
\end{enumerate}
In (a) we assume the input tensors use either no root site or only the single root letter. This is all that is needed.
\end{prop}

Write $u=(u_A)_{|A|=k}$ in polynomial normalization and put $D_u=\sum_{|A|=k}\Ip{u_A}{D_A}$ for $k\ge1$. A superscript $(-i)$ on this operator omits terms with $i\in A$. By \eqref{eq:energy}, the operator norm on level $\ell$ is at most $\binom{\ell}{k}^{1/2}\norm u$. We use fixed coefficient arrays in the centered bases, with regularity for their spanning sets as in Section~\ref{sec:channel}.

\subsection{The bridge pairing}
Choose regular $s<q<t$ and put $h^q=T_{q,t}R(t)$ and $h=T_{s,t}R(t)$. For an orthonormal list $u_a$ of degree $k$ put
$v_{a,A}=(C_{s,q}^\top)^{\otimes k}u_{a,A}$ and consider
\[
 H_{ia}=(D_{v_a}^{(-i)}h_i^q)(Z_q)\quad\text{in (a)},\qquad
 H_{j1}=X_j^e(D_v h_j^q)(Z_q)\quad\text{in (b)} .
\]
The $v_a$ have Bessel bound one by \eqref{eq:C}. We suppress the index $a=1$ in (b).
In (a) the list length $r_n$ is $o(n)$. In (b) use just one unit $u$ which is diffuse. Superscripts on $D$ for the underlying parameter are understood. Write $\Ip{\cdot}{\cdot}_*$ for the expected inner product with roots averaged in (a) and rows summed in (b), and $\norm{\cdot}_*$ for the resulting norm. Additional family labels are summed. A list index $a$ is summed explicitly, or included in a matrix norm. The claim is
\begin{equation}\label{eq:bridge}
  \sum_a\Ip{D_{u_a}^{(-i)}R(s)}{D_{u_a}^{(-i)}h}_*=o(1),
\end{equation}
with no omission needed in (b) since $R_j$ ignores $j$.

\paragraph{Approximate observability.}
The planted predictions transform by $1$ in (a) and $c_j^e$ in (b) under $z\mapsto cz$. This remains true upon degradation. Put
$\mathsf S_A(X)=\bigotimes_{l\in A}S_{X_l}$ at $q$. By \eqref{eq:involution} each row of $H$ has the expression
\[
     \sum_A\Ip{v_{a,A}}{\mathsf S_A(X)(D_A h_l^q)(Y_q)}
\]
with the indicated omissions, where $l$ denotes the row. The norms of $D_A h_l^q(Y_q)$ and $D_A h_l^q(Z_q)$ are comparable pointwise with constants for order $k$, since $\mathsf S_A(X)$ and its inverse are bounded. The derivative arrays have bounded total second moments by \eqref{eq:energy} and \eqref{eq:C}. In particular $H$ has bounded norm by the Bessel bound.

Here is a convenient reformulation of \eqref{eq:local}. For $|A|,|B|\le k$ let $\delta_{AB}$ be the total variation distance between the conditional joint law of the sign tuples on $A,B$ and the product of their conditional laws. Use the observation being conditioned on in each application. Then $\delta_{AB}\le1$ always, and $\EE\delta_{AB}^2=O_k(1/n)$ on disjoint sets by the proof of \eqref{eq:local}. Thus for any two vectors $w_A,w_B$ fixed given the observation,
\begin{equation}\label{eq:tvbound}
 \norm{\Cov(\mathsf S_A(X)w_A,\mathsf S_B(X)w_B\mid\text{observation})}_\HS
       \le C_k\delta_{AB}\norm{w_A}\norm{w_B}.
\end{equation}
This follows by subtracting the expectation of the outer product under the product law and bounding each matrix by its Hilbert--Schmidt norm.

In (b) condition on $(Y_q)_{-j}$ in row $j$. The conditional variance is at most
\[
  C_k\left(\sum_{A,B}\norm{u_A}^2\norm{u_B}^2
                   \delta_{AB}^2\right)^{1/2}
       \sum_A\norm{D_A h_j^q(Y_q)}^2
\]
by \eqref{eq:tvbound} and Cauchy--Schwarz. Here $j$ is omitted and $\norm{v_A}\le\norm{u_A}$. The first factor tends to zero in mean square uniformly in $j$ by diffuseness, since the weight of intersecting pairs is at most
$\sum_l(\sum_{A\ni l}\norm{u_A}^2)^2\le k\max_l\sum_{A\ni l}\norm{u_A}^2=o(1)$. Bound the second factor by a constant times the same sum at $Z_q$. Approximate its derivatives by derivatives of a fixed degree truncation in the planted variables. The sum of squared errors over all rows and $A$ is uniformly small by the exponential multiplier. Since the first factor is bounded, the cost in the summed variance bound is arbitrarily small by Cauchy--Schwarz. At fixed cutoff the $L^2$ norm of each sum of squares is bounded by a constant times its mean by the moment estimate. Summation proves the total conditional variance is $o(1)$.

In (a) condition on all of $Y_q$. For a fixed root and label let $w_A=D_A h_i^q(Y_q)$ on sets avoiding $i$, and $\eta_A=\EE\norm{D_A h_i^q(Z_q)}^2$. Then
\[
    \sum_A\eta_A=O(1),\qquad \max_{j\ne i}\sum_{A\ni j}\eta_A=O(1/n).
\]
For the second bound sum over all labels, use constancy within each point-stabilizer orbit and apply \eqref{eq:bitorbit}. Clip $w_A$ radially at norm $B\sqrt{\eta_A}$. The total expected squared clipping error tends to zero uniformly as $B\to\infty$. Indeed $\norm{w_A}\le C_k\norm{D_Ah_i^q(Z_q)}$. Use that the clipping loss in norm is Lipschitz in the magnitude and truncate the latter derivatives as before. The truncated fourth moments are bounded by $C_{\rm cutoff}\eta_A^2$ by orthogonality of the differentiated levels and the moment estimate. Take the cutoff first. The Bessel bound and boundedness of $\mathsf S_A(X)$ control the summed contraction errors by a constant times this total.

With clipped vectors, let $C$ be the conditional covariance matrix of the whole array $(\mathsf S_A(X)w_A)_A$. By \eqref{eq:tvbound},
\[
 \EE\norm C_\HS^2\le C_k B^4\left[
      \frac{1}{n}\Big(\sum_A\eta_A\Big)^2+
         \sum_{j\ne i}\Big(\sum_{A\ni j}\eta_A\Big)^2\right]=O_B(1/n).
\]
Contraction against the list $v_a$ with omissions corresponds in this trace to a positive contraction of rank at most $r_n$. Thus the expected trace after contraction is $O_B(\sqrt{r_n/n})$. Taking $B$ large proves approximate observability in (a) as well.

Consequently in the indicated normalization
\begin{equation}\label{eq:LH}
  \norm{H-L}_*=o(1),
\end{equation}
where $L$ denotes the conditional expectations just used. Couple $s,q$ by \eqref{eq:fresh}. At each site put
\[
 \xi_l=\Cov(\chi_{s,l}\mid Z_{q,l})^{-1}
       \big(\chi_{s,l}-\EE[\chi_{s,l}\mid Z_{q,l}]\big),\qquad
 U_a^*=\sum_{|A|=k}\Ip{u_{a,A}}{\bigotimes_{l\in A}\xi_l}.
\]
The covariance is invertible since the conditional law has full support. These vectors are bounded for fixed $s<q$. Given $X,Z_q$ they are independent and centered, with $\EE[\xi_l\chi_{s,l}^\top\mid X,Z_q]=I$. Products on different sets are orthogonal conditionally and each product has bounded conditional covariance. In particular
\begin{equation}\label{eq:bridgebound}
 \EE[U^* (U^*)^\top\mid X,Z_q]\preceq C_{s,q,k}I.
\end{equation}
In (a), apply Lemma~\ref{lem:proxy}(i) to the span of the columns of $L$ given $Y_s,Y_q$. The added $Y_q$ is conditionally independent of $X$ given $Y_s$. By \eqref{eq:bridgebound} the normalized second moment of $LU^*$ is bounded. Hence
\[
    \Ip{F(s)-R(s)}{LU^*}_*=o(1).
\]
Replace $L$ by $H$ by \eqref{eq:LH}--\eqref{eq:bridgebound}. We can delete the terms of $U_a^*$ containing $i$ in row $i$. Indeed the squared error conditional on $X,Z_q$ is at most
\[
  C\left(\sum_{a,A\ni i}\norm{u_{a,A}}^2\right)\left(\sum_a |H_{ia}|^2\right),
\]
whose expectation averaged over roots is $O(kr_n/n)$ since the last factor has bounded expectation at each root.

In (b) let $\wt T_j=\EE[T_j\mid Y_s]$ and $\wh T_j=\EE[T_j\mid (Y_s)_{-j}]$ at the same parameter. Let $\Pi$ project on the direction of $L$ (zero if $L=0$). Lemma~\ref{lem:proxy}(ii) and \eqref{eq:bridgebound} give
\[
 \left|\EE\sum_j(T_j-\wt T_j)L_{j1}U_1^*\right|
 \le \left(\EE\norm{\Pi(T-\wt T)}^2\right)^{1/2}
        \left(\EE\norm{L U_1^*}^2\right)^{1/2}=o(1).
\]
Indeed $\Pi$ is known given $Y_s,Y_q$, and $T$ is independent of $Y_q$ conditional on $Y_s$. This estimate does not require $U_1^*$ to be observable. We verify the change from $\wt T$ to $\wh T$. Omit terms through $j$ from $U_1^*$ in row $j$. This costs $o(1)$ since the conditional second moment of those terms in \eqref{eq:bridgebound} is $O(\max_j\sum_{A\ni j}\norm{u_A}^2)=o(1)$.

Write $m_j=\EE[X_j\mid (Y_s)_{-j}]$, $\Delta_j=\Cov(X_j,T_j\mid (Y_s)_{-j})$ and suppress $s$ on letters. Because $T_j$ ignores $Y_j$ given $X,Y_{-j}$, for $Y_j=(a,l)$ we have
\[
 \wt T_j-\wh T_j=\frac{\rho_a l}{1+\rho_a l m_j}\Delta_j .
\]
In the expectation against $L_{j1}U_1^{*(-j)}$ this can be replaced by
\begin{equation}\label{eq:edgeupdate}
     w(m_j)\Delta_j\big(X_j-\EE[X_j\mid Y]\big),\qquad
     w(m)=\frac{\sum_a\pi_a\rho_a^2/(1-\rho_a^2m^2)}
                    {\sum_a\pi_a(1-\rho_a^2)/(1-\rho_a^2m^2)}.
\end{equation}
Indeed after integrating $Y_j$ at fixed input and other sites, both expressions have mean $\Delta_j(X_j-m_j)$ times the numerator in $w(m_j)$. The denominator is bounded away from zero. The other factors ignore this site. We can restore all terms of $U_1^*$ here at the same vanishing cost. Put $a_j=\EE|T_j|^2$, so $\sum a_j=O(1)$ and $\max a_j=o(1)$. Conditional Jensen and the fixed-degree bounds give $\norm{\Delta_j}_8=O(\sqrt{a_j})$. Thus
\[
 \EE\sum_{j,k}\Delta_j^2 \Delta_k^2 V_{jk}^2
 \le C\sum_j a_j^2+C\sum_{j\ne k}a_j a_k(\EE V_{jk}^2)^{1/2}=o(1),
\]
by \eqref{eq:V} and $|V_{jk}|\le1$. The conditional covariance of the vector in \eqref{eq:edgeupdate} therefore has expected operator norm $o(1)$. The rank-one argument applies again. This proves
\[
    \EE\sum_j(T_j-\wh T_j)H_{j1}U_1^*=o(1),
\]
where we used \eqref{eq:LH}--\eqref{eq:bridgebound} once more. The external $X_j^e$ signs cancel.

In either calculation integrate the bridge letters at fixed $X,Z_q$. By multilinearity the conditional expectation of a planted function $g(Z_s)$ times $\bigotimes_{l\in A}\xi_l$ equals the conditional expectation of $D_Ag(Z_s)$. Moreover
\[
      D_A h=C_{s,q}^{\otimes k}T_{s,q}D_A h^q,\qquad
      D_u h=T_{s,q}D_v h^q .
\]
For example, with $u,v$ restricted to the allowed sets and $g$ the planted residual in one row, the calculation is
\[
 \begin{aligned}
  \EE[g(Z_s) U^*(D_v h^q)(Z_q)]
   &=\EE[(D_u g)(Z_s)(D_v h^q)(Z_q)]\\
   &=\EE[(D_u g)(Z_s)(D_u h)(Z_s)] .
 \end{aligned}
\]
Here $U^*$ uses the same restricted coefficients as $D_u$. The first line integrates the cleaner noise conditional on the noisier one. The second integrates in the opposite direction.

The contribution of the original target tends to zero. In (a) this follows by flatness on $k$ slots and \eqref{eq:energy}, with a root-only target giving zero directly. In (b) contracting $D_{j,\lambda}g$ on $k$ slots leaves the row $j$ free, so the assertion follows from primitivity. In both cases the other contracted factor has bounded squared norm by smoothing and Bessel's inequality. This proves \eqref{eq:bridge}.

\subsection{Removing the smoothing}
First we record a diffuseness fact for (b). For every site $l$, deleting from $T$ all monomials using $Z_l$ costs $o(1)$ in total squared norm uniformly in $l$, since the input tensor is diffuse at fixed degree. Denote the result by $T^0$. We have
\[
 \EE\norm{\Cov(X_l,T^0\mid Y)}^2=o(1)
\]
by Lemma~\ref{lem:proxy}(ii), the conditional variance bound for $X_l$, and the deletion error. Restoring $Y_l$ multiplies the covariance before restoration by $(1-\rho_a^2)/(1+\rho_a u m_l)^2$ at $Y_l=(a,u)$, bounded away from zero. The binary update formula therefore gives a total expected squared oscillation $o(1)$ in letter $l$ of $\EE[T^0\mid Y]$. The same holds for $\wt T$ since any choice of the letter given all others has probability bounded below.

Now $\wh T_j=\EE[\wt T_j\mid Y_{-j}]$. For $j=l$ the oscillation in $l$ is zero. For $j\ne l$ averaging over $Y_j$ costs at most a constant factor in the preceding sum of squared oscillations, apart from the change of weights in this average. The change of $\PP(Y_j=y\mid Y_{-j})$ across letter $l$ is bounded by $C|\Cov(X_j,X_l\mid Y_{-\{j,l\}})|$ by the binary update. Each evaluation of $\wt T_j$ at fixed values of the two letters has fourth moment at most $C a_j^2$, since their conditional probabilities given all other letters are bounded below. Thus the weight change costs $O(\sum_j a_j/\sqrt n)=o(1)$ by Cauchy--Schwarz and Section~\ref{sec:channel}. Planting preserves the squared oscillations since it only flips signs and permutes the evaluations. We have proved
\begin{equation}\label{eq:edgediffuse}
       \max_l\sum_j\EE \norm{D_l R_j}^2=o(1).
\end{equation}
In particular a left singular vector of any fixed level on any nonempty set of noise slots, for a singular value bounded below, is diffuse. Its slice norms are bounded by the corresponding tensor slice norms divided by that singular value.

We finish both assertions by induction on $k$, the number of projected slots, simultaneously at all the selected regular points and at all fixed levels. In (a) take an arbitrary projection $\Pi$ of rank $o(n)$ on $k$ slots. In (b) take a projection of rank one onto a diffuse vector. The latter suffices by \eqref{eq:edgediffuse}. We may restrict to symmetric distinct-site tensors on these slots. In (a) projecting the test space onto that subspace can only increase the captured norm and does not increase dimension. In (b) use the actual singular vectors if the claim fails.

Write $S$ for one of the fixed level tensors, with $l$ available slots (in (a) the coefficient of a root basis function, on the off-root sites). Write $\norm{\cdot}_*$ also for the corresponding normalized tensor norm. We claim
\begin{equation}\label{eq:slotcount}
    \sum_{A\subset[l],\,|A|=k}\norm{\Pi_A S}_*^2
        \le(l/k)\norm S_*^2+o(1),
\end{equation}
where $\Pi_A$ acts on those slots. For $k=1$ this is immediate. For distinct overlapping $A,C$ let $B=A\cap C$. On $C\setminus A$, in $\Pi_A S$, discard the spectral space of $\tr_B \Pi_C$ above $\epsilon>0$. This has rank $o(n)$ in (a) and bounded rank in (b), since its trace is the rank of $\Pi$. It commutes with $\Pi_A$ and costs $o(1)$ by the induction hypothesis. Make the corresponding deletion on $A\setminus C$ in $\Pi_C S$. The remaining inner product is at most $\epsilon$ times the product of the original two norms, by the proof of \eqref{eq:overlap} with the free vectors restricted to the low spectral spaces. Thus $\Ip{\Pi_A S}{\Pi_C S}_*=o(1)$. For any fixed slot the sum of squared norms over $A$ through that slot equals the squared norm of the sum up to $o(1)$, and is its inner product with $S$. By Cauchy--Schwarz it is at most $\norm S_*^2+o(1)$. Sum over slots and divide by $k$.

Take a subsequence giving limits of the squared contraction norms at every total level $\ell$ for $R(s)$ and for $h=T_{s,t} R(t)$ at a countable sequence of regular $t\downarrow s$, as well as limits of the cross terms. Denote these squared norms, summed over the orthonormal list, by $x_\ell,y_\ell(t)$. By symmetry and the polynomial normalization the squared contraction norm is exactly the left side of \eqref{eq:slotcount}, summed over root letters when present. Indeed a contraction in specified slots gets the factor $\binom{l}{k}^{1/2}$ in polynomial normalization. Hence
\[
    \sum_\ell x_\ell<\infty,\qquad
    \sum_\ell y_\ell(t)=O_s(1)
\]
using regularity, \eqref{eq:slotcount} and \eqref{eq:approxenergy}. In applying \eqref{eq:slotcount} to $h$ the lower-order induction bounds carry over from $t$. In fact in each flattening the component changes act by contractions on both sides. Pulling back any test subspace by the transpose on its side does not increase rank. Root components mix only within the fixed root basis. The level norms gain the factor $e^{-c(t-s)\ell}$ by \eqref{eq:C}. For fixed $t$ we can pass \eqref{eq:bridge} to the sum of the limiting level pairings. The absolute tail beyond level $L$ is bounded at finite length by a constant times $\sup_{\ell>L}\binom{\ell}{k}e^{-c(t-s)\ell}$, by Bessel's inequality and Cauchy--Schwarz. In the limiting sum the tail is at most $O_s(1)(\sum_{\ell>L}x_\ell)^{1/2}$ uniformly for $t$ near $s$. By \eqref{eq:bitapprox}, each fixed level pairing tends to $x_\ell$ as $t\downarrow s$. It follows that $\sum x_\ell=0$. This proves the induction, since in (b) the resulting assertion for rank one gives it for every bounded rank, and establishes Proposition~\ref{prop:bridge}.

% ---------- limits ----------
\section{A Gaussian representation closed under prediction}\label{sec:limits}
This section specifies the coordinates on which the proof operates. The need to represent the predictions of the coordinates themselves is important.

\subsection{Primitive factors}
We can work in Hilbert ultraproducts of the coefficient spaces. Fix a free ultrafilter along a subsequence, identify norm-null sequences with zero, and take the limiting inner products. Every countable collection of approximations, moment limits and vanishing norms used in building the coordinates can equally be retained by an ordinary subsequence. We explain this choice at the end of the section.

For ordered slots the space of diffuse tensors is the orthogonal direct sum over partitions of the slots of the closed spans of products of primitive tensors on the blocks. Indeed a tensor orthogonal to products across every proper cut is primitive. Otherwise singular vectors for a singular value bounded below are diffuse, by the slice bounds divided by that value, and give a nonzero pairing with a product. Induct on the number of slots. For orthogonality of different partitions choose a cut respecting one partition and splitting a block of the other, interchanging the two if necessary. The first product has rank one across the cut and the other has vanishing operator norm. We use this argument in the subspace of tensors zero on repeated sites. In a proper cut of such a tensor the nonzero singular factors vanish on their own internal repeats, and deleting coincidences between factors costs $o(1)$ by diffuseness. Indeed the squared loss for a particular coincidence is bounded by the maximum squared slice mass in one factor times the squared norm of the other. The same reasoning keeps all slots off a specified root. Symmetric tensors can be approximated with symmetric primitive factors by symmetrizing the approximation, first within each block.

\begin{lem}[Choice of the factors]\label{lem:factors}
At a fixed positive degree suppose a symmetric, off-root tensor at root $1$ is a column of a flat equivariant family with a bounded number of labels. Then its expansion uses at most countably many primitive factors, each representable by a column of such a family, or a finite linear combination of such columns. The factors may be chosen orthonormal at each degree at root $1$ in the limit, jointly for any countable collection of inputs.
\end{lem}
\begin{proof}
The sum of one-site slice masses over labels at root $1$ is constant within each stabilizer orbit, so each input is diffuse by \eqref{eq:bitorbit}. We induct on the order, proving the assertion for the component on each specified partition, before symmetrizing over different partitions. Degree one is immediate. Fix a proper cut. For input columns $u_\lambda$ at the chosen root put $A=\sum_\lambda K_S(u_\lambda)$ on one side $S$. It commutes with the stabilizer and has bounded trace. A left singular vector $v$ of one column with singular value at least $\eta>0$ satisfies $\eta^2 vv^\top\preceq A$. Projecting it to the spectral space of $A$ above $\delta$ costs at most $\sqrt{\delta}/\eta$ in norm. This space has bounded dimension for fixed $\delta$. Transport an orthonormal basis from root to root. It is an equivariant family, and is flat because its projection is dominated by $\delta^{-1}A$, also after partial traces and summation over roots. The same proof applies to the other side. The spaces consist of symmetric tensors on their slots and retain the zero conditions.

To see explicitly that the proper-cut parts are accounted for, project each input column onto the closed span of products across this cut. This is the limit in norm of singular truncations at positive thresholds tending to zero. In fact their increments are orthogonal, and the residual pairs to zero with each product by the flattening bound. On diffuse tensors this projection keeps precisely the partition summands whose blocks respect the cut. Fix now a partition $\pi$ with at least two blocks and take a cut respecting it. The projection onto the $\pi$ component factors on a product across the cut as the two projections onto the respective restricted partitions. This follows from the orthogonal decomposition on each side. In the singular truncation, approximate each singular vector as above, then take these two projections. By the induction hypothesis each projected factor can be approximated using the allowed primitive blocks. Letting the errors tend to zero proves the assertion for this particular $\pi$. In the argument one can take a further subsequence in the ultrafilter, or take limits of coefficient vectors in the bounded-dimensional label spaces, to make the coefficients in each approximation independent of the length.

For clarity about the last, one-block part, project each column onto the primitive subspace and choose representatives. This projection commutes with every sequence of stabilizer actions. The finitely many representatives therefore obey the original label transformation law up to $o(1)$ uniformly in the stabilizer. Otherwise a maximizing sequence of permutations would violate commutation, after taking the limit of its bounded-size orthogonal label matrices. More explicitly, if $L$ is the array of chosen representatives at root $1$, replace it by
\[
     |\Gamma_{n,1}|^{-1}\sum_{\pi\in\Gamma_{n,1}}\pi^{\otimes k} L R_{\pi,1}^{-1}
\]
where $\Gamma_{n,1}$ is the stabilizer and $k$ the order. This changes the representatives by $o(1)$ and makes the law exact. Transport these columns to all roots. Their flatness follows by subtraction from the original columns. Indeed the approximations for the other parts are flat by the product property following Lemma~\ref{lem:caps}, and arbitrary transports of their columns preserve the approximation errors. This works for each of the original boundedly many labels. Symmetrization and restriction off repeats and off the root can be made before averaging, and preserve the primitive components for symmetric inputs. This proves the induction. Only countably many factors are needed for arbitrarily good approximations. Apply Gram--Schmidt to their lists in the limiting Hilbert spaces, skipping zero remainders. Each new factor is a finite linear combination as asserted.
\end{proof}

\subsection{The Gaussian calculus used here}
Write $g_a$ for orthonormal symmetric primitive representatives at the chosen root, and $d_a$ for their orders. Use the same letters for the centered polynomials. We use $G_a$ for their limits and $(A_i,\zeta)$ for the root noise $Z_i$, consisting of its type and its sign. A disjoint product $\diam$ of polynomials multiplies monomials on disjoint sets only and discards all other products. For $\alpha$ a finitely supported multi-index write
\[
 |\alpha|=\sum_a\alpha_a,\quad w(\alpha)=\sum_a d_a\alpha_a,\qquad
 \Phi_\alpha(G)=\prod_a\frac{\He_{\alpha_a}(G_a)}{\sqrt{\alpha_a!}},
\]
with the probabilists' Hermite polynomials $\He_l$. Include the root by writing $\Phi_{\alpha,e}=\Phi_\alpha\theta_e(Z_i)$, with $\theta_0=1$ and $\theta_e=\chi_e$ the $e$th component function for $1\le e\le\hd$. We use the following facts.
\begin{enumerate}[label=(\roman*)]
\item The $g_a$ converge jointly on each finite list, in law and in moments, to independent standard normals. They are independent of the root.
\item The disjoint products $\prod_a^{\diam}g_a^{\diam\alpha_a}/\sqrt{\alpha!}$ agree in limiting $L^2$ with the polynomials $\Phi_\alpha((g_a)_a)$. Thus weighted level $w(\alpha)$ corresponds to physical degree $w(\alpha)$. Root factors add $\ind_{\{e\ne0\}}$ to the physical degree. The number of primitive blocks is $|\alpha|$.
\item For a primitive representative $g_a$ the contraction $D_{g_a}$ acts as $\partial_a$ in the representation. This holds for each finite product of contractions on exponentially decaying physical levels, that is, when $\sum_\ell R^{2\ell}\norm{h_\ell}_2^2$ is bounded for some $R>1$.
\item For off-root polynomials the physical gradients satisfy
\begin{equation}\label{eq:Gram}
        \sum_j\Ip{D_jg_a}{D_jg_b}
          \longrightarrow d_a\ind_{\{a=b\}}\quad\text{in }L^2.
\end{equation}
For a fixed polynomial $P$ of finitely many primitives the physical gradient of $P((g_a)_a)$ can be replaced in total mean square by
$\sum_a(\partial_a P)((g_b)_b)\,(D_jg_a)_j$.
\end{enumerate}

Here are details. With independent standard Gaussian vectors of dimension $\hd$ at the sites, Wick expansion of a moment pairs tensor slots. An edge pairing only part of a block to another block gives a contraction of norm $o(1)$ by primitivity, as the other tensor has bounded Hilbert--Schmidt norm. If one block is wholly used but the other only partly, use the latter. In this argument always contract all edges between the chosen pair. The remaining network is bounded by the product of tensor norms by successively merging adjacent vertices along all their shared legs. Only pairings of whole blocks survive. The symmetric tensor for a disjoint product of orders $k_1,\ldots,k_m$ is the symmetrized tensor product times $\sqrt{(\sum k_j)!/\prod k_j!}$, with repeated sites deleted. In the Wick expansion first discard all pairings internal to any disjoint product, since its tensor is zero on repeats. For the remaining pairings one can omit the masks deleting coincidences between factors. The error is $o(1)$ in tensor norm at fixed orders and the pairing bound applies with each product grouped as one vertex, since no internal edges remain. The prohibition of internal pairs is exactly the Hermite subtraction. In particular the norm and cross moments with polynomials in the primitives give (ii).

The moment comparison with the original product letters can be seen by replacing sites one at a time, including the diffuse multilinear disjoint products as additional variables. Terms involving the site at most twice agree. The others are $O(I_j^{3/2})$ by the fixed-degree moment bound, with $I_j$ the sum of squared coefficient masses through that site on the finite list. Their sum tends to zero since $\max I_j=o(1)$ and $\sum I_j=O(1)$. Moment determinacy gives (i), and this also transfers (ii). For (iii), on a disjoint product a partial contraction of any block vanishes as before. Contracting several whole blocks with one primitive vanishes by primitivity of the latter. Removing one matching block occurs once per occurrence. To check the constant, contracting $k$ slots of a level-$m$ tensor by $D_{g_a}$ contributes $\sqrt{\binom{m}{k}}$ in tensor normalization, with $k=d_a$. In the symmetrization the fraction using one specified block of size $k$ is $1/\binom{m}{k}$. Together with the product normalization above this leaves exactly the normalization of the remaining product. The factor from $\alpha_a$ possible choices and the division by $\sqrt{\alpha!}$ give the Hermite derivative coefficient $\sqrt{\alpha_a}$. The contraction bounds from \eqref{eq:energy} and the exponential tail give the extension by truncation.

For \eqref{eq:Gram} the expectation follows by polarization of \eqref{eq:energy}. For Gaussian input, multiplication after contraction of one slot leaves only the constant in the limit. Every nonconstant term contains a contraction on a proper nonempty part of some block. To check the second moment for the actual letters, write the left side as $A+\chi_l^\top B+\chi_l^\top C\chi_l$ at a site $l$, with $A,B,C$ independent of that letter. Uniformly during replacement,
\[
   \norm{B}_2=O(\sqrt{I_l}),\qquad \norm{C}_2=O(I_l).
\]
Indeed use Cauchy--Schwarz over $j$, the moment bound, and $\sum_j\norm{D_lD_jg_a}_2^2=(d_a-1)\norm{D_lg_a}_2^2$. Only $BC$ and $C^2$ can affect the comparison. Finally Taylor expansion across a change of letter gives an error $O_P(I_j)$ in $L^2$ at site $j$ in the polynomial chain rule, again by fixed-degree moments. Squaring and summing proves (iv). At a fixed degree cutoff an $o(1)$ approximation in $L^2$ automatically has $o(1)$ gradient error by \eqref{eq:energy}.

We say a sequence is represented by $h(G,A_i,\zeta)$ if finite polynomials in the listed variables approximate the sequence and $h$ simultaneously to arbitrary accuracy in limiting $L^2$. It follows from (i)--(ii) and the partition decomposition that expansions of the fixed physical levels with uniformly small $L^2$ tails give such a representation. In this description, an entire physical level is an orthogonal sum of Hermite products at its weighted degree. Within it the sum of partition components with $r$ blocks is precisely the ordinary Gaussian level $r$ on the off-root variables. Indeed symmetrization permutes the partition summands and preserves their number of blocks. The disjoint products in (ii) span their symmetric parts. We next describe the action of degradation.

\subsection{The countable construction}\label{sec:selection}
We build a list with the following properties at one final regular point $s$.
\begin{enumerate}[label=(\roman*)]
\item At a dense collection of worse points for each target, the planted full predictions of the root sign and of each listed primitive are represented using the same list (in the respective centered bases). The list itself has the properties of Lemma~\ref{lem:factors}.
\item These predictions are represented at $s$ as well. Write $U_a(G,A_i,\zeta)$ for the limit of the prediction of $g_a$. They have finite weighted energy, in particular
\begin{equation}\label{eq:Uaenergy}
          \EE\sum_b d_b |\partial_b U_a|^2<\infty
                     \qquad\text{for each }a.
\end{equation}
\item At $s$, Proposition~\ref{prop:bridge}(b) applies to all the $g_a$. In addition, the predictions given $Y_{-j}$ of each of the following arrays have bounded total physical energy in planted form,
\begin{equation}\label{eq:testarray}
   t_j^0=\big((D_jg_b)\diam\phi^{(-j)}\big)(Z),\qquad
          X_j^\eta (t_j^0)_\lambda,\quad
          \eta=0,1,\quad 1\le\lambda\le\hd.
\end{equation}
Here the second expression specifies the targets, $\phi$ is the disjoint representative of any one $\Phi_{\alpha,e}$, and $\phi^{(-j)}$ has all monomials through $j$ deleted. The bound is required separately for each fixed test. It need not be uniform over the list.
\end{enumerate}

Here is the order of choices. Throughout, the representatives are arrays of coefficients in the standardized one-site basis. Once chosen, an array is used unchanged at all channel parameters.
\begin{enumerate}[label=\arabic*.]
\item Start with full prediction of $\chi_i$ at all roots. Its coefficient family is flat. Select a countable dense set of simultaneous regular parameters as in Section~\ref{sec:channel}. Proposition~\ref{prop:bridge}(a) gives flatness of every fixed level split at the root. The predicted columns are still equivariant, since the product channel and the posterior projection commute with the permutations. Apply Lemma~\ref{lem:factors} to the countably many levels and parameters. The energy bounds make the degree tails uniformly small for each prediction. Keep the resulting primitive list. For every primitive of order $d$ adjoin all its transforms by $B^{\otimes d}$ for rational component matrices $B$. Repeat this closure whenever new primitives are introduced. Such operations preserve diffuseness, primitivity, equivariance and flatness by the bounds on each side of a cut. A finite spanning set at each degree covers all real matrices, since the space of operators on the component indices is finite dimensional and the map $B\mapsto B^{\otimes d}$ is continuous.
\item At each subsequent stage include as full targets all the columns of the equivariant families supplying primitives chosen so far. Select another dense set of simultaneous regular parameters and repeat the construction for their full predictions. For regularity include the finite spanning lists of Section~\ref{sec:channel} and use all the countably many full families, with the normalization by $n$ and the sum over their labels. The squared norms at root $1$ summed over those labels equal the normalized ones at every parameter. Consequently the bounds for individual columns at the chosen root follow as well. Keep the old lists, allowing linear dependence at this stage.
\item After each stage choose an ordinary subsequence retaining all the preceding limits, including inner products, diffuseness, vanishing flattening norms, and fixed approximation errors. To pass from an ultrafilter construction to this choice take representatives of the countably many factors and approximations and impose successively the first finitely many limiting tests to within errors tending to zero. Include normalized trace tails at integer thresholds to retain flatness. The symmetry laws hold at finite length. Diagonalize the nested subsequences. Now apply Gram--Schmidt in an enumeration of the union at each degree. Each resulting primitive uses only finitely many original columns, and conversely each original column has a finite expansion in the new basis in the limit. At any stage after those finitely many columns have been listed together, their predictions at the dense set from that stage were all incorporated. Linearity and $L^2$ contraction give (i) for their combination.
\item Finally take the subsequence for regularity at $s$ and at a further dense set for the final list of full targets, their full and omitted-site gradient predictions for both external sign choices, and the omitted-site predictions of \eqref{eq:testarray}. Use a sum over $j$ for each of these vector targets at the chosen root. Their total squared norms are bounded since the degrees are fixed and a disjoint product has bounded norm at fixed degrees by symmetrization. All earlier limits persist. This gives (iii). For (ii) use \eqref{eq:bitapprox}, now with the fixed final target, taking $t\downarrow s$ through continuity points for that target at which we have the predicted representations.
\end{enumerate}
To justify the last choice of $t$ even if the final Gram--Schmidt coefficients were only determined later, apply \eqref{eq:continuous} to the finite combination using the \emph{family} from a stage at which all its columns had already been included. Its limiting family residual curve is differentiable at the earlier dense set. When selecting $s$, also require differentiability there for every such earlier family curve. This is a countable requirement imposed before choosing $s$. For each temporarily transformed target the increments for an individual column are bounded by those for its family by \eqref{eq:Q} and equivariance. The increments for a finite combination are bounded by a fixed multiple of the sum for its columns, again by \eqref{eq:Q}. Hence the chosen dense points are continuity points for the combination, and the same estimates \eqref{eq:bitapprox}--\eqref{eq:approxenergy} hold from $s$ to them. One may equivalently use the combination of the actual representatives, since changing representatives by $o(1)$ at a fixed degree changes the predictions by $o(1)$ uniformly on $I$.

\paragraph{Action of a component contraction.}
Let $C$ be any component matrix of norm at most one. On the Gaussian coordinate Hilbert space let $L_C$ be the induced map on primitive vectors of each weight $d$ given by $C^{\otimes d}$ acting on their physical components. This is well defined. The construction gives a finite expansion of every transformed basis vector, including after Gram--Schmidt, since each new vector and each old one involve a finite combination of the others. Null representatives remain null. We have
\[
   L_C^*=L_{C^\top},\qquad
   \norm{L_C|_{d}}_{\op}\le\norm{C}_{\op}^d .
\]
Both statements follow by taking inner products of the tensors. In particular $L_C$ and its adjoint take finitely supported vectors to finitely supported vectors.

Write $\mathcal T_L$ for Gaussian averaging given $G$, with argument
$L^\top G+(I-L^\top L)^{1/2}\widetilde G$ and independent standard $\widetilde G$. This is interpreted coordinatewise in $L^2$. It takes a Wick product of linear forms to the Wick product with their coefficient vectors acted on by $L$, and its adjoint is $\mathcal T_{L^*}$. To verify the rule apply the average to $\exp(\Ip vG-\norm v^2/2)$ for finite $v$, obtaining the same exponential with $Lv$, and compare Taylor coefficients. The adjoint identity follows by interchanging the two standard Gaussian marginals.

For $C=C_{s,t}$ the operation $T_{s,t}$ on a represented off-root function thus corresponds exactly to $\mathcal T_{L_C}$. Indeed the component matrices act separately on each disjoint factor. The rule follows on finite disjoint products by (ii) and multilinearity, then on general represented functions by $L^2$ contraction. At the root apply $K_{s,t}$ separately. Weighted levels are preserved and the norm bound on total level $\ell$ is $e^{-c(t-s)\ell}$ by \eqref{eq:C}. In particular the smoothed predictions from the selected $t>s$ are represented. Taking $t\downarrow s$ gives (ii) for the actual predictions at $s$ by \eqref{eq:bitapprox}. More explicitly the limiting functions are Cauchy in $L^2$ by joint representation of any two and comparison to the same finite-length prediction at $s$. Equation \eqref{eq:Uaenergy} follows by truncating levels and using \eqref{eq:Kprime}.

\paragraph{The root.}
The full prediction of the root noise sign is represented, since this sign is a linear combination of the root basis functions. Its representation is
\begin{equation}\label{eq:root}
      U_*=\frac{\rho_{A_i}+\zeta f(G)}{1+\rho_{A_i}\zeta f(G)}
\end{equation}
at $s$, suppressing the parameter on the reliabilities.
Indeed the finite formula has $f_i(Z)$ in place of $f$, by the binary posterior update. Invert the bounded transform, whose inverse is Lipschitz on $[-1,1]$, and multiply by the root sign. This gives a representation of $f_i$ at $s$ and at the corresponding dense set. It uses no root atom, as the finite $f_i$ is independent of the root letter and uses only the off-root variables. More explicitly, projection onto the off-root variables is an $L^2$ contraction and one can apply it to every approximant. Bounded continuous transforms of represented quantities are represented, by joint approximation and density of Gaussian polynomials. We have
\begin{equation}\label{eq:nontrivial}
       |f|\le1,\qquad 0<\EE f=\EE f^2=m_\infty(s)<1 .
\end{equation}
For regular $t_l\downarrow s$ in that dense set, let $H_l$ denote the limit of $T_{s,t_l} f_i(t_l)$. These functions satisfy
\begin{equation}\label{eq:Hf}
   |H_l|\le1,\qquad H_l\to f\text{ in }L^2,\qquad
   \sum_\alpha e^{2c(t_l-s)w(\alpha)}|\Ip{H_l}{\Phi_\alpha}_{L^2}|^2\le1.
\end{equation}
The middle assertion follows from the coupled posterior difference $\EE|f_i(Z_s)-f_i(Z_{t_l})|^2=m_n(s)-m_n(t_l)$ by projection onto the cleaner noise. The last follows by degradation.

% ---------- predict ----------
\section{Observable translates and predictable gradients}\label{sec:predict}
From now on fix the final parameter $s$, using subscripts only when changing it. We write $D=\diag(d_a)$ on the Gaussian coefficient space. This is distinct from the single-site physical operations $D_j$. Write $\nabla$ for the ordinary Gaussian gradient and $\calD=D^{1/2}\nabla$.

\subsection{An observable closed under translations}
Take any of the full predictions at a worse parameter $t$ used in Section~\ref{sec:selection}. At each fixed root type $a$, split it in the uncentered sign basis as $A_{t,a}(Z_{-i})+\zsign(Z_i) B_{t,a}(Z_{-i})$. The two parts transform respectively by $1$ and $c_i$ under code multiplication on the off-root sites. Indeed apply full invariance at both root signs. Give them exponents $e=0,1$ respectively. Each part is represented with bounded $L^2$ norm, since every value of the root letter has probability bounded below. Include as smooth functions $H$ all limits at $s$ of $T_{s,t} A_{t,a}$ and $T_{s,t} B_{t,a}$ separately, with the respective exponents. Also include the $H_l$ of \eqref{eq:Hf}, with exponent one. Let $\mathcal{Y}$ denote the countable profile
\begin{equation}\label{eq:profile}
   \mathcal{Y}=\left(A_i,\big(\zeta^{e(H)}H(G+h)\big)_{H,\ h\in\QQ^{(\NN)}}\right) ,
\end{equation}
where shifts have finite support. We use $\calY$ also for the sigma field it generates. In finite dimension use the corresponding finite index set for the coordinates. All the $U_a$ and $U_*$ are $\calY$-measurable by \eqref{eq:bitapprox}, since the root kernel \eqref{eq:fresh} recombines the smoothed sections using only the root type and the indicated signs.

\begin{lem}\label{lem:predictable}
For every smooth $H$ above, and for every multi-index $\beta$, the functions $H_\beta=\partial^\beta H$ have representatives $h_{\beta,n}(Z_{-i})$ such that, for $X,X'$ independent posterior samples given the full output $Y$, with $Z=XY$, $Z'=X'Y$, $S=X_i X_i'$ and $e=e(H)$,
\begin{align}
 \EE|h_{\beta,n}(Z)-S^e h_{\beta,n}(Z')|^2&=o(1),\label{eq:sign1}\\
 \sum_{j\ne i}\EE\norm{S_{X_j}D_j h_{\beta,n}(Z)-S^e S_{X'_j}D_j h_{\beta,n}(Z')}^2&=o(1).\label{eq:sign2}
\end{align}
The same statements hold at any intermediate regular $q$ with $s<q<t$ for the corresponding functions smoothed to $q$. Moreover,
\begin{equation}\label{eq:trueP}
        U_a=\EE[G_a\mid\calY],\qquad U_*=\EE[\zeta\mid\calY].
\end{equation}
\end{lem}
\begin{proof}
Take as representatives the smoothed functions with the corresponding physical contractions by primitive tensors. Any fixed nonempty product of contractions is a single contraction $D_u$ with a diffuse bounded coefficient array, since repeated sites give zero and the number of splittings of a fixed set is bounded. The case of no contractions is exact by the transformation law. In the other cases write $h_n$ for the original smooth function before contraction. As in the proof of \eqref{eq:LH},
\[
   X_i^e (D_u h_n)(Z)=\sum_A \Ip{u_A}{\mathsf S_A(X) D_A h_n(Y)} .
\]
The formula for $D_jD_u h_n$ has the additional $S_{X_j}$ acting on the left and $D_j$ on the right. Terms with $j\in A$ then vanish. By \eqref{eq:tvbound} the conditional variance of the scalar plus the sum of the traces of the gradient covariances is bounded by
\[
  C_k\left(\sum_{A,B}\norm{u_A}^2\norm{u_B}^2\delta_{AB}^2\right)^{1/2}
   \sum_A\left(\norm{D_A h_n(Y)}^2+\sum_j \norm{D_j D_A h_n(Y)}^2\right).
\]
The first factor tends to zero in mean square by \eqref{eq:local} and diffuseness. The second is uniformly integrable. By the bounded transformation matrices it is at most a constant times the same expression at $Z$, where truncation in degree makes an arbitrarily small $L^1$ error by the exponential tail and \eqref{eq:energy}. For fixed cutoff the moment bound controls the second moment. This proves both assertions by taking independent posterior samples. The same proof works at $q$, with the same coefficient arrays for primitives. Here one only needs regularity for the local estimates at $q$. The representation at $q$ is obtained by smoothing from $t$, with no extraction of a new family at $q$.

Each $H$ has $\sum_m R^{2m}\norm{H_m}_2^2<\infty$ for some $R>1$ in weighted degrees $m$. For a fixed finite shift $h$ the Taylor expansions of $H_\beta(G+h)$ and $\calD H_\beta(G+h)$ converge absolutely in $L^2$ and almost surely. Indeed a specified string of $l+|\beta|$ derivatives followed by $\calD$ costs at most $m^{(l+|\beta|+1)/2}$ on weighted level $m$ by the Hermite derivative rule. Expanding $\partial_h^l$ gives an additional factor at most $\norm h_1^l$. Summing against geometric decay gives a bound $C_{\beta,h}^{\,l+1}\sqrt{l!}$ for the $l$th derivative. For example bound the power of $m$ using the exponential series with exponent a small positive multiple of $m$. Taylor's identity follows first on polynomials and then by this bound and absolute continuity of a finite Gaussian shift.

For any fixed finite list of profile entries, approximate the translates by Taylor polynomials. By \eqref{eq:sign1}, after the appropriate root factors, each approximating sequence differs in $L^2$ by $o(1)$ from its conditional expectation given $Y$. Indeed $A_i$ is observed and $\zeta=\zsign(Y_i)X_i$. Hence any bounded Lipschitz test of these entries has the same approximation property, in the iterated limit. Pair the test with the residual of $g_a$ or $\zsign(Z_i)$ after full prediction. Orthogonality at finite length, followed by the joint representation and then Taylor approximation, gives zero. Such tests determine conditional expectations on the countable profile. The measurability already established proves \eqref{eq:trueP}.
\end{proof}

\subsection{Which linear forms are needed}
For each smooth $H$ and each $\beta$ define the deterministic vector
\begin{equation}\label{eq:directions}
    v(H,\beta)_a=\EE[(\partial_a H)\Phi_\beta(G)].
\end{equation}
Let $\calL_0$ be the algebraic span of these vectors and let $\calL$ be the closed span of $D^{1/2}\calL_0$. These particular vectors have exponential degree tails. For example $v(H,\beta)_a$ is $\sqrt{\beta_a+1}$ times the Hermite coefficient at $\beta+e_a$.
\begin{prop}\label{prop:directions}
At the final regular parameter $s$ the following hold.
\begin{enumerate}[label=(\roman*)]
 \item For each $b$, $\calD U_b\in\calL$ almost surely.
 \item For every $v\in\calL_0$ one may use a sequence $F_v$ representing $\sum_a v_a G_a$, given by slowly increasing finite combinations of $g_a$ ignoring the root. There are vector functions $h_j(Y_{-j})$, with $h_i=0$ and $h_j(cY)=S_{c_j}h_j(Y)$, such that
 \begin{align}
   \sum_j\EE\norm{S_{X_j} D_jF_v(Z)-h_j(Y_{-j})}^2&=o(1),\label{eq:h}\\
   \bigg\|NF_v(Z)-\sum_j \Ip{\chi(Y_j)-m_{X_j}^*}{h_j(Y_{-j})}\bigg\|_2&=o(1).\label{eq:affine}
 \end{align}
 Here $NF_v$ represents $\sum_a d_a v_a G_a$ and admits the same finite approximations with convergence also of the physical gradient in total mean square.
\end{enumerate}
\end{prop}
\begin{proof}
For (i), $\calD H$ belongs to $\calL$ almost surely by the Hilbert-valued Hermite expansion. This remains true after recombining the smoothed sections with the root kernel. As $t\downarrow s$ the full predictions converge in $L^2$ by \eqref{eq:bitapprox}, with bounded weighted gradient norm by \eqref{eq:approxenergy}. Their weighted gradients converge weakly to $\calD U_b$ by testing finite Hermite coefficients and using boundedness. The closed subspace of $\calL$-valued random variables is weakly closed.

For (ii) first work at an intermediate regular $q$ for one $H$ transported from $t$. Denote the corresponding function by $H^q$. We prove the first assertion \eqref{eq:h} there for the vector $v^q$ in \eqref{eq:directions} obtained from $H^q$. In the coupled posterior experiment at $q$, form vectors over physical sites
\[
 W_a=\left(\frac{S_{X_j}^q D_jg_a(Z)-S_{X'_j}^q D_jg_a(Z')}{\sqrt{d_a}}\right)_{j\ne i}.
\]
Take a joint limit of the two copies of all the primitives, the sign $S$, and the entries of the Gram matrix of the $W_a$. Tightness on finite lists follows from \eqref{eq:Gram} and the moment bounds. In the limit the two Gaussian marginals are standard and the Gram matrix defines a random positive operator $M$ with $0\preceq M\preceq4K^2 I$, where $K=\max_x \norm{S_x^q}_{\op}$. Indeed for each finite linear combination the norm after applying the block matrices is at most $K$ times that before applying them, separately in each copy. Use \eqref{eq:Gram} and the triangle inequality. Joint Gaussianity is not required.

For every multi-index $\gamma$ we have simultaneously
\begin{equation}\label{eq:kernel}
  (\partial^\gamma H^q)(G)=S^e(\partial^\gamma H^q)(G'),\qquad
  M\calD\partial^\gamma H^q(G)=0 .
\end{equation}
The first is \eqref{eq:sign1}. To see the second, approximate $\partial^\gamma H^q$ by finite polynomials $P$ in the representatives, with simultaneous approximation of physical gradients. This is possible by exponential tails, \eqref{eq:energy} and the fixed-degree calculus. Use the chain rule in \eqref{eq:sign2}. On the primed side replace $S^e(\partial_a P)(G')$ by $(\partial_a P)(G)$ before taking the difference. By \eqref{eq:Gram} and the first equality in \eqref{eq:kernel} at $\gamma+e_a$, the limiting squared cost is at most $4K^2\EE\norm{\calD(P-\partial^\gamma H^q)}^2$. For fixed polynomials the passages hold in expectation by the moment bounds. Taking the approximation error to zero gives zero expected quadratic form of $M$ on the indicated gradient.

The closed span of $\calD\partial^\gamma H^q(G)$ over all $\gamma$ is almost surely deterministic. Indeed the Taylor argument of Lemma~\ref{lem:predictable} shows invariance of this span under every rational finite translation, first by inclusion and then by the reverse inclusion. Distances to a fixed countable dense set are measurable. Any bounded measurable scalar invariant under these shifts is constant almost surely. Condition on the tail outside each finite head. Continuity of translation in local $L^1$ on that head gives constancy there, and the product tail sigma field is trivial. Apply this to bounded transforms of the distances. In particular $M$ vanishes on a fixed space containing $D^{1/2}v^q$, by taking the expectation against $\Phi_\beta$.

Consequently for finite truncations of $F^q=\sum_a v_a^q g_a$ the expected squared discrepancy of the signed gradients tends to zero in the order of limits, first length then truncation size. This follows from the quadratic form of $M$ on $D^{1/2}v^q$ and the bound $4K^2I$. The argument applies to every subsequential joint limit. More explicitly, for a truncation to the first $J$ coordinates the limsup of the squared discrepancy is at most $4K^2\sum_{a>J}d_a|v^q_a|^2$. In any converging subsequence use the annihilation of the full vector and apply the operator bound to its tail. Take a diagonal sequence of truncations which increases slowly enough to keep these errors vanishing and the finite combinations close in norm to their formal Gaussian values. This is possible because every fixed finite Gram matrix converges. One can impose the same condition on the matrices with coefficients multiplied by $d_a^j$ for any fixed finite list of powers $j$. Conditional independent sampling now gives
\[
        \sum_j\EE\tr\Cov(S_{X_j}^q D_j F^q\mid Y_q)=o(1).
\]
In each row the target ignores the observation at $j$ given the input and other letters. The remaining expected squared error given all letters is at least a fixed positive multiple of the error with that letter omitted. To see this, minimize squared loss separately for each value of that letter and use its lower likelihood bound, uniform over the inputs. Thus the conditional means $h_j^q$ with $Y_{q,j}$ omitted supply the desired approximants at $q$. Their equivariance $h_j^q(cY)=S_{c_j}^q h_j^q(Y)$ follows by changing the posterior variable $X$ to $cX$. Row $j=i$ is zero.

We now use the extra degradation interval. In planted variables at $q$, put $e_j=D_j^q F^q-h_j^q$, with $\sum_j\norm{e_j}_2^2=o(1)$ by equivariance and boundedness of the involutions. At $s$ take
\[
     C=C_{s,q},\qquad F=T_{s,q}F^q,\qquad h_j=C T_{s,q}h_j^q .
\]
By \eqref{eq:C} the $h_j$ have the required transformation law at $s$, and the new planted errors are $C T_{s,q}e_j$. For any array $u_j$ ignoring its own site,
\begin{equation}\label{eq:divergence}
  \left\|\sum_j\chi_j^\top u_j\right\|_2^2
       \le \sum_{\ell\ge0}(\ell+1)\sum_j\norm{(u_j)_\ell}_2^2 ,
\end{equation}
since a set of size $\ell+1$ receives at most $\ell+1$ contributions. The cost for the new errors is $o(1)$ since $(\ell+1)e^{-2c(q-s)\ell}$ is bounded. Apply \eqref{eq:energy} and use
\[
     \chi(Z_j)^\top h_j(Z_{-j})=
        \Ip{S_{X_j}^{\top}\chi(Z_j)}{h_j(Y_{-j})}
        =\Ip{\chi(Y_j)-m_{X_j}^*}{h_j(Y_{-j})}
\]
by \eqref{eq:twoactions}. This gives both approximations for the transported vector $L_C v^q$.

Finally, $H=\mathcal T_{L_C}H^q$, so
\begin{equation}\label{eq:transportv}
       v(H,\beta)=L_C\,\EE\big[(\nabla H^q)
                               \mathcal T_{L_C^*}\Phi_\beta\big].
\end{equation}
Indeed $\nabla\mathcal T_L H^q=L\mathcal T_L\nabla H^q$ by the Gaussian averaging formula, first on polynomials and then by the weighted derivative estimates. Take the adjoint on the scalar test. The polynomial $\mathcal T_{L_C^*}\Phi_\beta$ is a finite combination of Hermite products by the finite-support property in Section~\ref{sec:selection}. Therefore a finite combination of the transported vectors already handled gives exactly the desired vector.

The exponential tails permit simultaneous approximation of $F_v,NF_v$ and their gradients by finite sums, by \eqref{eq:energy}. For explicit representatives, first transport each fixed truncation, then replace each transformed primitive by its finite expansion up to norm $o(1)$ at its fixed degree. Let the truncations grow slowly so that this replacement still has $o(1)$ cost in all the indicated norms. A common slow choice suffices for any finite list of sums. This proves (ii).
\end{proof}

% ---------- matrix ----------
\section{A matrix test with one degree fixed}\label{sec:matrix}
We prove the estimate that allows a sum over arbitrarily many Gaussian directions. It uses the physical degrees and the finite-length group action. Use any fixed finite list of our orthonormal primitives with their flat equivariant families. Transport a single choice from root $1$ to every root $i$ by the same group element for all the quantities at that root. Denote the resulting polynomials by $g_{i,a}$. Let $\phi_{i,\gamma}$ be the disjoint representatives of the normalized $\Phi_{\alpha,e}$ with $\gamma=(\alpha,e)\ne(0,0)$. They are centered. The root letter, if present, is one independent block with tensor $e_{(i,e)}$.

\begin{lem}[Matrix test]\label{lem:matrix}
Let $M_n$ be any random $n\hd\times n\hd$ matrices on a space carrying the planted noise, with
\[
      \norm{M_n}_{\op}\le K,\qquad n^{-1}\EE\norm{M_n}_\HS^2\le C_0 .
\]
For any fixed finite array $x_{ba\gamma}$ supported on $d_b=d$,
\begin{equation}\label{eq:matrix}
 \limsup_n\left|\frac1n\sum_i\sum_{b,a,\gamma}
 x_{ba\gamma}\EE\big[\phi_{i,\gamma}\,(D_{\rm ph}g_{i,b})^\top M_n D_{\rm ph}g_{i,a}\big]\right|
 \ \le\ \left(C_0\sum_{b,a,\gamma}d_b d_a |x_{ba\gamma}|^2\right)^{1/2}.
\end{equation}
Here $D_{\rm ph}g=(D_j g)_j$ is the physical gradient. The bound is independent of $K$.
\end{lem}

\subsection{Reduction to disjoint products}
For a degree $k$ primitive with unit tensor $A$, dividing its physical gradient by $\sqrt{k}$ gives a vector polynomial whose tensor is $A$ itself, with one slot marked as the output index. Indeed the coefficient of an ordered $(k-1)$-tuple uses $1/\sqrt{(k-1)!}$ instead of $1/\sqrt{k!}$. Write $A(e,\cdot),B(f,\cdot)$ for two such marked arrays, suppressing the root. The other tensor $P$ is the scalar test of fixed positive degree. In products below only unmarked noise slots have to be made disjoint. The two marks are free matrix indices, each consisting of a site and a component.

We give the details of the reduction because a local error in Hilbert--Schmidt norm alone would be insufficient for \eqref{eq:matrix}. A term can be discarded if its expected nuclear norm (sum of singular values) per root tends to zero, by the bound $K$. Alternatively it can be discarded if its sum over roots divided by $\sqrt n$ has mean squared Hilbert--Schmidt norm $o(1)$, by the bound $C_0$.

First approximate the scalar blocks only by the equivariant bounded-operator families of Lemma~\ref{lem:caps}, to arbitrary fixed accuracy $\epsilon$ per root. The atom $e_{(i,e)}$ needs no change. The scalar disjoint product $P_i$ then has bounded Gram operator across roots by the product argument after that lemma, taking all its slots. In this paragraph and the next two, bounds on approximants may depend on $\epsilon$ and the fixed degrees. Norms of the individual tensors are bounded independently of $\epsilon$. The error in the original pairing is $O(K\epsilon)$ with constants allowed to depend on the fixed test. This follows by Cauchy--Schwarz, the fixed-degree moment bound and the rank-one nuclear norm formula.

Expand the product of the three polynomials for each root into patterns of equalities between their unmarked site positions. Within each of $A,B,P$ there are no repeats. For a fixed pattern, sites on different equality classes can be required distinct by the following exact device. If there are $m$ classes, color the sites independently with $m$ colors. Restrict each class to its own color, then average over colorings and multiply by $m^m$. With zero classes the product is deterministic. For fixed coloring every slot restriction is a coordinate projection. The constants in this device are used only for vanishing errors and for approximation at fixed degree.

Suppose a noise slot of $A$ coincides with a slot of $P$. Keep the common indices with $B$ as a tuple $L$, meaning the classes meeting $B$ and at least one of $A,P$. Group the expression as a matrix product over $L$, with left array $W(e,L)$ made of $A,P$ and right array $B'(f,L)$ made of $B$. Give each occurrence its own original letter factor, even for a shared index. The bounded letters at indices of $L$ can be factored out of the remaining polynomial sums. The right array has bounded mean squared Euclidean norm. We claim $\EE\norm W^2=o(1)$, uniformly in the colorings.

To see this, fix component labels at the finitely many noise positions. At double occurrences in $A,P$ outside $L$ use the finite expansion
\[
  \chi_u(z)\chi_v(z)=\ind_{\{u=v\}}
              +\sum_w\EE_\mu[\chi_u\chi_v\chi_w]\chi_w(z).
\]
All component sums here and in the bounds for coincident positions cost fixed constants. In particular component restrictions preserve the relevant flattening bounds. Each remaining free noise class has its own color, so the squared $L^2$ norm is obtained from squared coefficient norms. For a shared class retained as noise, or kept as an index of $L$, the sum of squares is bounded up to fixed factors by
\[
   \sum_v\norm{A_{\mathrm{slot}=v}}^2\norm{P_{\mathrm{slot}=v}}^2=o(1).
\]
Indeed at fixed $v$ contract the indices that disappear, using Cauchy--Schwarz. On the remaining indices restrict to the prescribed coincidences, which only reduces the sum of squares. The maximum slice of $A$ tends to zero. If all shared classes were contracted away, the coefficient array is instead a contraction over a nonempty proper subset of $A$ (the output slot is free). This gives $o(1)$ in norm by primitivity. Restrictions by colors preserve this operator bound. This proves the claim. The expected nuclear norm is at most
\[
  \EE\norm{W B'^\top}_{\rm nuc}\le
         (\EE\norm W_\HS^2)^{1/2}(\EE\norm{B'}_\HS^2)^{1/2}=o(1).
\]
Interchanging $A,B$ disposes of every pattern meeting the scalar test.

If the only coincidences are between $A$ and $B$, with at least one, their product in that pattern has a matrix coefficient tensor $C_i$ of norm $o(1)$ by exactly the preceding contraction and retained-site bounds, with both marks free. The scalar test is on disjoint colors. Its color-restricted coefficient arrays still have bounded Gram operator across the roots. Thus
\[
 \frac1n\left\|\sum_i C_i\otimes P_i^{\rm restricted}\right\|^2
     \le \frac{C_\epsilon}{n}\sum_i\norm{C_i}^2=o(1).
\]
Symmetrization and conversion between ordered slots and monomial coefficients cost only fixed factors here. This is the second type of discard. All statements were uniform in coloring, so they survive averaging.

We have reduced the expression to the joint disjoint product. Up to this point it was important to retain the original marked factors, since the simultaneous approximants need not be primitive. Now approximate $A,B$ by bounded-operator families as well, to accuracy $\epsilon$. This costs $O(K\epsilon)$, because the expected nuclear norm of the joint disjoint product is bounded by a degree-dependent constant times the product of the three tensor norms. To verify this, color every unmarked position separately as above. The restricted product is a scalar times an outer product, and the moment estimate applies. This argument also proves by taking just two factors that
\begin{equation}\label{eq:disjtest}
 \sum_j\EE\big\|D_jg_b\,\phi-
       (D_jg_b)\diam\phi^{(-j)}\big\|^2=o(1)
\end{equation}
for the original test without approximations. Indeed overlaps on unmarked sites vanish by the same retained-site and contraction estimates for one marked factor and a scalar. In the disjoint product, terms of the scalar using the mark cost at most a fixed multiple in squared norm of
$\sum_j\norm{D_jg_b}_2^2\sum_{A\ni j}\norm{\phi_A}^2=o(1)$,
by the maximum incident mass of $g_b$.

\subsection{Three disjoint matches}
For two bounded-operator approximants $U_i,W_j$, contract any prescribed nonempty equally sized groups of slots, possibly including marks. For $i\ne j$ the resulting tensor has norm $O_\epsilon(n^{-1/2})$. Indeed the sum of squared norms over $i,j$ and all labels is the trace pairing of the corresponding two partial trace sums, after aligning the slots. In symbols, with $S,T$ the two sets of slots and the sum including all relevant label columns,
\[
   \sum_{i,j,\lambda,\mu}\norm{(U_{i,\lambda})_{(S)}^\top
               (W_{j,\mu})_{(T)}}_\HS^2
    =\tr\left[\left(\sum_{i,\lambda}K_S(U_{i,\lambda})\right)
                 \left(\sum_{j,\mu}K_T(W_{j,\mu})\right)\right].
\]
One factor has bounded operator norm and the other trace $O(n)$. The label sum at fixed $i,j$ is constant on its orbit by equivariance. Each orbit of ordered pairs of distinct roots has at least $\kappa n^2$ elements by transitivity and \eqref{eq:bitorbit}. This proves the bound also for our chosen transports. It includes full contractions and the root atoms.

Consider the squared $L^2$ Hilbert--Schmidt norm of the sum over roots divided by $\sqrt n$ of the joint disjoint matrix tests, with the coefficients in \eqref{eq:matrix}. Group by total unmarked degree. The deletion of repeats on unmarked positions is one common orthogonal projection at each total degree, independent of the root, the labels and the two free matrix indices. Dropping this projection \emph{after summation} can only increase the norm. Internal masks within the disjoint scalar product are redundant before this deletion, so we use the raw product of the scalar blocks here. To compute the resulting norm, pair each unmarked slot on the left bijectively with one on the right, and match the first mark with the first and the second with the second. These bijections are precisely the expansion of the symmetrization. More explicitly, for normalized gradient factors with orders $d_b,d_a$, and ordinary scalar blocks with orders given by $\gamma=(\alpha,e)$, the coefficient of the symmetrized tensor product at total unmarked degree $l$ is
\[
 \frac{\sqrt{l!}}
 {\sqrt{(d_b-1)!(d_a-1)!\,\alpha!\,\prod_c(d_c!)^{\alpha_c}}}.
\]
The root atom has factorial one. The physical gradients give the two further factors $\sqrt{d_b d_a}$. In the squared norm the two $\sqrt{l!}$ cancel the $1/l!$ in a single symmetrization.

For different roots make a bipartite graph with the primitive blocks on the two sides as vertices. A matched slot gives an edge. Each side has two marked blocks and at least one scalar block. There must be a matching of size at least three. Here is a direct check. The two mark edges are disjoint, so any scalar-to-scalar edge would complete such a matching. Otherwise each scalar touches a marked block. Call the two mark positions $A$ and $B$, with degree $d$ fixed at position $B$. If some left scalar touches the right $A$ and some right scalar touches the left $A$, use those two edges and the $B$ mark edge. The analogous choice works with $A$ and $B$ interchanged.

The only remaining possibility, up to exchanging sides, is that all left scalars touch only the right $A$ and all right scalars touch only the left $B$. An edge from the left $A$ to the right $B$ would again give three disjoint matches, using one scalar on each side. Without it the right $B$ sends all its $d$ slots to the left $B$. That leaves no room on the left $B$ for the right scalars. This is the precise use of the common degree.

Choose three disjoint matched pairs of blocks and contract each pair over all its common slots. The product of the three resulting norms is $O_\epsilon(n^{-3/2})$. Merge the remaining vertices as in Section~\ref{sec:limits}. The total off-diagonal contribution, after division by $n$, is $o(1)$ for fixed approximants. There are only finitely many terms at this stage.

At equal roots return to the original tensors in this finite sum of contractions, with error $O(\epsilon)$. A pairing splitting any block has vanishing contribution by primitivity, as in the Gaussian calculus. The root atom is orthogonal to all off-root slots, and different root components are orthogonal as well. Whole-block matches of the marked factors must respect their marks and are orthogonal in the labels. Whole-block matches of the scalar factors give precisely the Hermite normalization. In detail the count for a diagonal term is
$(d_b-1)!(d_a-1)!\,\alpha!\prod_c(d_c!)^{\alpha_c}$,
canceling the denominators above. Thus the limiting upper bound on the squared norm as $\epsilon\downarrow0$ is $\sum d_b d_a|x_{ba\gamma}|^2$. By Cauchy--Schwarz against $M_n/\sqrt n$ this proves Lemma~\ref{lem:matrix}. All approximations were removed before varying $K$ or the finite list.

% ---------- score ----------
\section{The summable Jacobian estimate}\label{sec:score}
We now connect physical derivatives to Gaussian derivatives. The key is a projected gradient identity with an arbitrary test on one of its two sides.

\subsection{A symmetry from translations}
The profile in \eqref{eq:profile} is reindexed by every rational finite shift of $G$ and this reindexing is invertible. For a finite vector $h$ put
\[
  L_h=\exp(\Ip hG-\norm h^2/2),\quad
  N_h=\EE[L_h\mid\calY],\quad
  U_{a,h}=\EE[G_a L_h\mid\calY]/N_h.
\]
For rational $h$, under the law with density $L_h$, $(G,A_i,\zeta,U_{a,h})$ has the original law of $(G+h,A_i,\zeta,U_a+h_a)$. This follows from \eqref{eq:trueP} by conditional expectation after the reindexing. Differentiating in $h_b$ at zero, tested against a smooth bounded cylinder function $\psi(G,A_i,\zeta)$, gives
\[
 \EE[(G_b U_a+\Cov(G_a,G_b\mid\calY))\psi]
    =\EE[U_a\partial_b\psi]+\ind_{\{a=b\}}\EE\psi .
\]
Differentiation along rational increments suffices. It is justified in every fixed finite $L^r$ by Gaussian exponential moments, conditional Jensen and $N_h^{-r}\le\EE[L_h^{-r}\mid\calY]$. Gaussian integration by parts therefore gives the weak derivative identity
\begin{equation}\label{eq:sym}
   \partial_b U_a=\ind_{\{a=b\}}-\Cov(G_a,G_b\mid\calY)
                  =\partial_a U_b .
\end{equation}
The derivatives are consistent with \eqref{eq:Uaenergy}. In particular all single entries are square integrable.

\subsection{One free derivative}
Write $D_j^Y$ for the contrast \eqref{eq:contrast} acting in output letter $j$, still with the planted reference weights $\mu$. At finite length, for a planted scalar $F(Z)$ define
\[
    \wh F(Y)=\EE[F\mid Y],\qquad
    T_j(F)=S_{X_j}D_j F(Z),\qquad
    \wh T_j(F)=\EE[T_j(F)\mid Y_{-j}].
\]
By \eqref{eq:twoactions}, at fixed $y$ the following two vectors are affine functions of $x\in\{\pm1\}$.
\[
 \begin{aligned}
     S_x\chi(xy)&=a(y)+x b(y),&
        b(y)&=\tfrac12(\chi(y)-S_{-1}\chi(-y)),\\
     S_x^\top\chi(xy)&=\chi(y)-m_x^*=\chi(y)-\lambda+x\lambda,&
        \lambda&=m_{-1}^*/2 .
 \end{aligned}
\]
Here $-y$ flips just the sign. In the BSC case with $\chi(z)=(z-\rho)/\sqrt{1-\rho^2}$, both $b$ and $\lambda$ equal $-\rho/\sqrt{1-\rho^2}$.

We have the exact vector identity
\begin{equation}\label{eq:star}
 D_j^Y\wh F=\wh T_j(F)-
        \EE[b(Y_j)\Cov(X_j,F\mid Y)\mid Y_{-j}].
\end{equation}
Indeed for any $H_j(Y_{-j})$, integrate the $j$th planted letter first. The pairing of $D_j^Y\wh F$ with $H_j$ is
$\EE[\wh F(Y) H_j^\top S_{X_j}\chi(Z_j)]$ by the first identity in \eqref{eq:twoactions}, which changes the weights to $\mu(y)$ in the sum over $Y_j=y$. The pairing of $\wh T_j(F)$ is the same expression with $F$ in place of $\wh F$. Subtract and condition on $Y$ using the first affine formula. Both sides ignore $Y_j$.

Fix one $b$ with $d_b=d$ and one centered $\Phi_\gamma=\Phi_{\alpha,e}$ with representative $\phi$. The index $b$ of a primitive is distinct from the function $b(y)$ above. Use $t_j^0$ of \eqref{eq:testarray} and put
\[
     t_j=S_{X_j}^\top t_j^0,\qquad
     H_j=\EE[t_j\mid Y_{-j}],\qquad
     B_j=b(Y_j)^\top H_j .
\]
Then $H_j(cY)=S_{c_j}^\top H_j(Y)$. Its planted array $S_{X_j}^\top H_j(Y)=H_j(Z)$ has bounded energy by Section~\ref{sec:selection}(iii). For detail write $S_x=P_++xP_-$, $P_\pm=(I\pm S_{-1})/2$. These complementary idempotents and their transposes are bounded. In planting, the two types of scalar predictions in \eqref{eq:testarray} are therefore multiplied separately by $P_+^\top$ and $P_-^\top$, since the mixed products vanish. It follows that
\begin{equation}\label{eq:HVH}
 \EE B^\top V B
   \le\EE\left|\sum_j H_j^\top S_{X_j}\chi(Z_j)\right|^2=O(1).
\end{equation}
The inequality takes conditional variance given $Y$ using the first affine formula. The bound is \eqref{eq:divergence} on the planted functions. The constant can depend on the individual test.

Take $v\in\calL_0$ and $F=NF_v$ as in Proposition~\ref{prop:directions}. Pair \eqref{eq:star} with $H_j$ and sum. On the left one may use $t_j$ instead. Since $\wh F$ is invariant,
$S_{X_j} D_j^Y\wh F(Y)=D_j\wh F(Z)$.
Planting and integrating by parts gives
\begin{align}
 \sum_j\EE\Ip{D_j^Y\wh F}{t_j}
 &=\EE\left[\wh F\sum_j\chi_j^\top\big((D_jg_b)\diam\phi^{(-j)}\big)\right]\notag\\
 &=d\,\EE[\wh F\,(g_b\diam\phi)] .\label{eq:left}
\end{align}
In the disjoint product each monomial of $g_b$ supplies exactly $d$ choices of the removed site. In the limit \eqref{eq:left} is
\begin{equation}\label{eq:limitL}
      d\sum_a d_a v_a\,\EE[\Phi_\gamma\,\partial_a U_b].
\end{equation}
For finite sums this uses the Gaussian adjoint of $\partial_b$, which sends $\Phi_\gamma$ to $\sqrt{\alpha_b+1}\,\Phi_{\alpha+e_b,e}$, the limit of $g_b\diam\phi$. Apply \eqref{eq:sym}. For the extension use $L^2$ approximation of $NF_v$, contraction of conditional expectation, and \eqref{eq:Uaenergy}.

The pairing of the first term on the right of \eqref{eq:star} tends to zero. In fact use $t_j$ again and first take $F=g_a$. The resulting inner product is of $t_j^0$ with $S_{X_j}\wh T_j(g_a)$. By the same idempotent decomposition, the latter is a bounded combination of the planted predictions for $X_j^\eta D_{j,\lambda'} g_a$ with $\eta=0,1$. At the fixed degree of the disjoint test, its coefficients have vanishing operator norm on the nonempty slots of $\phi$ by Proposition~\ref{prop:bridge}(b). Their pairing with the tensor product of $\phi$ and the marked gradient is therefore $o(1)$. The factors have bounded norms, symmetrizing uses finitely many terms, and one can drop all distinct-site and row-avoidance masks in this inner product because the prediction coefficients already have those zeros. This is where centering of the test is essential. For $F=NF_v$ use the gradient approximation from Proposition~\ref{prop:directions} and Cauchy--Schwarz.

It remains to pair the covariance term. Put $l_j=\lambda^\top h_j$ with $h$ from \eqref{eq:h}. In \eqref{eq:affine} the coefficient of the hidden $X_j$ is $l_j$, by the second affine formula. Thus the covariance term in the pairing is
\begin{equation}\label{eq:covterm}
       -\EE B^\top V l+o(1).
\end{equation}
Indeed the error is bounded by $(\EE B^\top V B)^{1/2}$ times the $L^2$ error in \eqref{eq:affine}, by conditional Cauchy--Schwarz. Next replace $V$ by $V^\tau$ of \eqref{eq:Vtau}. The cost tends to zero in the order $\lim_{\tau\downarrow0}\limsup_n$. To see this, $\EE l^\top(V-V^\tau)l$ equals the squared norm of the change of prediction of the affine expression in \eqref{eq:affine} when the auxiliary signs are added. By \eqref{eq:weak} for the individual $g_a$, finite approximation of $NF_v$, and \eqref{eq:affine}, this tends to zero in that order. Apply Cauchy--Schwarz with $V-V^\tau$ and \eqref{eq:HVH}.

For fixed $\tau$ define the bounded importance factors
\[
       q_j=\frac{\PP(Y_j=y\mid Y_{-j})}{\PP(Y_j=y\mid X_j)}
                                \bigg|_{y=Y_j}.
\]
Exactly,
\begin{equation}\label{eq:unproject}
       \EE B^\top V^\tau l=\sum_j\EE[q_j b(Y_j)^\top t_j (V^\tau l)_j].
\end{equation}
Given $X,Y_{-j}$, the vector $t_j$ ignores $Y_j$. The weight replaces the conditional law of $Y_j$ by its law given $Y_{-j}$ alone. Equivalently $\EE[q_j t_j\mid Y]=H_j$, proving the formula. We can now replace $h_k$ by $S_{X_k}D_k F_v$ and $t_j^0$ by $D_jg_b\,\phi$, with $o(1)$ cost by \eqref{eq:h}, \eqref{eq:disjtest} and the operator bound at fixed $\tau$.

Define $n$ by $n\hd$ block diagonal matrices $Q,L$ by their row blocks
\[
          Q_j=q_j b(Y_j)^\top S_{X_j}^\top,\qquad
          L_j=\lambda^\top S_{X_j}.
\]
Thus the pairing uses a matrix independent of the particular root, labels and $v$,
\begin{equation}\label{eq:matrixM}
    M_n^\tau=Q^\top V^\tau L,\qquad
       \norm{M_n^\tau}_{\op}\le C_s\tau^{-2},\qquad
       \EE\norm{M_n^\tau}_\HS^2\le C_s n ,
\end{equation}
by \eqref{eq:V}. The Hilbert--Schmidt bound is uniform in $\tau$. The order of the transposes in this identity comes from the two different affine formulas.

\subsection{Summing the estimates}
Choose arbitrary $v_{b\gamma}\in\calL_0$ on a finite set of pairs with $d_b=d$ and $\gamma\ne(0,0)$. Add the identities above and transport the entire construction to all roots. The pairings are unchanged by symmetry, so we can average them over roots. For fixed $\tau$ approximate $F_{v_{b\gamma}}$ in the last matrix tests by finite linear combinations of primitives. The error is uniformly small at this fixed $\tau$ since \eqref{eq:matrixM} gives the operator bound and the physical gradients converge in total mean square. In particular the rest of the test vector $D_{\rm ph}g_b\,\phi$ has bounded $L^2$ norm. Lemma~\ref{lem:matrix} applies with coefficients $x_{ba\gamma}=(v_{b\gamma})_a$ on these finite truncations. Let the truncations increase, then let $\tau\downarrow0$. Comparing with \eqref{eq:limitL}--\eqref{eq:covterm} and dividing by $d$ gives
\begin{equation}\label{eq:dual}
 \left|\sum_{b,\gamma}
 \Ip{D^{1/2}v_{b\gamma}}{\EE[\Phi_\gamma\calD U_b]}\right|^2
       \le\frac{C}{d}\sum_{b,\gamma}\norm{D^{1/2}v_{b\gamma}}^2 .
\end{equation}
For precision, if $B_0$ denotes the sum of the expressions in \eqref{eq:limitL}, and $E_{n,\tau,J}$ is the negative of the averaged matrix test using the first $J$ primitives for each $F_{v_{b\gamma}}$, the error statements give
\[
   \lim_{\tau\downarrow0}\limsup_{J\to\infty}\limsup_{n\to\infty}
              |B_0-E_{n,\tau,J}|=0 .
\]
At each fixed $\tau,J$, Lemma~\ref{lem:matrix} gives
\[
    \limsup_n|E_{n,\tau,J}|\le C_s'
           \left(d\sum_{b,\gamma}\norm{D^{1/2}v_{b\gamma}}^2\right)^{1/2}.
\]
The only constants in \eqref{eq:dual} are therefore from the fixed channel and \eqref{eq:V}. All individual-test constants occurred in errors taken to zero for a fixed finite list.

By Proposition~\ref{prop:directions}(i) every vector in the second argument on the left is in $\calL$. The allowed first arguments are dense in that space. Duality for finite lists followed by Parseval over the centered tests now yields
\[
      \sum_{b:\,d_b=d}\sum_a d_a\,\Var(\partial_a U_b)\le C/d .
\]
This proves \eqref{eq:mainestimate}. In particular \eqref{eq:sym} gives
\begin{equation}\label{eq:hs}
  \sum_{a,b}\Var(\partial_a U_b)
     \le 2\sum_d\frac1d\sum_{b:\,d_b=d}
                      \sum_{a:\,d_a\ge d} d_a\Var(\partial_a U_b)
     \le 2C\sum_{d=1}^\infty d^{-2}<\infty .
\end{equation}
No separate bound on the number of coordinates in a physical degree has been used.

% ---------- reflection ----------
\section{Reflection from the Jacobian estimate}\label{sec:reflection}
We give the transport argument, adapting [I, Appendix B] of \cite{dossier} to a finite root alphabet and to finite-dimensional subspaces. Let
\[
   A_{ab}=\EE[\partial_b U_a]=\EE[U_aG_b]=\EE[U_aU_b].
\]
Thus $A$ is a positive contraction on the real coefficient Hilbert space. Gaussian Poincaré at fixed $(A_i,\zeta)$, or the Hermite expansion, and \eqref{eq:hs} give
\begin{equation}\label{eq:remainder}
       \sum_a\EE|U_a-(A G)_a|^2<\infty .
\end{equation}
Indeed the sum of the expected variances given $(A_i,\zeta)$ is bounded by \eqref{eq:hs}. The conditional means have squared norms summing to at most $\hd$. Each is a centered function of the root letter. For each centered unit root contrast $\theta$,
\[
 \sum_a(\EE[U_a\theta])^2
   =\sum_a(\EE[G_a\EE[\theta\mid\calY]])^2\le1
\]
by \eqref{eq:trueP} and Bessel's inequality for the $G_a$. Each row of $A G$ is interpreted in $L^2$. Equivalently the left side of \eqref{eq:remainder} is $\tr(A-A^2)$, since $AG$ is the orthogonal projection of $U$ onto the linear Gaussian functions, row by row.

For every $k$ take a finite-dimensional subspace $E$ containing the first $k$ coordinate vectors and satisfying
\begin{equation}\label{eq:head}
      \norm{P_E A(I-P_E)}_\HS^2\le1 .
\end{equation}
Indeed partition $[0,1]$ into $k$ intervals of length $1/k$. Within each spectral interval of $A$ take the span of the spectral projections of those $k$ vectors. The direct sum has dimension at most $k^2$ and the step approximation to $A$ preserves it with error at most $1/k$ in operator norm. If the entire family is finite, take the whole space instead. In an orthonormal basis of $E$, denote the coordinates of $G,U$ by $X,U_E$ in this section only. Set
\[
       u(x)=\EE[U_E\mid X=x],\qquad e_E=\EE\norm{U_E-u(X)}^2 .
\]
Using the linear predictor given by the compression of $A$ to $E$ proves $\sup_E e_E<\infty$ for these choices by \eqref{eq:remainder}--\eqref{eq:head}.

\subsection{Two score identities}
Draw $(G,A_i,\zeta),(G',A_i,\zeta')$ independently given $\calY$ with the original marginals. The two root types coincide since the type belongs to the profile. Write $X'$ for the second set of coordinates,
\[
       M=(X+X')/2,\quad D_0=X-X',\quad B=(D_0,A_i,\zeta,\zeta').
\]
The negative score of the conditional law of $M$ given $B$ is
\begin{equation}\label{eq:scoreP}
      s_P=2M-\EE[U_E\mid M,B] .
\end{equation}
This means $\EE[\nabla\psi(M)\mid B]=\EE[\psi(M)s_P\mid B]$ for smooth compactly supported tests. To verify it, use the reindexing of the profile from Section~\ref{sec:score}. For rational finite $h$ the simultaneous translation of the two Gaussian sequences by $h$ has pair density relative to the original law
\[
            L_h(G)L_h(G')/N_h .
\]
Indeed the translated profile law has density $N_h$ and each conditional sample contributes $L_h/N_h$ on that profile. The root letters are unchanged. Differentiate at zero as in \eqref{eq:sym}. The derivative on a cylinder test of $(M,B)$ translates $M$ alone, with density derivative in direction $a$ given by $G_a+G'_a-U_a$. Extend by linearity and $L^2$ approximation to directions in $E$. For the conditional formula one can multiply by any bounded test of $B$, which is unchanged, then use a countable dense class of smooth tests.

We also have, for every coupling of standard Gaussian vectors $X,Z_0$ in $E$,
\begin{equation}\label{eq:convex}
          \EE\Ip{X-Z_0}{X-u(X)}\ge0 .
\end{equation}
By \eqref{eq:sym} the distributional Jacobian of $x-u(x)$ equals $\EE[\Cov(X\mid\calY)\mid X=x]$ and is symmetric positive semidefinite. The identity follows by testing in the subspace, first for finite coordinate combinations and then by $L^2$ approximation, using the Gaussian fourth moments for the conditional covariances. Here Gaussian integration by parts gives the usual weak derivative on every bounded ball since the density is smooth and positive. Thus $x-u(x)$ is almost everywhere the gradient of a finite convex function $V_0$. For detail, mollify the field on balls, producing smooth gradients with positive semidefinite Jacobians. Normalize potentials by average on one fixed smaller ball. Local $L^1$ convergence of the fields and the Poincaré inequality give local $W^{1,1}$ convergence of the potentials. The limit has a convex representative, by convexity of the approximants and local convergence (equivalently use the nonnegative distributional second derivatives on lines after mollification). It is finite on the whole space since its domain has full measure. Supporting planes at zero and at $x$ bound its increment by linear terms using a fixed subgradient at zero and $x-u(x)$, respectively. Hence it is Gaussian integrable. Apply its supporting-plane inequality and use equality of marginal laws to obtain \eqref{eq:convex}.

\subsection{Coupling the centers}
Let $P$ be the law of $(M,B)$ and $Q$ the law of $(-M,B)$. They admit a coupling with common $B$, with respective centers $M,\wh M$ and $\Delta=M-\wh M$, such that
\begin{equation}\label{eq:transport}
     \EE\Ip{\Delta}{s_P-s_Q}\le0 .
\end{equation}
Here $s_Q$ is the negative score of the reflected law at the matched point. We supply details of this finite-dimensional fact. Convolve both conditional laws in the center variable with $N(0,\eta I)$ for $\eta>0$. The new scores are conditional expectations of the old ones given the noisy centers and $B$, by integration by parts. The new densities are smooth and positive. Match the conditional quantiles successively in each coordinate, given the preceding matched coordinates and $B$. This gives mutually inverse triangular maps, measurable by the conditional distribution formulas. The positive diagonal derivative $d_j$ of the forward map and that of the inverse at the matched point are reciprocal, by one-dimensional differentiation. For the noisy centers $x,y$, integration by parts in each coordinate yields
\[
     \EE\Ip{x-y}{s_{P,\eta}-s_{Q,\eta}}
         =\EE\sum_j(2-d_j-d_j^{-1})\le0 .
\]
For the cross terms clip the increasing coordinate map first and insert a smooth spatial cutoff. For example, with preceding coordinates held fixed the derivative in the current coordinate is nonnegative, so removal of the cutoff and then of the clipping is justified by monotone convergence of derivatives and Cauchy--Schwarz for the map and score. One may integrate on lines, using the positive smooth densities, since the component does not use later coordinates.

Lift the coupling by independently sampling the original centers conditional on the matched noisy ones and $B$. The original scores can now be substituted in the expectation with $x-y$. Replacing $x-y$ by the original displacement costs $O_E(\sqrt\eta)$ by the second moment bounds. Take a weak limit as $\eta\downarrow0$. Both marginals are fixed, hence products of square-integrable functions on the separate marginals pass to the limit by $L^2$ approximation by bounded continuous functions. This proves \eqref{eq:transport}.

Set $\wh X=\wh M+D_0/2,\ \wh X'=\wh M-D_0/2$. They have the law of $(-X',-X)$, and $\Delta=X-\wh X=X'-\wh X'$. By \eqref{eq:scoreP} and equality of the profile of the replicas,
\[
    s_P=2M-u(X)-R,\qquad
    s_Q=2\wh M+u(-\wh X)+\wh R,\qquad
    \EE\norm R^2,\ \EE\norm{\wh R}^2\le e_E .
\]
For the reflected score use the conditional mean on the second original replica, which has the same $U_E$, and then conditional Jensen. Apply \eqref{eq:convex} to $(X,\wh X)$ and $(-\wh X,-X)$ and add. This bounds $\EE\Ip\Delta{u(X)+u(-\wh X)}$ by $\EE\norm\Delta^2$. Consequently
\[
  0\ge\EE\Ip\Delta{s_P-s_Q}
      \ge\EE\norm\Delta^2-\EE\Ip\Delta{R+\wh R}.
\]
Cauchy--Schwarz gives
\[
          \EE\norm\Delta^2\le 2\sqrt{e_E\,\EE\norm\Delta^2},
          \qquad \EE\norm\Delta^2\le4e_E .
\]

\subsection{The common translation and the root sign}
Lift these couplings by disintegration to the full pair and to the reflected pair, whose law is that of $(-G',-G,A_i,\zeta,\zeta')$ with the signs kept in their original order. Tightness of the fixed marginals on the countable product gives a subsequential weak limit as $k\to\infty$. The subspaces contain the first $k$ coordinate vectors. Equality of the displacements on each fixed head and lower semicontinuity of the partial squared norms therefore give
\begin{equation}\label{eq:common}
     \wh G-G=\wh G'-G'\in\ell^2\quad\text{almost surely},
\end{equation}
with the same root letters on both sides of the coupling.

For every $l$ the profile gives $H_l(G+h)=\zeta\zeta'H_l(G'+h)$ simultaneously for rational finite shifts. This extends to the random common displacement in \eqref{eq:common}. Here it is essential to control the version of the functions. By \eqref{eq:Hf} and $w(\alpha)\ge|\alpha|$, the function $H_l$ is an ordinary Gaussian noise average
\[
   H_l(x)=\EE_Z h_l(r x+\sqrt{1-r^2}\,Z),\qquad
         h_l\in L^2,\quad r=e^{-c(t_l-s)}<1 ,
\]
where $Z$ here is an independent standard Gaussian sequence. This follows by dividing ordinary Hermite coefficients by $r^{|\alpha|}$. For almost every $x$ the integrand is square integrable in $Z$. For such $x$ the integral at $x+a$ is given for all $a\in\ell^2$ by inserting the Gaussian shift likelihood with displacement $ra/\sqrt{1-r^2}$. The likelihood is continuous in $L^2$ in this displacement by its explicit inner product formula $\EE L_h L_k=\exp(\Ip h k)$, first on finite heads and then by completion. Thus the convolution version is continuous on the entire orbit through such $x$. For a fixed admissible $x$ this is a deterministic assertion for \emph{every} $a\in\ell^2$. The convolution version agrees with the required versions at all random endpoints and countably many deterministic shifts by their marginals. We may now take a sequence of rational finite shifts approaching the common displacement for each realization. We obtain $H_l(\wh G)=\zeta\zeta'H_l(\wh G')$. Passing to $f$ by \eqref{eq:Hf} and using the reflected law gives
\begin{equation}\label{eq:reflected}
       f(-G)=\zeta\zeta' f(-G')\quad\text{almost surely}.
\end{equation}

Finally change the one-replica measure by density $1/(1+\rho_{A_i}\zeta)$, so $\zeta$ becomes a fair sign independent of $(G,A_i)$ and the law of $(G,A_i)$ is unchanged. The induced law of the pair sampled independently given the same profile is equivalent to the old one. Indeed each conditional distribution and the mixing law are changed by strictly positive bounded densities with bounded inverses. Under this fair measure, denoted by subscript $0$, \eqref{eq:trueP} and \eqref{eq:root} give
\[
 \EE_0[\zeta\mid\calY]=\frac{U_*-\rho_{A_i}}{1-\rho_{A_i} U_*}=\zeta f(G).
\]
Consequently $\EE_0[\zeta\zeta'\mid G,A_i,\zeta]=f(G)$. Since \eqref{eq:reflected} still holds,
\[
 \EE_0[f(G)f(-G)]=\EE_0[\zeta\zeta' f(-G)]
    =\EE_0[f(-G')]=\EE f=\EE f^2.
\]
The two squared norms agree. We have proved
\begin{equation}\label{eq:even}
                           f(-G)=f(G)\quad\text{a.s.}
\end{equation}

% ---------- slice ----------
\section{A primitive slice and the contradiction}\label{sec:slice}
We finish with a shorter consequence of the compatible-partition argument of [I, Section 5] in \cite{dossier}. We only need positive mass on a single block.

\begin{lem}\label{lem:slice}
Let $T$ be a limiting unit primitive tensor of order $k\ge2$, with symmetric, $\Gamma_n$-invariant representatives on distinct sites. Fix the site of one slot to the root and multiply by $\sqrt n$, keeping its $\hd$ components as separate slices. In the partition decomposition of the remaining slots the sum over these components of the squared primitive norms is at least $1/k$.
\end{lem}
\begin{proof}
Use a Hilbert ultraproduct along the sequence, and write $V_0=[k]$ for the slots. At finite length, fixing the site of one slot gives squared norm $\norm T^2/n$ by transitivity, with all components included. Fixing two sites to distinct values gives squared norm at most $\norm T^2/(\kappa n^2)$ since the ordered pair has orbit size at least $\kappa n^2$ by \eqref{eq:bitorbit}. For coincident sites it gives zero. Thus every normalized one-slot slice is diffuse, including each component separately. For $k=2$ this suffices.

For $r\in V_0$, let $A,B$ be a nontrivial split of $V_0\setminus\{r\}$. In the full tensor ultraproduct let $P_{r,A}=P_{r,B}$ project onto the closed span of tensors with uniformly bounded rank across $A\mid B$ in each slice $r=(x,\lambda')$. Here $x$ is a site and $\lambda'$ a letter component. The bound is uniform over sites, components and lengths for each generator. Equivalently it is the strong limit of the increasing family of projections acting in each slice on a bounded-dimensional subspace on $A$, and as the identity on $B$. The family is directed by adding the subspaces at each slice. On invariant tensors the projection is exactly the ordinary cut projection in each normalized slice, transported over the roots. In fact truncate the singular decomposition of each normalized slice at a common threshold $\eta>0$. This is canonical, hence invariant. The residual pairs with any tensor of slice ranks at most $m$ by at most $\eta\sqrt{\hd m}$ times its norm, by the nuclear norm bound within each slice and Cauchy--Schwarz over sites. Passing to the norm limit as $\eta\downarrow0$ proves the claim.

Let $\calK$ be the closed subspace of invariant primitive tensors with vanishing mass on repeated sites. Symmetry in the slots is not required for this subspace. Each $P_{r,A}$ preserves $\calK$. Here are details that also explain how projections at different slots interact. For an input $T\in\calK$ take representatives vanishing on repeats. An individual term in the singular truncation, for one fixed component $\lambda'$, before multiplication by its singular value $\lambda\ge\eta$, has the form
\[
       W=n^{-1/2}\sum_x e_{(x,\lambda')}\otimes v_x\otimes w_x ,
\]
on $r,A,B$, with unit factors transported from one slice. For $\varnothing\ne D'\subseteq A$ we have
\begin{equation}\label{eq:sing}
   \frac{\lambda^2}{n}\sum_x K_{D'}(v_x)\preceq K_{D'}(T).
\end{equation}
For $D'=A$ this follows by singular orthogonality in each slice, keeping a positive semidefinite summand from just the indicated component. Take partial traces for smaller $D'$. The same inequality holds on $B$. For any proper cut orient the nonempty side $C$ to avoid $r$. If $D'=C\cap A$ is nonempty, tracing over $r$ gives
\[
  K_C(W)=n^{-1}\sum_x K_{D'}(v_x)\otimes K_{C\cap B}(w_x)
      \preceq \lambda^{-2} K_{D'}(T)\otimes I ,
\]
with an empty factor interpreted as the scalar one. Otherwise use the analogous bound on $B$. This proves primitivity. Furthermore, fixing the site of another slot of either factor to any value gives squared norm at most $\norm T^2/(\eta^2\kappa n)$ by the two-slot slice estimate. The factors vanish on internal repeats and at the value $x$, so the remaining coincidences between factors have vanishing mass by this bound. The canonical truncation is an invariant bounded sum of the indicated terms. Passing to the limit proves preservation.

The projections commute on $\calK$. For the same controlling slot this follows from the partition decomposition on the slice. For $r\ne s$ orient $P_{r,A}$ and $P_{s,C}$ so that $s\notin A$ and $r\notin C$. When $A\cap C$ is empty the bounded-rank projections in the two directed families commute, since they act on disjoint slots and leave the controlling slots untouched. Otherwise put $D'=A\cap C$. In the term $W$ above the normalized slice at $s=(y,\mu')$ is
$\sum_x e_{(x,\lambda')}\otimes v_x\otimes(w_x)_{s=(y,\mu')}$.
Its $K_C$ is bounded above by
\[
   \frac{\norm T^2}{\eta^2\kappa n}
       \sum_x K_{D'}(v_x)\otimes I
       \preceq \frac{\norm T^2}{\eta^4\kappa}K_{D'}(T)\otimes I .
\]
The operator norm tends to zero uniformly in $(y,\mu')$ by primitivity. Hence $P_{s,C}W=0$, by testing against bounded-rank slices. Summing and taking the truncation limit shows that $P_{s,C}P_{r,A}$ vanishes on $\calK$. The reverse product vanishes as well.

For our unit $T$ we may therefore realize all these binary tests jointly. Choose each projection or its complement, and assign to the outcome the squared norm of their product applied to $T$. The commuting projections give a probability distribution. At each controlling slot $r$ the tests indicate which subsets are unions of blocks of a partition $\pi_r$, with probabilities the sums over letter components of squared norms in the partition decomposition of the normalized slice. If the block at $r$ containing $s$ and the block at $s$ containing $r$ failed to cover $V_0$, their complements in the respective slices would be intersecting nonempty sets. The corresponding two tests have zero product. Thus almost surely those two blocks cover $V_0$ for every pair.

In each such outcome pick a smallest block $B_0$ among all the partitions, say at slot $r$, and take $s\in B_0$. The block at $s$ containing $r$ contains all of $V_0\setminus B_0$. Every other block at $s$ would be contained in $B_0\setminus\{s\}$, contradicting minimality. So $\pi_s$ has just one block. At least one slot in each outcome has this property. By symmetry of $T$ their marginal probabilities are equal, hence each is at least $1/k$.
\end{proof}

\paragraph{Application to the output law.}
Put
\[
 P_n(z)=n^{-1/2}\log\PP(Y=z),\qquad
 \beta(v)=\sum_{(a,u)\in\Omega}\mu(a,u)\chi(a,u)
                 \log\!\left(\frac{\pi_a}{2}(1+u\rho_a v)\right).
\]
The log is natural. Conditioning one output letter on the others gives the exact identity
\begin{equation}\label{eq:log}
       D_iP_n=n^{-1/2} b_i,\qquad b_i=\beta(f_i(Z)).
\end{equation}
Indeed the marginal log probability of the other letters is killed by $D_i$. The vector of contrasts determines all differences between the log probabilities in the letter. In particular it determines the log odds for each type $a$, namely $2\arctanh(\rho_a v)$. Thus $\beta$ is injective on $[-1,1]$, and it is bounded and Lipschitz there. By \eqref{eq:nontrivial}, $b=\beta(f(G))$ is nonconstant and represents $b_i$.

Take any positive weighted degree $l$ with nonzero mass in $b$. The level-$l$ tensors of $b_i$ are flat over roots, component by component. Indeed their approximations are finite sums of disjoint products of our flat primitive families, by projecting the $L^2$ approximations to that degree. Transport the same approximations to every root and use the product property in Section~\ref{sec:flat}.

Set $k=l+1$. By \eqref{eq:log} the level-$k$ tensor of $P_n$ has norm bounded away from zero and bounded above, since
$k\norm{(P_n)_k}_2^2=\norm{(b_i)_l}_2^2$.
Normalize it to norm one and call it $T$. It is symmetric, invariant and supported on distinct sites. Its normalized slice at any root is the level-$l$ tensor of $b_i$ divided by its combined norm. The factor $\sqrt{k}$ from removing one slot is accounted for by the preceding norm identity. For every proper split choose a side avoiding a distinguished slot. The partial trace matrix on that side of $T$ is the average over roots of the sums over components of the partial trace matrices of the normalized slices. Its operator norm tends to zero by flatness, testing \eqref{eq:flat} with a top rank-one projection. Thus $T$ is primitive.

By Lemma~\ref{lem:slice}, the level-$l$ part of $b_i$ has at least a fraction $1/(l+1)$ of its squared norm in its single-block component. In the Gaussian representation this is exactly the ordinary linear part of $b$ at physical weight $l$. In particular
\[
 \sum_{a:\,d_a=l}\norm{\EE[b(G)G_a]}^2
     \ \ge\ \frac{1}{l+1}\sum_{\alpha:\,w(\alpha)=l}
                    \norm{\EE[b(G)\Phi_\alpha(G)]}^2>0 .
\]
By \eqref{eq:even}, $b$ is even, so the left side is zero. This excludes \eqref{eq:partial} and proves Theorem~\ref{thm:bitmain}.\hfill\qedsymbol

% ---------- refs ----------
\medskip
\noindent We have proved Theorem~\ref{thm:bitmain}, supplying the remaining input in Section~\ref{sec:start}. Propositions~\ref{prop:reduce} and~\ref{prop:approx} together with Theorem~\ref{thm:rank} then give the block conclusion, as explained there.

\clearpage
\subsection*{Order of the limits}
Here are the distinctions used when passing from finite-dimensional estimates to the claims above.

\begin{enumerate}[label=\arabic*.,leftmargin=1.65em,itemsep=4pt]
\item In Section~\ref{sec:bridge} the three channel parameters are fixed with $s<q<t$ during the finite-length calculation. The constants for the conditional bridge variables need not be uniform as $q\downarrow s$. The identity \eqref{eq:bridge} is already an assertion about the length limit before the smoothing is removed. The bound \eqref{eq:slotcount} controls the tail of the resulting sum as $t\downarrow s$.

\item In Section~\ref{sec:selection} the list of targets grows in countably many stages, with dense sets of parameters allowed to depend on the stage. The final regular point is chosen after the list. Every finite combination in the resulting basis occurs in the span of a finite list at an earlier stage, whose regularity controls the corresponding increments via \eqref{eq:Q}.

\item In Sections~\ref{sec:matrix}--\ref{sec:score}, fix a degree $d$ and a finite list of tests. First fix $\tau>0$ and a finite expansion of each direction. Take $n\to\infty$ and remove the bounded-operator approximations in the matrix test. Then remove the direction truncations at this fixed $\tau$. The bound $\|M_n^\tau\|_{\op}\le C_s\tau^{-2}$ is used only while $\tau$ is fixed. Its normalized expected squared Hilbert--Schmidt norm stays bounded independently of $\tau$. Hence after $\tau\downarrow0$ the constant in \eqref{eq:dual} is independent of the chosen finite list. Only then increase the list and sum over physical degrees.

\item In Section~\ref{sec:reflection} smoothing of the conditional law of the centers is removed in a fixed finite-dimensional space. The resulting displacement bound is uniform in the selected spaces. It permits a countable-product limit and one common square-summable displacement. The translated equalities are first applied to each smoothed function $H_l$. Only at the two standard Gaussian endpoints do we take $H_l\to f$ in $L^2$.
\end{enumerate}

\section{Checks and references}\label{sec:checks}
\paragraph{Reproducible finite checks.}
The companion file \texttt{check\_bms.py} uses exact rational arithmetic on a two-type alphabet, with a nonorthogonal sign action in the centered basis. Its tests include \eqref{eq:twoactions}, the bridge moments and the paired identities of Section~\ref{sec:score}. For a code-invariant function $g$, the gradient $h_j=D_j^Yg(Y)$ satisfies $h_j=S_{X_j}D_jg(Z)$ exactly. The conditional affine formula for $Ng$ is then exact. For a monomial $\psi$ and a site $j$ in its support, the test checks
\[
   \EE[\wh{Ng}\,\psi]=
     \EE\left[(D_j\psi)^\top S_{X_j}
          \left(\wh T_j(Ng)-q_j b(Y_j)(V l)_j\right)\right],
       \qquad l_k=\lambda^\top h_k .
\]
This uses the untruncated $V$. Running \texttt{python3 check\_bms.py -{}-exhaustive} tests every binary linear code of lengths one through three, with 2,430 marked monomial comparisons across 23 codes. These finite checks are separate from the limit argument.

The separate script \texttt{check\_block\_capacity.py} checks the posterior product inequality on all 90 binary linear codes of lengths one to four using a two-reliability example. For the algebra it checks the paired shear by direct field substitution and by digit cases, including reduction of powers modulo $2^m-1$. It also checks the interpolation estimates on all 32,640 pairs of a monomial span containing the constants and a nonempty subset of $\FF_8$, and checks the operator ranks on small symplectic actions. These enumerations test identities and finite estimates only.
\clearpage
\pdfbookmark[2]{References}{references}
\label{lastpage}

\end{document}